\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,array,enumitem,graphicx}
\usepackage{tikz,xcolor}
\usepackage[hidelinks,bookmarksnumbered=true,pdfencoding=auto]{hyperref}
\usepackage{bookmark}
\usetikzlibrary{positioning,calc,arrows.meta,patterns,fit}
\hypersetup{pdftitle={The Erdős–Hajnal property for graphs on six vertices},pdfauthor={Ruilin Shi},pdfsubject={Induced subgraphs, prime graphs and homogeneous sets}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{plain}
\setlist{itemsep=2pt,topsep=4pt,parsep=0pt}
\title{The Erd\H{o}s--Hajnal property for graphs on six vertices}
\author{Ruilin Shi\thanks{Department of Mathematics, Duke University, Durham,
NC 27710, USA. \href{mailto:ruilin.shi@duke.edu}{\texttt{ruilin.shi@duke.edu}}}}
\date{}
\begin{document}
\maketitle

\begin{abstract}
A graph $H$ has the Erd\H{o}s--Hajnal property if, for some $c>0$,
every graph on $n$ vertices with no induced copy of $H$ has a clique
or a stable set of size at least $n^c$. We prove that among graphs on
six vertices precisely four fail this property up to isomorphism.
They are the six-cycle, the graph obtained by gluing a triangle to
a pentagon along one edge, and their complements. The proof is
self-contained. We establish the positive cases of a square with
leaves at adjacent vertices, a pentagon with a leaf, a house with a
leaf at its roof, and the domino. To exclude the pentagon with a
triangle we derive a further constraint on the edge labels in the
six-cycle construction of Dai, Ma, Wang and Zhao.
We also deduce from their construction a sharp bound up to a constant
factor in the exponent for the asymmetric Ramsey problem raised by
Jooken when the independence threshold is fixed.
\end{abstract}

\section{Introduction}\label{sec:introduction}

All graphs are finite and simple. A graph is $H$-free if it has no
induced subgraph isomorphic to $H$. A stable set is an independent set.
We call a clique or a stable set \emph{homogeneous} and write
\[
 |G|=|V(G)|,\qquad h(G)=\max\{\alpha(G),\omega(G)\}
\]
for the order of $G$ and its largest homogeneous set size, respectively.
Here $\alpha(G)$ and $\omega(G)$ are the independence and clique numbers.
A graph $H$ has the \emph{Erd\H{o}s--Hajnal property} (EH) with
exponent $c>0$ if $h(G)\ge |G|^c$ for every nonempty $H$-free graph
$G$. We forbid only $H$, so the host may contain $\overline H$.
Complementing the host shows that $H$ has EH if and only if
$\overline H$ does.

Write $P_i,C_i$ for the path and cycle on $i$ vertices.
Let $A$ be obtained from $C_5$ by adding a vertex adjacent
precisely to the two ends of one edge.

\begin{theorem}\label{thm:main}
A graph $H$ on six vertices has the Erd\H{o}s--Hajnal property if and
only if neither $H$ nor $\overline H$ is isomorphic to $C_6$ or $A$.
\end{theorem}

Thus $152$ of the $156$ isomorphism types of order six have EH.
Since all smaller graphs have EH, the four exceptions have minimum
order. Taking a minimum gives a common exponent for all positive
cases of order at most six.

Changing one edge can reverse the answer. Adding a diagonal
between opposite vertices of $C_6$ gives the \emph{domino}, two
squares sharing an edge. Deleting either edge incident with the new
vertex of $A$ gives a pentagon with a leaf. Both graphs have EH.

A \emph{module} is a vertex set such that every outside vertex is
adjacent to all its members or to none. A graph is \emph{prime} if it has no proper
module of size at least two, and \emph{decomposable} otherwise.
Table~\ref{tab:cases} lists the prime cases up to complementation.

\begin{table}[p]
\centering
\caption{The thirteen complementary pairs. The drawing and the
edge list specify the same member on vertices $0,\ldots,5$.
The indices in the atlas of Read and Wilson \cite{atlas} give this
member first and its complement second. The column $v$
gives a vertex whose deletion is prime, when one exists.
The last column gives the result for both members, each forbidden
separately.}\label{tab:cases}
\medskip
\setlength{\tabcolsep}{6.2pt}
\begin{tabular}{@{}c l l l c l@{}}
\toprule
 & Graph & Indices & Edges & $v$ & EH\\
\midrule
\multicolumn{6}{@{}l}{\emph{Earlier positive results}}\\\addlinespace[6pt]
\begin{tikzpicture}[x=1.33pt,y=1.33pt,baseline={([yshift=-.55ex]current bounding box.center)}]
\coordinate (v0) at (10,10); \coordinate (v1) at (10,0); \coordinate (v2) at (0,0); \coordinate (v3) at (22,-9); \coordinate (v4) at (32,-9); \coordinate (v5) at (22,1);
\draw[line width=.58pt] (v0)--(v1) (v1)--(v2) (v1)--(v3) (v3)--(v4) (v0)--(v5) (v1)--(v5) (v3)--(v5);
\foreach \i in {0,...,5} \fill (v\i) circle[radius=1.55pt];
\end{tikzpicture} & $N$ & 113/137 & $01,12,13,34,05,15,35$ & 0 & Yes\\\addlinespace[5pt]
\begin{tikzpicture}[x=1.33pt,y=1.33pt,baseline={([yshift=-.55ex]current bounding box.center)}]
\coordinate (v0) at (0,0); \coordinate (v1) at (8,0); \coordinate (v2) at (16,0); \coordinate (v3) at (24,0); \coordinate (v4) at (32,0); \coordinate (v5) at (12,11);
\draw[line width=.58pt] (v0)--(v1) (v1)--(v2) (v2)--(v3) (v3)--(v4) (v0)--(v5) (v1)--(v5) (v2)--(v5) (v3)--(v5);
\foreach \i in {0,...,5} \fill (v\i) circle[radius=1.55pt];
\end{tikzpicture} & $J$ & 139/118 & $01,12,23,34,05,15,25,35$ & 5 & Yes\\\addlinespace[5pt]
\begin{tikzpicture}[x=1.33pt,y=1.33pt,baseline={([yshift=-.55ex]current bounding box.center)}]
\coordinate (v0) at (0,0); \coordinate (v1) at (8,0); \coordinate (v2) at (16,0); \coordinate (v3) at (24,0); \coordinate (v4) at (32,0); \coordinate (v5) at (16,10);
\draw[line width=.58pt] (v0)--(v1) (v1)--(v2) (v2)--(v3) (v3)--(v4) (v2)--(v5);
\foreach \i in {0,...,5} \fill (v\i) circle[radius=1.55pt];
\end{tikzpicture} & $E$ & 80/184 & $01,12,23,34,25$ & 5 & Yes\\\addlinespace[5pt]
\begin{tikzpicture}[x=1.33pt,y=1.33pt,baseline={([yshift=-.55ex]current bounding box.center)}]
\coordinate (v0) at (0,0); \coordinate (v1) at (8,0); \coordinate (v2) at (16,0); \coordinate (v3) at (24,0); \coordinate (v4) at (32,0); \coordinate (v5) at (12,9);
\draw[line width=.58pt] (v0)--(v1) (v1)--(v2) (v2)--(v3) (v3)--(v4) (v1)--(v5) (v2)--(v5);
\foreach \i in {0,...,5} \fill (v\i) circle[radius=1.55pt];
\end{tikzpicture} & Bird & 97/166 & $01,12,23,34,15,25$ & 5 & Yes\\\addlinespace[5pt]
\begin{tikzpicture}[x=1.33pt,y=1.33pt,baseline={([yshift=-.55ex]current bounding box.center)}]
\coordinate (v0) at (0,0); \coordinate (v1) at (8,0); \coordinate (v2) at (16,0); \coordinate (v3) at (24,0); \coordinate (v4) at (32,0); \coordinate (v5) at (10,11);
\draw[line width=.58pt] (v0)--(v1) (v1)--(v2) (v2)--(v3) (v3)--(v4) (v0)--(v5) (v1)--(v5) (v3)--(v5);
\foreach \i in {0,...,5} \fill (v\i) circle[radius=1.55pt];
\end{tikzpicture} & $F$ & 122/147 & $01,12,23,34,05,15,35$ & 5 & Yes\\\addlinespace[5pt]
\begin{tikzpicture}[x=1.33pt,y=1.33pt,baseline={([yshift=-.55ex]current bounding box.center)}]
\coordinate (v0) at (0,0); \coordinate (v1) at (7,5); \coordinate (v2) at (14,0); \coordinate (v3) at (21,5); \coordinate (v4) at (28,0); \coordinate (v5) at (35,5);
\draw[line width=.58pt] (v0)--(v1) (v1)--(v2) (v2)--(v3) (v3)--(v4) (v4)--(v5);
\foreach \i in {0,...,5} \fill (v\i) circle[radius=1.55pt];
\end{tikzpicture} & $P_6$ & 83/188 & $01,12,23,34,45$ & 0 & Yes\\\addlinespace[5pt]
\begin{tikzpicture}[x=1.33pt,y=1.33pt,baseline={([yshift=-.55ex]current bounding box.center)}]
\coordinate (v0) at (9,0); \coordinate (v1) at (19,0); \coordinate (v2) at (14,9); \coordinate (v3) at (2,-5); \coordinate (v4) at (26,-5); \coordinate (v5) at (14,17);
\draw[line width=.58pt] (v0)--(v1) (v1)--(v2) (v2)--(v0) (v0)--(v3) (v1)--(v4) (v2)--(v5);
\foreach \i in {0,...,5} \fill (v\i) circle[radius=1.55pt];
\end{tikzpicture} & Net & 94/163 & $01,12,20,03,14,25$ & 3 & Yes\\\addlinespace[5pt]
\midrule
\multicolumn{6}{@{}l}{\emph{The six-cycle of Dai, Ma, Wang and Zhao}}\\\addlinespace[6pt]
\begin{tikzpicture}[x=1.33pt,y=1.33pt,baseline={([yshift=-.55ex]current bounding box.center)}]
\coordinate (v0) at (0,0); \coordinate (v1) at (6,9); \coordinate (v2) at (18,9); \coordinate (v3) at (24,0); \coordinate (v4) at (18,-9); \coordinate (v5) at (6,-9);
\draw[line width=.58pt] (v0)--(v1) (v1)--(v2) (v2)--(v3) (v3)--(v4) (v4)--(v5) (v5)--(v0);
\foreach \i in {0,...,5} \fill (v\i) circle[radius=1.55pt];
\end{tikzpicture} & $C_6$ & 105/174 & $01,12,23,34,45,50$ & 0 & No\\\addlinespace[5pt]
\midrule
\multicolumn{6}{@{}l}{\emph{The four positive cases proved below}}\\\addlinespace[6pt]
\begin{tikzpicture}[x=1.33pt,y=1.33pt,baseline={([yshift=-.55ex]current bounding box.center)}]
\coordinate (v0) at (10,6); \coordinate (v1) at (10,-6); \coordinate (v2) at (23,-6); \coordinate (v3) at (23,6); \coordinate (v4) at (0,6); \coordinate (v5) at (0,-6);
\draw[line width=.58pt] (v0)--(v1) (v1)--(v2) (v2)--(v3) (v3)--(v0) (v0)--(v4) (v1)--(v5);
\foreach \i in {0,...,5} \fill (v\i) circle[radius=1.55pt];
\end{tikzpicture} & Square with leaves & 98/167 & $01,12,23,30,04,15$ & -- & Yes\\\addlinespace[5pt]
\begin{tikzpicture}[x=1.33pt,y=1.33pt,baseline={([yshift=-.55ex]current bounding box.center)}]
\coordinate (v0) at (19,0); \coordinate (v1) at (12,10); \coordinate (v2) at (0,6); \coordinate (v3) at (0,-6); \coordinate (v4) at (12,-10); \coordinate (v5) at (30,0);
\draw[line width=.58pt] (v0)--(v1) (v1)--(v2) (v2)--(v3) (v3)--(v4) (v4)--(v0) (v0)--(v5);
\foreach \i in {0,...,5} \fill (v\i) circle[radius=1.55pt];
\end{tikzpicture} & Pentagon with leaf & 104/171 & $01,12,23,34,40,05$ & 5 & Yes\\\addlinespace[5pt]
\begin{tikzpicture}[x=1.33pt,y=1.33pt,baseline={([yshift=-.55ex]current bounding box.center)}]
\coordinate (v0) at (21,0); \coordinate (v1) at (12,7); \coordinate (v2) at (0,7); \coordinate (v3) at (0,-7); \coordinate (v4) at (12,-7); \coordinate (v5) at (32,0);
\draw[line width=.58pt] (v0)--(v1) (v1)--(v2) (v2)--(v3) (v3)--(v4) (v4)--(v0) (v1)--(v4) (v0)--(v5);
\foreach \i in {0,...,5} \fill (v\i) circle[radius=1.55pt];
\end{tikzpicture} & House with leaf & 124/148 & $01,12,23,34,40,14,05$ & 5 & Yes\\\addlinespace[5pt]
\begin{tikzpicture}[x=1.33pt,y=1.33pt,baseline={([yshift=-.55ex]current bounding box.center)}]
\coordinate (v0) at (12,6); \coordinate (v1) at (0,6); \coordinate (v2) at (0,-6); \coordinate (v3) at (12,-6); \coordinate (v4) at (24,-6); \coordinate (v5) at (24,6);
\draw[line width=.58pt] (v0)--(v1) (v1)--(v2) (v2)--(v3) (v3)--(v4) (v4)--(v5) (v5)--(v0) (v0)--(v3);
\foreach \i in {0,...,5} \fill (v\i) circle[radius=1.55pt];
\end{tikzpicture} & Domino & 128/152 & $01,12,23,34,45,50,03$ & 0 & Yes\\\addlinespace[5pt]
\midrule
\multicolumn{6}{@{}l}{\emph{The second exceptional pair}}\\\addlinespace[6pt]
\begin{tikzpicture}[x=1.33pt,y=1.33pt,baseline={([yshift=-.55ex]current bounding box.center)}]
\coordinate (v0) at (19,6); \coordinate (v1) at (19,-6); \coordinate (v2) at (8,-10); \coordinate (v3) at (0,0); \coordinate (v4) at (8,10); \coordinate (v5) at (30,0);
\draw[line width=.58pt] (v0)--(v1) (v1)--(v2) (v2)--(v3) (v3)--(v4) (v4)--(v0) (v0)--(v5) (v1)--(v5);
\foreach \i in {0,...,5} \fill (v\i) circle[radius=1.55pt];
\end{tikzpicture} & $A$ & 127/151 & $01,12,23,34,40,05,15$ & 5 & No\\\addlinespace[5pt]
\bottomrule
\end{tabular}
\end{table}
\clearpage

\paragraph{Conventions and notation.}
Write $N(v)$ for the neighbors of $v$ and $N[v]=N(v)\cup\{v\}$
for its closed neighborhood. We add a graph subscript when needed.
For $X\subseteq V(G)$ put $h(X)=h(G[X])$.
Disjoint sets are \emph{complete} to each other if all edges between
them are present and \emph{anticomplete} if none are present.
We use the same language for a vertex and a set not containing it.
The vertex is \emph{uniform} on the set in either case and
\emph{mixed} if it has both a neighbor and a nonneighbor there.
Two vertices are \emph{twins} in a graph if they have the same
neighbors outside the pair. They are adjacent or nonadjacent twins according as the
edge between them is present or absent. A \emph{co-component} is a
component of the complement.

A \emph{private leaf} at $v$ of an induced subgraph is an outside
vertex whose only neighbor in that subgraph is $v$. When we form
a graph by adding several leaves, they are pairwise nonadjacent.
We attach a \emph{pendant path} by identifying one end with a vertex
of the graph and adding no further edges. Path lengths count edges. A square and a pentagon
are induced copies of $C_4$ and $C_5$. A house consists of a square
and a fifth vertex, the roof, adjacent precisely to two consecutive
corners. A net is a triangle with a private leaf at each corner.

A graph on $n$ vertices is $\lambda$-\emph{sparse} if its maximum
degree is at most $\lambda n$, and $\lambda$-\emph{restricted} if it
or its complement is $\lambda$-sparse. A vertex set inherits these
terms from the graph it induces. For a pair of disjoint nonempty
sets $X,Y$ we use the density $e(X,Y)/(|X||Y|)$, where $e(X,Y)$
counts the edges between them. We distinguish bounds on this
average from bounds at every vertex of the pair.

A partial order is a reflexive, antisymmetric and transitive relation
$\le$. We write $a<b$ for $a\le b$ with $a\ne b$. Two elements are
incomparable if neither is at most the other.
A chain consists of pairwise comparable elements and an antichain
of pairwise incomparable elements. For sets the order is inclusion
unless specified otherwise. Write $[u]=\{1,\ldots,u\}$ for a positive
integer $u$. Logarithms are binary unless indicated.

We use elementary linear algebra and probability. In particular,
for $X\ge0$ and $t>0$, restricting the expectation to $X\ge t$
gives $t\Pr(X\ge t)\le\mathbb E X$ (Markov's inequality).
Applying this to $(Y-\mathbb E Y)^2$ at $t^2$ gives
$\Pr(|Y-\mathbb E Y|\ge t)\le\operatorname{Var}(Y)/t^2$
(Chebyshev's inequality).

\subsection{Earlier work}

Erd\H{o}s and Hajnal raised the problem in 1977 \cite{eh77} and proved
in 1989 \cite{eh} that for every $H$ there is $c>0$ such that
$h(G)\ge 2^{c\sqrt{\log n}}$ for every $H$-free graph on $n\ge2$
vertices. Buci\'c, Nguyen, Scott and Seymour \cite{bnss} improved
this to $2^{c\sqrt{\log n\log\log n}}$ for large $n$. The conjecture that all $H$
have EH was recently disproved by Dai, Ma, Wang and Zhao \cite{dmwz}.

The earlier small cases developed along two lines. First, the
substitution theorem of Alon, Pach and Solymosi \cite{aps} reduces the
question to prime graphs.
Gy\'arf\'as \cite[p.~96]{gy97} identified five cases on five vertices,
up to complementation, that were open in 1997. Two are decomposable.
The three prime cases are the bull (a triangle with leaves at two
distinct corners), the pentagon and $P_5$. They were settled by
Chudnovsky and Safra \cite{bull}, Chudnovsky, Scott, Seymour and
Spirkl \cite{fivehole}, and Nguyen, Scott and Seymour \cite{nss},
respectively. For $P_5$ the earlier bound of Blanco and Buci\'c
\cite{blanco} was $2^{c(\log n)^{2/3}}$. For every fixed path,
Nguyen, Scott and Seymour \cite{nearpaths} obtained
$2^{(\log n)^{1-o(1)}}$. A later result of Nguyen
\cite[Theorem~1.3]{colour} gives a polynomial bound on the chromatic
number of $P_5$-free graphs in terms of their clique number. Its proof
uses the earlier $P_5$ theorem.

Second, a number of results concern the simultaneous exclusion of
two or more graphs. Chudnovsky's survey \cite{survey} describes the
distinction. Chudnovsky and Zwols \cite{cz} treated $P_5$ together
with $\overline{P_6}$, and Chudnovsky and Seymour \cite{cs}
treated $P_6$ together with $\overline{P_6}$. Bousquet, Lagoutte and
Thomass\'e \cite{blt} proved the general result for a path and its complement. The joint exclusion of a forest and its complement is treated
in \cite{pairs}. Bonamy, Bousquet and Thomass\'e \cite{bbt} proved EH
for graphs excluding all induced cycles of length at least a fixed
threshold and their complements. Nguyen, Scott and Seymour
\cite[1.1]{cycles} proved EH when just a prescribed cycle and the
complement of a prescribed cycle are excluded. In particular the
joint exclusion of $C_6$ and $\overline{C_6}$ forces polynomial
homogeneous sets, although each graph separately fails EH.
Here $\overline{C_6}$ is the triangular prism, two disjoint
triangles joined by a perfect matching.

For the six-vertex prime graphs we follow the notation of Tran and
Nguyen \cite[pp.~2--3]{tran} in Table~\ref{tab:cases}. Nguyen, Scott
and Seymour \cite[Theorem~1.3 and Figure~1]{ordered} proved the result
for $N$. Their example after Theorem~7.8 gives $J$ once the five-vertex
path is known to satisfy the polynomial induced-copy estimate, by
\cite{nss,bfp}. Huang, Ju and Zhou \cite{hjz} settled $E$ and the
bird, and Tran and Nguyen \cite{tran} settled $F$.
For $P_6$ a public manuscript and formalization appeared in September
2026 \cite{sixpath}. Proofs for every path were subsequently given by
Huang, Zhou and Zhou \cite{hzz}, by Nguyen \cite{nguyenpaths}, and
in the Cogentic manuscript \cite{cogentic}. The last two also include
$E$ and the bird. The author proved the net case in earlier work on
nets with one lengthened arm \cite[Theorem~1.1]{net}.
Section~\ref{sec:known} identifies the graphs in these earlier results.

Adapting the sampling argument of \cite{net}, Kurz
\cite[Theorem~1]{kurz} gave an explicit EH exponent for the pentagon
with a leaf and its complement. His preprint appeared on the same
day as the first version of this paper. We prove this case in
Section~\ref{lf:pentsec} (Theorem~\ref{thm:pentagon}).

The proof of the classification is self-contained. We include
proofs of substitution and of all cases through order five.
For $N$ and $J$, both the graph and its complement have a leaf,
so the argument for sparse graphs suffices. We use the same neighborhood criterion for
$E$, the bird, $P_6$ and the ordinary net. For $F$ we use a
variation in which pairs of sets are made complete or anticomplete
by first examining which of their vertices have different
neighborhoods across the pair. For completeness, Section~\ref{xp:secnet}
includes the proof for the ordinary net.

\subsection{Proof outline}

\paragraph{Three graphs with a leaf.}
The positive results rest on the search for large sets between which
all or none of the edges are present. R\"odl's theorem \cite{rodl}
gives a large set inducing a sparse graph in $G$ or $\overline G$. The quantitative dependence
of the size of a sparse set on the allowed density was studied by
Fox and Sudakov \cite{fs}, and in the setting of few induced copies
by Nikiforov \cite{nik} and Buci\'c, Fox and Pham \cite{bfp}.
Section~\ref{sec:common} proves the estimates used here.

Suppose $F$ has EH and we form $H$ by adding a leaf at a nonisolated
vertex $p$ of $F$. In a sparse $H$-free graph $G$, either we find a
large set on which $G$ or $\overline G$ is much sparser, or sampling
gives many copies of $F$. In the latter case fix a copy of $F-p$
with many extensions to $F$. The choices for $p$ are anticomplete to
the vertices outside the copy with no neighbor in it, since an edge
would give the missing leaf. If instead $\overline G$ is sparse,
$\overline H$ may have no leaf. In $\overline G$ we then look for disjoint sets, each
with an outside vertex adjacent to the whole set and to none of
the others. A further vertex is adjacent to all the sets and to
none of these outside vertices. This is the rooted comb of
Figure~\ref{fig:comb}. We count the distinct neighborhoods in $G$
of vertices of one set $R$ on a test set $P$ drawn from the others.
A bound polynomial in $|P|$ and $h(R)$ yields blocks with pair
densities close to zero or one. We then use the missing leaf to
make the sparse pairs anticomplete.

The three proofs of this polynomial bound are different.
For the square with leaves at adjacent corners, we partition crossing
edges into complete bipartite graphs and use matrix rank to count
the sets of test vertices with no neighbor in a copy of a fixed
blow-up of a pentagon. In this blow-up each vertex is replaced
by two nonadjacent twins.
For a pentagon with a leaf we compare two lists of vertices in many
copies of a pentagon. A strict chain of neighborhoods is already
useful, since a vertex distinguishing the two largest members in a
pentagon would supply its leaf. For the house with a leaf we force
two disjoint lists realizing the same neighborhoods and use eight
further vertices on which the adjacencies can be prescribed freely.
These arguments occupy Sections~\ref{lf:squaresec}--\ref{lf:housesec}.

\paragraph{The domino.}
Neither the domino nor its complement has a leaf. Sections~\ref{dm:sec:domino}--\ref{dm:sec:mixed}
use two vertices distinguishing two large sets in opposite ways.
Inside a sparse pair of sets, when the distinguishing vertices are
nonadjacent, the crossing edges again split into complete bipartite
graphs. In the complement the useful restriction is different.
For adjacent vertices on one side, the two opposite differences of
their neighborhoods on the other side are anticomplete. We use this
to find many nearly identical neighborhoods. To keep common witnesses
for the comparison, we twice minimize a weighted sum of the size of
a set and the number of edges leaving it within a neighborhood. Finally two induced-path
arguments, using the result for the pentagon with a leaf, turn
the approximate pairs into exact ones.

\paragraph{The negative cases.}
Place three distinguishable tokens on an independent triple.
A slide moves one token along an edge, preserving independence
and distinctness. A rotation returns the tokens to the original
triple cyclically permuted. Dai, Ma, Wang and Zhao \cite{dmwz}
disproved EH for graphs admitting a rotation. None of our four
exceptions allows a first slide. The two independent triples of
$C_6$ alternate, its complement has none, and $A,\overline A$
each have just one.

The six-cycle requires the separate construction announced in
\cite[p.~11]{dmwz} and given in \cite{six}. Its vertices are words.
In the complement of the final graph, the edges have labels subject
to three rules on triangles, two-edge paths and squares. These rules
exclude the triangular prism. Both $A$ and $\overline A$ admit such
labels. We derive a fourth rule by following changes of coordinates
along paths whose edge labels lie above a common threshold. Applying
it to two intersecting squares rules out $\overline A$ in the graph
on words. Sections~\ref{neg:obstructions}--\ref{neg:sec:word-degree}
give the construction and prove that for each $\varepsilon>0$,
at every sufficiently large order $n$, the same graph avoids $A$
and all induced cycles of length at least six, with independence
number bounded in terms of $\varepsilon$ and clique number below
$n^\varepsilon$.

\paragraph{An asymmetric consequence.}
Let $r_H(s,t)$ denote the largest order of an $H$-free graph with
$\alpha<s$ and $\omega<t$. Fox and Sudakov \cite[Theorem~1.9]{fs09}
proved $\log r_H(s,t)\le C_H\log s\log t$. For $H$ admitting a rotation,
Jooken \cite{jooken} matched this up to constant factors in a
range with $s,t$ growing together. He asked about fixed large $s$.
For every such $H$ and also for $C_6$ and $A$, Theorem~\ref{thm:fixed}
gives
\[
             r_H(s,t)\ge t^{(\log s)/16}
       \qquad(s\ge 2^{1001},\quad t\ge t_0(s)).
\]
Except for $A$, the bound follows from the parameters and
label rules of the six-cycle construction alone.
\clearpage
\tableofcontents

\paragraph{Guide to the proofs.}
Section~\ref{sec:census} reduces the problem to Table~\ref{tab:cases}.
Sections~\ref{sec:common} and~\ref{sec:transfer} supply the tools
for Sections~\ref{sec:five}--\ref{xp:secnet}, starting with the
five-vertex cases deferred from Section~\ref{sec:census}.
Sections~\ref{xp:sec} and~\ref{xp:secnet} reuse the selection
arguments of Section~\ref{lf:pentsec}. The domino proof
(Sections~\ref{dm:sec:domino}--\ref{dm:sec:mixed}) starts with
Section~\ref{sec:common}. It adapts the proof of
Lemma~\ref{lem:global-layout} in Section~\ref{dm:sec:layout}
and uses the pentagon with a leaf (Theorem~\ref{thm:pentagon})
in the final step. The negative cases and the Ramsey bounds
in Sections~\ref{neg:obstructions}--\ref{neg:sec:word-degree}
can be read independently of the positive proofs.
\clearpage
\section{Reduction to thirteen prime graphs}\label{sec:census}

Substituting a graph $B$ for a vertex $p$ of $A$ replaces $p$ by a
copy of $B$. Each vertex of $A-p$ is adjacent to every vertex of the
copy if it was adjacent to $p$, and to none otherwise. A labeled
copy of a graph is an injective map preserving edges and nonedges.

\begin{theorem}[Alon, Pach and Solymosi \cite{aps}]\label{thm:substitution}
If $A$ and $B$ have EH, then every substitution of $B$ for a vertex
of $A$ has EH.
\end{theorem}
\begin{proof}
We may assume both $A$ and $B$ have order at least two, since
otherwise the result is immediate. Choose $u,v\ge1$ so that
$1/u,1/v$ are exponents for $A,B$, respectively. Let $G$ avoid the substitution,
write $n=|G|$, $h=h(G)$, and $a=|A|$. Every placement of $A-p$ in
$G$ extends to at most $h^v$ labeled copies of $A$, since the possible
images of $p$ induce a $B$-free graph. Thus there are at most
$n^{a-1}h^v$ labeled copies. Put $s=\lfloor h^u\rfloor+1\le 2h^u$.
If $s\le n$, every $s$-set contains $A$, so sampling a uniform
$s$-set gives $1\le n^{a-1}h^v(s/n)^a$. Hence $n\le 2^a h^{ua+v}$,
which also holds if $s>n$. Since $h\ge2$ for $n\ge2$, we obtain
$n\le h^{ua+v+a}$, also true for $n=1$.
\end{proof}

We include two elementary consequences of modular decomposition
\cite{gallai}. First we need the decomposition for graphs without a
four-vertex path, often called cographs.

\begin{lemma}\label{lem:cograph}
If $G$ is $P_4$-free of order at least two, then $G$ or $\overline G$
is disconnected. Moreover $|G|\le\alpha(G)\omega(G)\le h(G)^2$.
\end{lemma}
\begin{proof}
For the first assertion \cite{seinsche}, induct on $|G|$, starting
with order two. Suppose $G$ and $\overline G$ are connected. Remove a leaf $v$
of a spanning tree, so $G-v$ is connected. By induction its
complement has at least two components. In each component $v$ has
a nonneighbor in $G$, since $\overline G$ is connected. In a component
where $v$ also has a neighbor, choose two vertices $x,y$ adjacent in
the complement, with $vx$ an edge of $G$ and $vy$ a nonedge.
For a nonneighbor $z$ of $v$ in another component, $v,x,z,y$
is an induced path in $G$, a contradiction. The product inequality
now follows by induction, since across components the independence
numbers add and the clique number takes the maximum, and in the
complement the roles reverse.
\end{proof}

Next suppose $G$ and $\overline G$ are connected and $|G|\ge2$.
The maximal proper modules cover $V(G)$, since every singleton
is a module. To prove disjointness, suppose two distinct maximal
proper modules $M_1,M_2$ intersect. Every vertex outside their
union is uniform on both, with the same adjacency on their
intersection. Hence the union is a module, so it is all of $V(G)$.
The three sets
\[
 M_1\setminus M_2,\qquad M_1\cap M_2,\qquad M_2\setminus M_1
\]
are nonempty. Each vertex in the first set is uniform on the last
two, and each vertex in the last set is uniform on the first two.
Thus all edges between the three sets are present or all are absent,
contradicting connectivity of $\overline G$ or $G$.

The maximal proper modules therefore partition $V(G)$. Distinct
parts are complete or anticomplete to each other. Joining complete
pairs gives a prime quotient, since a proper module of the quotient
of size at least two would lift to a larger proper module.
The quotient and its complement are connected, so it has at least
four vertices.

Conversely, substitute arbitrary nonempty graphs into the vertices
of a prime graph on at least four vertices. Both the resulting graph
and its complement are connected. Indeed, the prime graph and its
complement are connected (otherwise a nonsingleton component or,
in an edgeless graph, any pair would be a proper module), and
paths between parts lift to paths between vertices. Two vertices
in one part have a common neighbor in any adjacent part. The
substituted parts are modules, hence refine the partition into maximal
proper modules. A maximal proper module meeting two of them would
then give a nontrivial proper module in the quotient. This proves
uniqueness of the decomposition up to automorphisms of the quotient
and isomorphisms within the parts.

\subsection{Counting the types}

Let $g_m$ and $c_m$ count unlabeled graphs and connected graphs of
order $m$. If $\pi$ has cycle lengths $a_1,\ldots,a_l$, the number
of orbits of $\pi$ on unordered pairs is
\[
 b(\pi)=\sum_i\lfloor a_i/2\rfloor+\sum_{i<j}\gcd(a_i,a_j).
\]
Pairs within a cycle are classified by cyclic distance. Between two
cycles each orbit has length their least common multiple. Thus $\pi$
fixes $2^{b(\pi)}$ graphs, since each orbit is either contained in
the edge set or disjoint from it. We obtain
\[
 g_m=\frac1{m!}\sum_{\pi\in S_m}2^{b(\pi)},\qquad
 1+\sum_{m\ge1}g_m z^m=\prod_{i\ge1}(1-z^i)^{-c_i}.
\]
For the first identity, count pairs consisting of a labeled graph
and a permutation fixing it. A type with $a$ automorphisms contributes
$(m!/a)a=m!$ pairs. For the second, each connected type of order $i$
can occur with any multiplicity, contributing the factor
$1+z^i+z^{2i}+\cdots$. To evaluate the sum, permutations with
$u_j$ cycles of length $j$ have weight $\prod_j(j^{u_j}u_j!)^{-1}$
in total, allowing for cyclic shifts and permutations of equal-length
cycles. This gives
\[
\begin{array}{c|rrrrrr}
 m&1&2&3&4&5&6\\\hline
 g_m&1&2&4&11&34&156\\
 c_m&1&1&2&6&21&112\\
 2c_m-g_m&1&0&0&1&8&68
\end{array}
\]
The last row counts connected graphs whose complements are also
connected, since a disconnected graph has connected complement.

The unique four-vertex graph in the last row is $P_4$, which is
prime. Of the eight types on five vertices, four have quotient $P_4$,
since it has two vertex orbits and a part of size two can be an edge
or a nonedge. The other four are the prime graphs $P_5,\overline{P_5}$,
the bull and $C_5$. Their primeness is also checked by deleting a
vertex leaving $P_4$ and using the test below.

\begin{theorem}\label{thm:five}
Every nonempty graph of order at most five has EH.
\end{theorem}
\begin{proof}
The cases of order one and two are immediate. Lemma~\ref{lem:cograph}
handles $P_4$. We use three earlier theorems, proved in Section~\ref{sec:five}. For each graph $Q$ below, some $c_Q>0$ satisfies
$h(G)\ge |G|^{c_Q}$ for every nonempty $Q$-free graph $G$.
\begin{itemize}
\item The bull, by Chudnovsky and Safra \cite{bull}.
\item The pentagon, by Chudnovsky, Scott, Seymour and Spirkl \cite{fivehole}.
\item $P_5$, by Nguyen, Scott and Seymour \cite[Theorem~1.2]{nss}.
\end{itemize}
Complementation covers the house $\overline{P_5}$. All decomposable
graphs follow by Theorem~\ref{thm:substitution}, contracting a proper
nonsingleton module and using induction on the order.
\end{proof}

Consider the $68$ six-vertex types in the last row.
For quotient $P_4$ there are eight types with a part of size three,
by the two vertex orbits and four possible graphs on three vertices.
With two parts of size two there are $\binom42 2^2=24$ assignments,
four fixed by path reversal. Thus there are $(24+4)/2=14$ more.
For quotient of order five there are $2(3+3+3+1)=20$ types, by
the numbers of vertex orbits of the four prime graphs in the order
listed above. We are left with $68-8-14-20=26$ prime graphs.
No six-vertex graph is self-complementary since $\binom62$ is odd.
The $130$ nonprime types have EH by Theorems~\ref{thm:substitution}
and~\ref{thm:five}.

\subsection{Identifying the representatives}\label{sec:known}

Here are details to check Table~\ref{tab:cases} by hand. For a prime
graph $Q$ of order at least four, adding a vertex $v$ preserves
primeness exactly when $v$ is neither uniform on $Q$ nor a twin of
a vertex $u$ of $Q$ in the enlarged graph.
Indeed, intersect any proper nonsingleton module with $V(Q)$. The
intersection must be all of $Q$ or a singleton, yielding precisely
these two failures. In the order of the table, skipping the square
with leaves, deleting the displayed vertex gives
\[
 \text{bull},\quad P_5,\quad P_5,\quad P_5,\quad P_5,\quad P_5,
 \quad\text{bull},\quad P_5,\quad C_5,\quad\overline{P_5},
 \quad P_5,\quad C_5 .
\]
In each row the added vertex passes the test by the edge list.
The square with leaves is a connected bipartite graph with no two
vertices having the same open neighborhood, so is prime. A proper
module meeting both sides would have no outside neighbor, and vertices
in a module within one side would have identical neighborhoods.

For distinctness replace the sole eight-edge graph $J$ by its complement.
The degree multisets and triangle counts of the resulting representatives
are different except for $F$ and the house with a leaf. In the latter the
unique leaf is attached at a triangle vertex, whereas in $F$ it is not.
The count now proves exhaustion. The names $N,J,E$, bird and $F$ follow
Tran and Nguyen \cite[Figure~1]{tran} and are used only for this list.
The indices are supplied for comparison and are unnecessary for the proof.

We record how five of the earlier six-vertex results correspond
to the entries of Table~\ref{tab:cases}. We prove each of them
below, so that the classification can be read independently of
the cited papers.
\begin{enumerate}
\item $E$ and the bird. On the path $0,1,2,3,4$ add a vertex
adjacent precisely to $2$, or to $1,2$, respectively. These are
Theorems~1.10 and~1.11 of Huang, Ju and Zhou \cite{hjz}.
\item $F$. On the same path add a vertex adjacent precisely to
$0,1,3$. With $a,b,c,d,e,f$ in place of $0,1,2,3,4,5$, this is
exactly the edge set of Tran and Nguyen \cite[Theorem~1.1]{tran}.
\item $P_6$. Take $t=6$ in Nguyen \cite[Theorem~1.2]{nguyenpaths},
which gives the property for $P_t$ for every $t\ge1$.
\item The net. Theorem~1.1 of \cite{net} gives the property for a
triangle with three pendant paths of lengths $1,1,k$ at distinct
corners, for each fixed $k\ge1$. Take $k=1$.
\end{enumerate}
Section~\ref{xp:sec} treats $E$, the bird and $P_6$.
Theorems~\ref{xp:graphF} and~\ref{xp:net} treat $F$ and the net.
Corollary~\ref{cor:bothleaves} gives a common proof for the two
remaining earlier cases $N$ and $J$.
\section{Two ways to increase a homogeneous set}\label{sec:common}

All the positive proofs below eventually produce one of two outcomes.
One is a set on which the maximum degree in one of the two graphs
$G,\overline G$ is smaller relative to its order. The other is a sequence
of large disjoint sets with all edges, or no edges, between distinct sets.
In the first outcome we repeat the argument on a smaller graph.
In the second we add the contributions of the sets. We give the details
here so that the later arguments need only prove a single step.

A \emph{blockade} is a sequence of disjoint nonempty vertex sets called
blocks. Its length is their number and its width is their minimum size.
We write $(k,w)$-blockade for one of length at least $k$ and width
at least $w$, allowing real lower bounds. A complete (respectively
anticomplete) blockade has every pair complete (respectively anticomplete).
All references to the degree or neighborhood of a vertex in a set count
only vertices of that set.

\subsection{Starting and ending the iteration}

We first recall the fixed-parameter result of R\"odl \cite{rodl}.
It suffices here to use the following elementary proof.
\begin{lemma}\label{lem:fixed}
For each graph $H$ and each $\lambda>0$ there is $\mu>0$ such that
every nonempty $H$-free graph of order $n$ has a $\lambda$-restricted
set of size at least $\mu n$.
\end{lemma}
\begin{proof}
We can suppose $r=|H|\ge2$ and $\lambda<1$. For each $0<\delta<1/2$,
every sufficiently large such graph has two disjoint sets of equal size,
each of size at least $\delta^r n/(10r^2)$, with density at most
$\delta$ in $G$ or $\overline G$. Indeed, start with $r$ disjoint candidate sets of
size $\lfloor n/r\rfloor$ for the vertices of $H$. At each step choose
a vertex in the next set, retaining in each later set those vertices
with the required adjacency to it. We wish to keep at least a $\delta$
fraction in each later set. If no pair as above exists, fewer than
$\delta^r n/(10r^2)$ vertices fail the test for any one later set.
Otherwise the failing vertices and that set give the pair, by averaging
over subsets of the same size in the larger set. Since the candidate
sets have size at least $\delta^{r-1}\lfloor n/r\rfloor$, a choice
is always possible. This would embed $H$.

For fixed $a,b\ge1$ and $\eta>0$, we claim there are $a$ equal-sized
blocks of size at least $cn$ with all pair densities at most $\eta$ in
$G$, or $b$ such blocks in $\overline G$, for a constant $c>0$ and
all large $n$. Induct on $a+b$, taking the whole graph when
$\min(a,b)=1$. Let $c'$ be the smaller of the constants for
$(a-1,b)$ and $(a,b-1)$. Take the preceding pair $X,Y$ with
$\delta\le c'\eta/(a+b)$. If its density is small in $G$, use
$(a-1,b)$ on $X$. The outcome in $\overline G$ already suffices.
In the other outcome append a uniform subset of $Y$ of the common
block size. The expected sum of its densities to the blocks in $X$
is at most $a\delta/c'\le\eta$, so some choice works. If the pair has low
density in $\overline G$, apply $(a,b-1)$ to $G[X]$. The $a$ blocks
in $G$ already suffice, and in the other outcome the same averaging
in $\overline G$ supplies the $b$th block.

Take $a=b=\lceil 8/\lambda\rceil$, $\eta=\lambda/8$. The union
$U$ of the blocks has average degree at most $\lambda|U|/4$ in
one of $G[U]$ and $\overline G[U]$. In that graph at least half
the vertices have degree at most $\lambda|U|/2$, giving the required
set. Decrease $\mu$ for bounded orders.
\end{proof}

\begin{lemma}\label{lem:bootstrap}
Suppose there are constants $B\ge1$ and $\lambda_0>0$ such that for
$0<\lambda\le\lambda_0$ every $\lambda$-restricted $H$-free graph
of order $n\ge\lambda^{-B}$ contains either
\begin{enumerate}[label=\textup{(\roman*)}]
\item a $\lambda^2$-restricted set of size at least $\lambda^B n$, or
\item a complete or anticomplete blockade of some length
$k\ge\lambda^{-1/2}$ and width at least $n/k^{2B}$.
\end{enumerate}
Then $H$ has the Erd\H{o}s--Hajnal property.
\end{lemma}
\begin{proof}
Take $\lambda_0<1/4$ and let $\mu$ be given by Lemma~\ref{lem:fixed}
at $\lambda_0$. Choose $S\ge B$ with $\lambda_0^S\le\mu$ and put
$\kappa=1/(8(S+B+1))$. We prove by induction that
$\alpha(G)\omega(G)\ge n^\theta$ for every nonempty $H$-free $G$,
where
\[
 0<\theta<\min\{\kappa/2,\,1/(2S+2B)\}.
\]
The lower threshold for $n$ below depends only on the fixed parameters,
so $\theta$ may be decreased to handle bounded orders using
$\alpha(G)\omega(G)\ge2$ for $n\ge2$.

For larger $n$ start with $\lambda=\lambda_0$ and a
$\lambda$-restricted set of size at least $\lambda^S n$.
While $\lambda>n^{-\kappa}$ this size exceeds $\lambda^{-B}$.
Outcome (i) allows us to replace $\lambda$ by $\lambda^2$, since
$\lambda^{S+B}\ge(\lambda^2)^S$. In outcome (ii) each block has size
at least $\lambda^S n/k^{2B}\ge n/k^{2B+2S}$. On an anticomplete
blockade the independence numbers add and the full clique number
dominates each block's clique number. On a complete blockade
interchange the two. Thus by induction on the blocks,
\[
 \alpha(G)\omega(G)\ \ge\ k(n/k^{2B+2S})^\theta\ \ge\ n^\theta .
\]
Otherwise successive squaring terminates with
$n^{-2\kappa}<\lambda\le n^{-\kappa}$. In the final set of size
$m\ge n^{1-2\kappa S}$, greedily choose a stable set in whichever
of the induced graph and its complement is $\lambda$-sparse. This gives
$h(G)\ge1/(\lambda+1/m)\ge n^\kappa/2\ge n^\theta$.
This completes the induction, and $h(G)\ge n^{\theta/2}$.
\end{proof}

Here is a useful way to supply the hypothesis. The same iteration
underlies the method of Huang, Ju and Zhou \cite[\S3]{hjz}.

\begin{lemma}\label{lem:bulk}
Suppose that for constants $b\ge4$, $D\ge 4$, all sufficiently small
$y>0$ and every $H$-free graph $G$ of order $n\ge y^{-D}$, the
following holds. Whenever $S\in\{G,\overline G\}$ is $y$-sparse,
there is either
\begin{enumerate}[label=\textup{(\roman*)}]
\item a $y^4$-restricted set of order at least $y^D n$,
\item a complete or anticomplete blockade of length at least $1/y$
and width at least $y^D n$, or
\item disjoint sets $X,Y$ anticomplete in $S$ with
$|X|\ge y^D n$ and $|Y|\ge(1-by)n$.
\end{enumerate}
Then $H$ has the Erd\H{o}s--Hajnal property.
\end{lemma}
\begin{proof}
Let $G$ be a $\lambda$-restricted $H$-free graph and fix
$S\in\{G,\overline G\}$ that is $\lambda$-sparse.
Put $y=\sqrt\lambda$ and $k=\lceil 1/y\rceil$. Apply the hypothesis
up to $k$ times. In case (iii) save $X$ and continue inside $Y$,
keeping the same choice of graph $S$ throughout.
For small $\lambda$ each current graph has order at least
$(1-by)^kn\ge e^{-4b}n$ and maximum degree in $S$ at most
$\lambda n\le ye^{-4b}n$. For $B=D+2$ and $n\ge\lambda^{-B}$ this
order exceeds $y^{-D}$. Each output has size at least
$y^De^{-4b}n\ge\lambda^B n$. If all steps use (iii), the saved sets
give an anticomplete blockade in $S$. In this case and
in (ii) a length $l\ge1/y$ gives $\lambda^B n\ge n/l^{2B}$.
Case (i) has parameter $\lambda^2$. Lemma~\ref{lem:bootstrap} applies.
\end{proof}

\subsection{Counting copies by sampling}

We use the Kleitman--Winston argument \cite{kw} in the form of
\cite[Lemma~12]{bfp} and \cite[Lemma~7.3]{net}.

\begin{lemma}\label{lem:sample}
Fix $0<v\le1$. Let $m$ be sufficiently large in terms of $v$.
If a nonempty set $Z$ contains no $\theta$-restricted set of order
at least $|Z|/m^2$, where $\theta=m^{-v/2}$, then $m$ independent
uniform draws from $Z$ have probability less than $1/2$ of including
$r=\lfloor m^v\rfloor$ distinct vertices forming a clique or a stable set.
\end{lemma}
\begin{proof}
Treat a stable set $I$ of $r$ distinct sampled
vertices first, breaking ties by a fixed order on $Z$. Starting with $Z$, process
a maximum-degree vertex $z$ of the current induced subgraph while
its order is at least $|Z|/m^2$. If $z\notin I$, delete $z$.
If $z\in I$, record one of its sample positions and delete its closed
neighborhood. A record removes more than a $\theta$ fraction, so
the number $j$ of records is at most
$b=\lceil 2\log(m)/\theta\rceil+1$. Given the ordered record positions
and their values, we can reconstruct the final residual by running the same scan,
treating exactly the recorded vertices as members. All the other
$r-j$ chosen positions must land in this residual of relative size
less than $m^{-2}$. For each $j$ there are at most $m^j m^{r-j}$
choices of the ordered record positions and the other positions.
Fix disjoint lists of these positions before exposing any draws. Conditional on the
values at the record positions, the reconstructed residual is fixed.
The other $r-j$ draws are independent and uniform, so the probability
that all lie in this residual is at most $m^{-2(r-j)}$. The same count in the complement handles cliques. The union
bound is at most $2(b+1)m^{2b-r}<1/2$ for large $m$.
\end{proof}

Here is the direction of the polynomial Nikiforov theorem of
Buci\'c, Fox and Pham \cite[Theorem~4]{bfp} that we need.
\begin{lemma}\label{lem:viral}
If $F$ has the Erd\H{o}s--Hajnal property and $f=|F|\ge2$, then for
some $b\ge2$ and every $0<\gamma\le1/2$, every graph on $n\ge1$
vertices has a $\gamma$-restricted set of size at least $\gamma^b n$
or at least $\gamma^b n^f$ labeled copies of $F$.
\end{lemma}
\begin{proof}
Take an exponent $v\in(0,1]$ for $F$ and $m=\lceil\gamma^{-a}\rceil$
where $a\ge 2/v$ is large enough for Lemma~\ref{lem:sample}.
Use $b=f(a+1)+2$. Since $m\le\gamma^{-a-1}$, in the absence of
the first outcome the lemma applies to the entire graph. Also
$n>4m^2$, since otherwise $\gamma^bn\le1$ and a singleton suffices.
The probability of a repeated draw is at most $\binom m2/n<1/8$.
Together with Lemma~\ref{lem:sample} this gives probability at least
$1-1/2-1/8=3/8$ that the draws are distinct and have no homogeneous
subset of size $\lfloor m^v\rfloor$. They must then
contain $F$. If there are $L$ labeled copies, the probability of
sampling one is at most $m^f L/n^f$. Since
$(3/8)m^{-f}\ge\gamma^b$, this proves the claim.
\end{proof}

\begin{lemma}[Adding a leaf in a sparse graph]\label{lem:smallleaf}
Let $F$ have the Erd\H{o}s--Hajnal property, let $p$ be a nonisolated
vertex of $F$, and obtain $H$ by adding a leaf at $p$.
Put $f=|F|$. For $b$ as in Lemma~\ref{lem:viral},
a $y$-sparse $H$-free graph on $n$ vertices with $0<y\le 1/(4f)$ and
$n\ge1/y$ contains either a $y^4$-restricted set of order at least
$y^{4b}n$, or an anticomplete pair $X,Y$ with
$|X|\ge y^{4b}n$ and $|Y|\ge(1-2fy)n$.
\end{lemma}
\begin{proof}
Apply Lemma~\ref{lem:viral} with $\gamma=y^4$.
Unless the first conclusion holds, average the labeled copies of $F$
over the at most $n^{f-1}$ placements of $F-p$. Fix a placement
with at least $y^{4b}n$ extensions and let $X$ be the set of all
choices for $p$. Let $Y$ consist of vertices outside the placement
with no neighbor in it. Since $p$ has a neighbor in $F$, $X,Y$ are
disjoint. Any edge from $X$ to $Y$ would supply the missing leaf,
and at most $(f-1)(1+yn)$ vertices are outside $Y$.
\end{proof}
\section{A neighborhood criterion for adding a leaf}\label{sec:transfer}

Let $G$ be $H$-free and put $J=\overline G$. If $G$ is sparse,
Lemma~\ref{lem:smallleaf} gives the required step. When $J$ is
sparse the same argument would require a leaf of $\overline H$.
We replace that hypothesis by two tests in $G$.

For the first test, let $R,P$ be disjoint vertex sets in $G$.
We call the vertices of $R$ \emph{rows} and those of $P$ \emph{pins}.
The \emph{trace} of a row $z$ on $P$ is $N_G(z)\cap P$.
A \emph{marker edge} for $(R,P)$ is an edge $er$ outside
$R\cup P$ such that $e$ is complete to $P$ and anticomplete to $R$,
and $r$ is anticomplete to $P\cup R$.

\begin{theorem}\label{thm:transfer}
Suppose $H$ is obtained from a graph $F$ with the Erd\H{o}s--Hajnal
property by adding a leaf at a nonisolated vertex $p$. Suppose there
are constants $D\ge1$, $\lambda_*>0$ and a nonempty graph $W$ with
the Erd\H{o}s--Hajnal property such that the following hold for
every $H$-free graph $G$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item\label{it:trace}
If disjoint sets $R,P$ have a marker edge, then
\[
       |\{N_G(z)\cap P:z\in R\}|\le (2+|P|+h(R))^D.
\]
\item\label{it:mix}
Let $0<\lambda<\lambda_*$. Let disjoint sets of the same size $s\ge1$,
each inducing a connected graph in $G$, be indexed by $V(W)$.
Require anticompleteness at each nonedge of $W$. At each edge,
every vertex of either set must have at most $\lambda s$ nonneighbors
in the other. Then no vertex outside the sets is adjacent to more
than half, but fewer than all, of the vertices of each set.
\end{enumerate}
Then $H$ has the Erd\H{o}s--Hajnal property.
\end{theorem}

We give the full reduction. It follows the reversed comb argument
of Nguyen, Scott and Seymour \cite[\S5]{nss}, the use of connected
blocks by Huang, Ju and Zhou \cite[\S\S2--3]{hjz}, and the criterion
in \cite[Theorem~9.3]{net}. The steps below explain the two different
roles of the tests. First, (a) gives disjoint blocks whose pairs are
complete or sparse in $J$. The error on sparse pairs must eventually
be much smaller than a fixed power of the number of blocks.
Then (b) ensures that, on a suitable connected part of one block
in $G$, almost every outside vertex has no neighbor in $J$.

\subsection{The two orientations of a comb}

In $J$ a \emph{rooted comb} consists of disjoint nonempty sets
$B_1,\ldots,B_T$ called teeth, distinct vertices $e_1,\ldots,e_T$
outside them called handles, and a further vertex $r$ called the root.
Among the tooth vertices, $e_i$ is adjacent exactly to $B_i$.
The root is adjacent to all tooth vertices and to no handle.
There is no condition on edges among handles. The length is $T$
and the width is $\min_i|B_i|$.
In $G$ the edge $e_i r$ is a marker for rows in $B_i$ and pins
from any of the other teeth. In particular the pins can belong to
several teeth at once.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.05cm,y=.94cm,thick,pt/.style={circle,fill=black,inner sep=1.7pt},
tooth/.style={draw,rounded corners=3pt,minimum width=8mm,minimum height=6mm,fill=white}]
\foreach \x/\i in {0/1,1.35/2,2.7/3}{
 \node[pt,label=above:$e_{\i}$](e\i) at (\x,2) {};
 \node[tooth](b\i) at (\x,1) {$B_{\i}$};
 \draw (e\i)--(b\i);
}
\node[pt,label=below:$r$](r) at (1.35,0){};
\foreach \i in {1,2,3}{\draw (r)--(b\i);}
\node at (1.35,-.83){$J$};
\begin{scope}[xshift=6cm]
\node[pt,label=above:$e_i$](e) at (0,1.6){};
\node[pt,label=above:$r$](r2) at (2,1.6){};
\node[tooth](p) at (0,.25){$P$};
\node[tooth](row) at (2,.25){$R$};
\draw (r2)--(e)--(p);
\draw[densely dotted] (r2)--(row) (r2)--(p) (e)--(row);
\node at (1,-.83){$G$};
\end{scope}
\end{tikzpicture}
\caption{Left, the prescribed adjacencies in a rooted comb of length
three. Right, the marker for $R\subseteq B_i$ and
$P\subseteq\bigcup_{j\ne i} B_j$. Solid lines indicate adjacency
to all vertices of a set, dotted lines indicate none.
The adjacencies between rows and pins are unrestricted.}
\label{fig:comb}
\end{figure}

\begin{lemma}\label{tr:cells}
Assume condition~\ref{it:trace} of Theorem~\ref{thm:transfer} and put $u=1/(8D)$. For all sufficiently large
integers $m$ the following holds. Given a rooted comb in $J$ of
length $T\ge2$ with all teeth of size $w$, there is either
\begin{enumerate}[label=\textup{(\roman*)}]
\item an $m^{-u/2}$-restricted set of size at least $w/(2m^2)$, or
\item a choice of equal-sized parts of size at least $w/(8m^2)$,
one in each tooth, such that every pair has density in $G$ at most
$8T^2m^{-u}$ or at least $1-8T^2m^{-u}$.
\end{enumerate}
\end{lemma}
\begin{proof}
We use the approximation argument of \cite[Lemma~7.3]{net}.
In a tooth $B_i$ measure the distance between two rows by the
proportion of vertices in the other teeth on which their adjacencies
in $G$ differ. We claim that any set $R$ of $m$ rows at pairwise
distance greater than $m^{-u}$ satisfies $h(R)\ge m^u$.
Take $l=\lceil3m^u\ln m\rceil$ independent uniform draws from
the other teeth. For any given pair of rows the probability that
no draw distinguishes them is at most
$(1-m^{-u})^l\le m^{-3}$. Since $\binom m2m^{-3}<1$, a union
bound gives a choice distinguishing every pair. Let $P$ consist
of the distinct vertices drawn. The edge $e_i r$ is a marker for
$(R,P)$, so if $h(R)<m^u$ then, for sufficiently large $m$,
\[
 2+|P|+h(R)\le 2+l+m^u\le 3m^{2u},\qquad
 m\le(3m^{2u})^D=3^D m^{1/4}<m
\]
by condition~\ref{it:trace}. This contradiction proves the claim.

Suppose (i) fails. In a residual set $Z$ of more than $w/2$ vertices
of a tooth, some closed ball of radius $m^{-u}$ about a member of $Z$
contains at least $|Z|/(4m^2)$ members of $Z$. Otherwise $m$
independent uniform draws from $Z$ have probability at most
$\binom m2/(4m^2)<1/8$ of containing a pair at distance at most
$m^{-u}$, including a repetition. In the complementary event there
are $m$ separated rows. The preceding claim contradicts
Lemma~\ref{lem:sample} for $v=u$ since $|Z|/m^2>w/(2m^2)$.

Remove such a ball intersected with $Z$ as a cell, repeating until
half the tooth is covered. At every step $|Z|>w/2$, so each cell has size at least $w/(8m^2)$ and
diameter at most $2m^{-u}$. Select a cell
in each tooth with probability proportional to its size, independently
between teeth. In each cell choose a uniform representative and an
independent uniform test vertex. Color a tooth pair by the adjacency
of its representatives. Marginally each vertex of a fixed tooth has
probability at most $2/w$ as representative or test vertex.
To bound the average error, choose an ordered pair of distinct
teeth uniformly at random and replace the first representative
by its test vertex. The two vertices belong to the same cell, so
their neighborhoods differ on at most a $2m^{-u}$ fraction of
the other teeth taken together. Given these two vertices, the
second tooth is uniform among the others, and each of its vertices
has probability at most $2/w$ of representing it. The probability
that the adjacency changes is therefore at most $4m^{-u}$.
Replacing the second representative by its test vertex has the
same bound, by independence between teeth. Thus the expected sum
over cell pairs of the fractions of adjacencies disagreeing with
their colors is at most $8\binom T2m^{-u}$. Conditional on the cells
and colors, trimming each cell independently to a uniform subset
of the common minimum size preserves each fraction in expectation.
Some choice has sum at most $8T^2m^{-u}$, which bounds every term.
\end{proof}

\subsection{Improving a sparse pair or increasing the length}

We include the peeling argument of \cite[Lemma~7.4]{net}.
The next lemma applies even when the two sides have very different
sizes. The normalization in its first conclusion lets us use the
lemma on many pairs simultaneously.
\begin{lemma}\label{tr:peel}
Consider a bipartite graph with $m\ge1$ rows and $n\ge1$ columns
of density at most $q_0$, where $0<q_0\le2^{-40}$.
For $0<\xi\le1/4$, at least one of the following holds.
\begin{enumerate}
\item Deleting a fraction at most $2q_0^{1/8}$ on each side
leaves at most $\xi mn/4$ edges and hence density at most $\xi$.
\item Some $j$ distinct rows each have at least $n/j^{13}$
neighbors adjacent to none of the other chosen rows, where
\[
          \tfrac12 q_0^{-1/4}\le j\le(4/\xi)^{1/4}.
\]
\end{enumerate}
\end{lemma}
\begin{proof}
At any stage let $q$ denote the surviving edge count divided by the
\emph{original} $mn$. If $q\le\xi/4$, stop. Otherwise put
$j=\lfloor q^{-1/4}\rfloor$. Remove columns whose current
degree exceeds $q^{1/2}m$, losing at most $q^{1/2}n$ columns.
Among the surviving rows take the set $S$ of rows now having at
least $q^2n$ surviving neighbors. If $|S|<q^{1/8}m$, delete $S$
and repeat. The new normalized count is at most $q^2$.
Thus in these rounds the fraction deleted on each side
is at most
\[
 \sum_{i\ge0}q_0^{2^i/8}\le 2q_0^{1/8}.
\]
If only these rounds occur, the normalized count eventually falls
below $\xi/4$. The surviving sides have at least half their
original sizes, making their actual density at most $\xi$.

If instead $|S|\ge q^{1/8}m$, some edge survives the deletion
of columns, since every row in $S$ has positive degree. Its column
has degree at most $q^{1/2}m$, so $m\ge q^{-1/2}$. Hence
$|S|\ge q^{-3/8}\ge 2j$.
Choose $2j$ distinct rows uniformly in $S$.
Conditional on selecting a row, each remaining neighbor of that
row has probability at most
\[
    (2j-1)\frac{q^{1/2}m}{|S|-1}\le4q^{1/8}
\]
of also being adjacent to another selected row. By Markov's
inequality the conditional chance of losing more than half
its neighbors is at most $8q^{1/8}<1/2$. Some choice has at
least $j$ rows retaining at least $q^2n/2$ private neighbors
each. Their private sets are pairwise disjoint. Since
$q>(j+1)^{-4}$, we have $q^2n/2\ge n/(512j^8)\ge n/j^{13}$ for all $j\ge 32$. Finally
$q_0\ge q>\xi/4$ and $j=\lfloor q^{-1/4}\rfloor$
give the claimed two bounds on $j$.
\end{proof}

We want every pair of blocks in $J$ either to be complete or to
have density at most $x$. We call a pair \emph{incomplete} if it
lacks at least one edge. The initial error depends on the comb
length $T$, but the final bound $x$ on the density of incomplete
pairs can be arbitrarily small even for fixed $T$.

\begin{lemma}\label{tr:clean}
Under the assumptions on $F,H$ and condition \textup{(a)} of
Theorem~\ref{thm:transfer}, there are $B\ge1$ and $T_0\ge4$ with
the following property. Let $G$ be $H$-free and $0<x\le 1/4$.
Suppose $J=\overline G$ contains a rooted comb of length $T_0\le T\le x^{-2}$ and width at least $w>0$.
For some integer $T\le t\le x^{-2}$ there is either a blockade of
length $t$ and width at least $w/t^B$ in $J$ with density at most
$x$ on every incomplete pair,
or a $t^{-5}$-restricted set of size at least $w/t^B$.
\end{lemma}
\begin{proof}
Write $f=|F|$ and use $b$ from Lemma~\ref{lem:viral} for $F$.
Set $c=b+f+1$, $M=20c+40$ and take an integer $P$ with
$Pu>M+4$, where $u$ is from Lemma~\ref{tr:cells}.
We describe one step with current length $t$ and width $w'$,
initially $T$ and the minimum tooth size. Trim the teeth to equal size.
Put
\[
 m=t^P,\quad \gamma=t^{-5},\quad \xi=t^{-M},\quad q=(64t)^{-16}.
\]
Take $T_0$ large enough that $8t^2m^{-u}\le\xi$, $m^{-u/2}\le\gamma$,
$ft\sqrt\xi\le\gamma^c/2$ and $4\xi\gamma^{-2c}\le q$ for $t\ge T_0$.
By Lemma~\ref{tr:cells} we may stop with a $\gamma$-restricted set
of size at least $w'/(2m^2)$ or take one part of size
$V\ge w'/(8m^2)$ in each tooth. Each pair is sparse (density at most
$\xi$) or dense (density at least $1-\xi$), here in $G$.

Delete in each part the vertices with more than $\sqrt{\xi}V$ neighbors in any sparse partner.
Markov's inequality costs at most $t\sqrt{\xi}V$ per part, leaving at least $V/2$.
Apply the bound of Lemma~\ref{lem:viral} at $\gamma=t^{-5}$ in each.
If it gives a restricted subset of size at least $\gamma^{b}V/2$, stop.
Otherwise each part has at least $\gamma^{b}(V/2)^f\ge\gamma^c V^f$ labeled copies.
In each part fix the images of $F-p$ so there are at least $\gamma^c V$ choices for $p$.
Remove from those choices all neighbors of fixed images of sparse partners, losing at most $ft\sqrt{\xi}V\le\gamma^c V/2$.
Now sparse pairs are anticomplete in $G$, since an edge between surviving choices would supply a leaf at $p$ adjacent to no other image.
Trim to a common minimum $V'\ge\gamma^c V/2$.
Formerly dense pairs have $J$-density at most $4\xi\gamma^{-2c}\le q=(64t)^{-16}$.

For each of the latter pairs apply Lemma~\ref{tr:peel} in $J$ at $q,x$.
If all give deletions, take their union in each part.
At most $2tq^{1/8}V'<V'/2$ vertices are lost per part and the surviving edge count is at most $x(V')^2/4$ per such pair.
Thus its density is at most $x$, and complete pairs in $J$ remain complete.
Otherwise one pair gives $j$ handles on one side with disjoint private neighbor sets in $J$ on the other side of size at least $V'/j^{13}$ each, where
\[
               t^2\le q^{-1/4}/2\le j\le(4/x)^{1/4}\le x^{-2}.
\]
These give a new rooted comb in $J$.
The old handle of the tooth containing the new teeth is adjacent in $J$ to every new tooth vertex and to no new handle, so it serves as the new root.

In each step a stopping size is at least $w'/t^C$, and a transition has width at least $w'/(t^C j^{13})$, for example with $C=2P+5c+10$ and sufficiently large $T_0$.
The tooth sizes are integers, and their real lower bounds may be less than one.
For successive lengths $t_0=T,\ldots,t_d$, we have $t_i\le t_d^{2^{i-d}}$, so there are finitely many steps and $\sum_{i=0}^d\log t_i<2\log t_d$.
The final size is at least $w/t_d^{2C+26}$.
This proves the assertion with $B=2C+26$.
\end{proof}

\subsection{Finding a comb}

We give the sparse graph argument of \cite[Lemma~5.2]{nss}
and \cite[Lemma~2.10]{hjz}, with a direct proof of the comb
selection step. The latter has its origins in
\cite{tomon,pt,fivehole}.

\begin{lemma}\label{tr:extract}
Suppose $0<x\le y\le2^{-10}$ and $J$ is $y^3$-sparse of order
$n\ge y^{-4}$. Then one of the following holds.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $J$ is $2y^4$-sparse.
\item There are disjoint sets $X,Y$ with $|X|\ge y^4n$,
$|Y|\ge(1-4y)n$ and every vertex of $Y$ having at most $x|X|$
neighbors in $X$.
\item There is a rooted comb of length $y^{-1}\le T\le x^{-2}$
and width at least $y^4n/T^2$.
\end{enumerate}
\end{lemma}
\begin{proof}
If (i) fails, take a vertex $r$ with neighborhood $N$ of size at
least $2y^4n$. Let $U$ consist of vertices outside $N\cup\{r\}$
with at most $y^2|N|/2$ neighbors in $N$. Since at most $2yn$
vertices fail the degree test, $|U|\ge(1-3y)n$.
If $X\subseteq N$ consists of the vertices with at most $x^2|U|$
neighbors in $U$, all but at most $x|U|$ vertices of $U$ have at
most $x|X|$ neighbors in $X$. Thus unless (ii) holds,
$B=N\setminus X$ has size $m\ge |N|/2\ge y^4n$. Each member of
$U$ has at most $y^2m$ neighbors in $B$.

Greedily choose a vertex of $U$ covering as many as possible of the
still uncovered vertices of $B$ by adjacency. Each step covers at
least an $x^2$ fraction of the remainder by averaging. Stop when at
least $m/2$ vertices are covered. This takes at most $\lfloor x^{-2}\rfloor$
steps since $(1-x^2)^{\lfloor x^{-2}\rfloor}\le e^{-1+x^2}<1/2$.

Group the steps according to whether the newly covered number lies
in $(\delta m,2\delta m]$, for $\delta=2^{-i-1}y^2$, $i\ge0$.
Some group has $l\ge32/\sqrt\delta$ steps, since otherwise the total
covered would be less than
$64m\sum_{i\ge0}\sqrt{2^{-i-1}y^2}<m/2$.
The greedy maxima are nonincreasing, since the uncovered set only
shrinks. Thus the steps in this group are consecutive. Just before
its first step all its handles are available, so each has at most
$2\delta m$ neighbors still uncovered.
Designate the newly covered vertices at each step as its private
candidates. Retain each handle of the group independently with
probability $1/8$. The expected number retained is $l/8$.
The expected number of incidences of retained handles with other
retained handles' candidates is at most $2l\delta m/64$.
Discard retained handles losing more than half of $\delta m$
candidates to such incidences. The expected number left is at least
$l/8-l/16=l/16$. Thus we may keep $T\ge2/\sqrt\delta\ge1/y$
handles, each with at least $\delta m/2\ge m/T^2$ private neighbors.
They form the desired comb with root $r$.
\end{proof}

\subsection{Increasing the number of blocks}

We next make the lower bound for the length independent of the
initial sparsity. The point of the first step is that we can
improve a restriction parameter $z$ to at most $z^{11/10}$ while
losing only a fixed power of $z$. If a much longer comb interrupts
this procedure we charge the loss to its length instead.

\begin{lemma}\label{tr:one}
There are constants $d\ge8$ and $x_0>0$ such that, under the
assumptions of Lemma~\ref{tr:clean}, for $0<x\le x_0$ and
$n=|J|\ge x^{-d}$ there is either
\begin{enumerate}[label=\textup{(\roman*)}]
\item an $x$-restricted set of size at least $x^d n$, or
\item a blockade in $J$ of length $2\le k\le1/x$ and width at least
$n/k^d$ with density at most $x$ on every incomplete pair.
\end{enumerate}
\end{lemma}
\begin{proof}
Let $B,T_0$ be as in Lemma~\ref{tr:clean}, and $f,b$ as in
Lemma~\ref{lem:smallleaf}. Put $a=\max(4,2f)$,
$A=\max(9,4b,B+6)$, $C=A+2$ and take a fixed
$c\le\min(2^{-10},1/T_0,e^{-4a})$, $c>0$.

First take $x\le y\le c$ and suppose $J$ is $cy^3$-restricted
of order $n\ge x^{-C}$. Choose $K\in\{G,J\}$ that is
$cy^3$-sparse and keep this choice fixed. Every induced subgraph
of $K$ of order $m\ge cn$ is $y^3$-sparse and has $m\ge x^{-A}$.
At each step apply Lemma~\ref{lem:smallleaf} at $y$ if $K=G$
and Lemma~\ref{tr:extract} if $K=J$.
Either we obtain a $2y^4$-restricted set of size at least $y^A m$,
or a comb, or a pair $X,Y$ such that
\[
 |X|\ge y^A m,\qquad |Y|\ge(1-ay)m,
\]
where $Y$ is complete to $X$ in $J$ or each vertex of $Y$ has
at most $x|X|$ neighbors there. In the pair outcome save $X$ and
continue inside $Y$. Through $\lceil 1/y\rceil$ steps the remaining
order is at least $(1-ay)^{\lceil1/y\rceil}n\ge e^{-4a}n\ge cn$,
taking $c$ small. If all steps give pairs, every incomplete pair
of saved sets has density at most $x$ in $J$, since each later
set is contained in the earlier $Y$. In the comb outcome the width is at
least $y^4m/T^2\ge m/T^6$, since $T\ge1/y$, so
Lemma~\ref{tr:clean} applies. Using $c\ge y$, we obtain in all
cases one of
\begin{align}
 &\text{a $2y^4$-restricted set of size at least $y^Cn$},\label{tr:onea}\\
 &\text{a $(k,n/k^C)$-blockade in $J$ of density at most $x$ on incomplete pairs},
 \label{tr:oneb}\\
 &\text{a $k^{-5}$-restricted set of size at least $n/k^C$},
 \label{tr:onec}
\end{align}
where $1/y\le k\le x^{-2}$ in the last two lines.

Fix $S=3C+3$, $\xi=c^{10}$, and $0<x<c^3$. In a
$\xi$-restricted graph of order $n\ge x^{-C-4S}$, start with
$\lambda=\xi$ and the whole graph. Maintain a $\lambda$-restricted
subgraph of size at least $\lambda^S n$. While
$\lambda>x^{10/3}$ put $y=\lambda^{3/10}$. Then
$x< y\le c$ and $\lambda\le cy^3$ since
$\lambda^{1/10}\le c$. The current order exceeds $x^{-C}$.
Apply the preceding alternatives inside the current subgraph. A
blockade of length $k\ge y^{-1}$ has width at least
$n/k^{C+10S/3}$, since $\lambda^S=y^{10S/3}\ge k^{-10S/3}$.
For the first restricted alternative put $\lambda'=y^{11/3}$, which
is at least $2y^4$, and observe
$y^{C+10S/3}\ge y^{11S/3}=(\lambda')^S$.
For the last put $\lambda'=k^{-5}$. Its retained fraction of $n$
is at least $k^{-C-10S/3}\ge k^{-5S}$. Both updates preserve the
invariant and give $\lambda'\le\lambda^{11/10}$. Hence the process
terminates. Since $\xi>x^{10/3}$, the final update is of one of these
two forms. It gives $\lambda'\ge x^{11/3}$ in the first case and
$\lambda'\ge x^{10}$ in the last. We have obtained an $x$-restricted
set of size at least $x^{10S}n$, or a $(k,n/k^L)$-blockade in $J$
with density at most $x$ on incomplete pairs, for
$c^{-1}\le k\le x^{-2}$ and
$L=C+10S/3$.

Finally Lemma~\ref{lem:fixed} at $\xi$ supplies the initial set in
an arbitrary $J$ with size at least $\mu n$. Take $x_0<\min(\mu,c^3)$
and $d>\max\{10S+1,C+4S+1,4L+\log(1/\mu),8\}$. For $n\ge x^{-d}$
the size is sufficient to start. In the blockade outcome keep
$l=\lfloor\sqrt k\rfloor$ blocks. Since $k\ge1/c$, we have
$2\le l\le 1/x$ and $k<(l+1)^2\le l^4$.
Their width is at least $\mu n/k^L\ge n/l^d$.
The restricted outcome has size at least $\mu x^{10S}n\ge x^dn$.
\end{proof}

For completeness we include the refinement of \cite[Theorem~6.1]{nss}
used in \cite[Lemma~9.2]{net}. The edges that belong to complete
pairs must be kept separate in this argument.

\begin{lemma}[Layout refinement]\label{lem:global-layout}
Let $d\ge1$, $0<\varepsilon<1/2$, $x=\varepsilon^{5d}$ and
$n=|J|\ge\varepsilon^{-10d^2}$. Suppose every induced subgraph $F$
of $J$ of size at least $\varepsilon^d n$ contains, for some
integer $2\le k\le x^{-1}$, a $(k,|F|/k^d)$-blockade with density
at most $x$ on incomplete pairs. Then $J$ has an
$(\varepsilon^{-1},\varepsilon^{10d^2}n)$-blockade with density at
most $\varepsilon^d$ on incomplete pairs.
\end{lemma}
\begin{proof}
We adapt the layout construction of \cite[Theorem 6.1]{nss}.
Take disjoint blocks $A_i$ and a graph on their indices with
every index edge representing a complete pair. Among all unordered
pairs of distinct vertices of $J$, call a pair decided unless both
lie in the same block. Thus pairs meeting vertices outside the blocks
are decided. A decided pair is wrong if it is an edge across two
blocks whose indices are nonadjacent. Maximize the number of blocks
subject to
\[
 |A_i|\ge\varepsilon^{2d}n,\qquad
 \sum_i |A_i|^{1/d}\ge n^{1/d},\qquad
 \#\{\text{wrong pairs}\}\le x\,\#\{\text{decided pairs}\}.
\]
The single block $V(J)$ is feasible. If there are at least
$\varepsilon^{-1}$ blocks, every nonedge pair of indices has density
at most $xn^2/(\varepsilon^{2d}n)^2=\varepsilon^d$. Otherwise a
largest block $A$ has size at least $\varepsilon^d n$ by the sum
condition. Take exactly $k$ blocks $B_i$ in $A$ from the hypothesis.
If $k\ge\varepsilon^{-1}$, they already have width
$\varepsilon^d x^d n\ge\varepsilon^{10d^2}n$ and qualify.
If $k<\varepsilon^{-1}$, replace $A$ by these $B_i$, retaining its
old index adjacencies and joining two of its new indices precisely
for a complete pair. Each new block has size at least
$\varepsilon^d|A|$ and the sum of their $1/d$ powers is at least
$|A|^{1/d}$. All previously decided pairs stay decided, and no such
pair becomes newly wrong. Among newly decided pairs only those across
incomplete pairs of $B_i$ can be wrong, and at most an $x$ fraction
of each such pair is wrong. This increases the number of blocks
while preserving every constraint, a contradiction.
\end{proof}

\subsection{A vertex mixed on many blocks}

\begin{proof}[Proof of Theorem~\ref{thm:transfer}]
It remains to verify Lemma~\ref{lem:bulk} for sufficiently small $y$.
If $G$ is $y$-sparse, this follows from Lemma~\ref{lem:smallleaf}.
Suppose $J$ is $y$-sparse. Let $\rho>0$ be an exponent for $W$,
take $a\ge7$ with $(a-1)\rho\ge5$, and put
\[
 \varepsilon=y^a,\qquad l=\lceil1/\varepsilon\rceil,\qquad
 x=\varepsilon^{5d},
\]
where $d\ge8$ is given by Lemma~\ref{tr:one}. We can suppose
$x\le x_0$, $\varepsilon<\lambda_*$ and
$n=|G|\ge \varepsilon^{-10d^2-5}$. For every induced subgraph
$J'$ of $J$ of order at least $\varepsilon^d n$, its order is
at least $x^{-d}$. By Lemma~\ref{tr:one}, either some such graph
gives an $x$-restricted set of size at least
$\varepsilon^{5d^2+d}n$, sufficient for (i) of Lemma~\ref{lem:bulk},
or all give the blockades required by Lemma~\ref{lem:global-layout}.
In the latter case take $l$ blocks of size at least
$m=\lceil \varepsilon^{10d^2}n\rceil$ with each pair complete
or of density at most $\varepsilon^d$ in $J$. Trim each to size $m$
by independent uniform
sampling. The expected sum of densities on the pairs designated
sparse is at most $\binom l2\varepsilon^d$. Consequently we may
and do use the bound $2\varepsilon^{d-2}$ on each such pair after
trimming.

In each block remove vertices with more than $\varepsilon^3m$
neighbors in $J$ in any sparse partner. Fewer than
$2l\varepsilon^{d-5}m\le4\varepsilon^2m$ need be removed, so at
least $m/2$ remain. Put $s=\lfloor m/(4l)\rfloor\ge\varepsilon^2m$.
If any remaining block has all components in $G$ smaller than $s$,
gather whole components until their total size reaches $s$, and
repeat. Each group uses fewer than $2s$ vertices, so this gives
$l$ pairwise anticomplete blocks of size at least $s$ in $G$.
This suffices for (ii) of Lemma~\ref{lem:bulk}.
Otherwise choose a connected set $B_i$ of size exactly $s$ in each
block in $G$, by growing a connected set one vertex at a time.
On any sparse pair of $J$ each vertex has at most
$\varepsilon^3m\le\varepsilon s$ neighbors in the other set.

Form the index graph $Z$ on $\{1,\ldots,l\}$ by joining the sparse
pairs of $J$. For a vertex $v$ outside the $B_i$, let $I(v)$ be the
indices $i$ with $0<|N_J(v)\cap B_i|<s/2$. These are precisely the
indices at which $v$ is adjacent in $G$ to more than half but fewer
than all vertices. By (b), $Z[I(v)]$ is $W$-free. If any
$|I(v)|\ge yl$, take $p\ge(yl)^\rho\ge y^{-5}$ homogeneous indices
there. On the union of their sets, $G$ or $J$ has maximum degree at
most $(1/p+\varepsilon)ps\le y^4ps$. This gives (i).
Otherwise double counting gives $i$ with at most $yn$ outside
vertices $v$ satisfying $i\in I(v)$. At most $2yn$ vertices have
at least $s/2$ neighbors in $B_i$ in $J$, by the maximum degree bound.
Finally $\sum_j|B_j|=ls\le m/4\le yn$. Thus $X=B_i$ is anticomplete
in $J$ to a set $Y$ of size at least $(1-4y)n$, giving (iii).

Throughout this proof the size bounds required in Lemma~\ref{lem:bulk}
hold, for example, with its exponent
$\max\{4b,a(10d^2+5)\}$ and its constant $\max\{4,2|F|\}$, where
$b$ is the exponent in Lemma~\ref{lem:smallleaf}. This proves the
theorem.
\end{proof}
\section{The cases through order five}\label{sec:five}
We now prove the three inputs of Theorem~\ref{thm:five}. None of the
arguments leading to Theorem~\ref{thm:transfer} needs these inputs.
The point of including the proofs is that the same two elementary
operations, selecting private neighbors and adding the products
$\alpha\omega$, will also be used at order six.

\subsection{The bull and the path}

For the bull \cite{bull}, note that its complement is also a bull.
Deleting a leaf leaves a graph of order four, with EH by
Lemma~\ref{lem:cograph} and Theorem~\ref{thm:substitution}.
The neighbor of the leaf is nonisolated after deletion. If $G$ is
bull-free then so is $\overline G$. Thus Lemma~\ref{lem:smallleaf}
applies whenever one of $G,\overline G$ is sparse, as required in
Lemma~\ref{lem:bulk}.

For the five-vertex path \cite{nss}, delete an end, leaving $P_4$.
We check Theorem~\ref{thm:transfer}. If two rows $a,b$ are adjacent
and a pin $p$ is adjacent to $a$ but not to $b$, the path
$r,e,p,a,b$ is induced. Indeed, $r$ has no other neighbor there,
$e$ has no neighbor among the rows, and $pb$ is absent. Thus one
row per trace gives a stable set. For (b) take two nonadjacent
indices. An outside vertex $z$ mixed on each of their connected
sets distinguishes the ends of an edge in each. These edges,
joined through $z$ at their ends adjacent to $z$, give $P_5$ since
the sets are anticomplete. This proves the path case.

\subsection{The pentagon}

We give the argument of Chudnovsky, Scott, Seymour and Spirkl
\cite[3.1 and 4.4]{fivehole}, using the selection calculation from
Lemma~\ref{tr:extract}. The root will now be adjacent to the handles
and anticomplete to the teeth. This reversal is what makes the
pentagon proof shorter than the proof for a pentagon with a leaf.

\begin{lemma}\label{lem:pentcover}
Let $U,V$ be disjoint sets with every member of $V$ adjacent to
some vertex of $U$, and suppose each vertex of $U$ has at most
$\Delta$ neighbors in $V$. For any $M>\Delta$, either
$|V|\le 160\sqrt{M\Delta}$ or there are $t\ge2$ vertices of $U$,
each with at least $M/t^2$ neighbors in $V$ adjacent to none
of the others.
\end{lemma}
\begin{proof}
For $\Delta>0$ cover $V$ greedily with neighborhoods of vertices
of $U$. Group the steps by the number of newly covered vertices,
in intervals $(d,2d]$ with $d=2^{-i-1}\Delta$, $i\ge0$.
If all groups have fewer than $32\sqrt{M/d}$ steps, then
$|V|\le64\sqrt M\sum_i\sqrt{2^{-i-1}\Delta}<160\sqrt{M\Delta}$.
Otherwise the independent selection with probability $1/8$ in the
last paragraph of the proof of Lemma~\ref{tr:extract} gives at
least $t\ge 2\sqrt{M/d}$ of these vertices with at least $d/2$
private neighbors each, as required. If $\Delta=0$ then $V$ is empty.
\end{proof}

\begin{proof}[Proof of the pentagon case of Theorem~\ref{thm:five}]
Fix $\eta=2^{-24}$ and let $\delta$ be the constant in
Lemma~\ref{lem:fixed} for $C_5$ at $\eta$. Choose $0<\tau<1/2$
so small that
\[
  2^{1-2\tau}\delta^\tau>1,\qquad
  2^{1-1/\tau}/\delta+
       (\eta+160\sqrt\eta)(\eta\delta)^{-\tau}<1.
\]
Suppose $G$ is a smallest $C_5$-free graph for which
$\alpha(G)\omega(G)<n^\tau$, $n=|G|$. Then $n>2^{1/\tau}$.
Since $C_5$ is self-complementary, we may replace $G$ by
$\overline G$ if necessary to obtain an $\eta$-sparse set $X$ of
size $M\ge\delta n$.
There cannot be $t\ge2$ pairwise anticomplete sets of size at
least $M/t^2$. Otherwise by minimality the sum of their products
$\alpha\omega$ would give
\[
       \alpha(G)\omega(G)\ge t(M/t^2)^\tau
             \ge 2^{1-2\tau}\delta^\tau n^\tau.
\]

Starting with $X$, repeat the following operation until nothing
remains. Choose a vertex $v_i$ of maximum degree in the remaining
set, write $A_i$ for its neighborhood there, and choose a largest
stable set $U_i$ in $A_i$. Let $V_i$ be the vertices in the
remaining set outside $\{v_i\}\cup A_i$ with a neighbor in $U_i$.
Delete $\{v_i\}\cup A_i\cup V_i$.

Put $\Delta_i=|A_i|$. Lemma~\ref{lem:pentcover} applies to
$U_i,V_i$ with $\Delta=\Delta_i\le\eta M$ by the maximum-degree
choice. If it gives $t$ handles with private sets, these sets are
pairwise anticomplete. Indeed, let $u,u'$ be two handles with
adjacent private neighbors $w,w'$ respectively. Then
$v_i,u,w,w',u',v_i$ is a pentagon. The missing edges are $uu'$ by
stability, $v_iw,v_iw'$ by definition of $V_i$, and $uw',u'w$ by
privacy. This is impossible, and so are $t$ such anticomplete sets.
It follows that $|V_i|\le160\sqrt{M\Delta_i}$.

The vertices $v_i$ form a stable set and the union of the $U_i$
is also stable. By minimality, $|U_i|\omega(G)\ge\Delta_i^\tau$
(the assertion is trivial for an empty neighborhood). Consequently,
writing $x_i=\Delta_i/M$, the number of steps is at most $n^\tau$
and $\sum_i x_i^\tau\le\delta^{-\tau}$. Summing the sizes deleted
and using $x_i\le\eta$ gives
\[
 \begin{split}
 1&\le n^\tau/M+\sum_i\big(x_i+160\sqrt{x_i}\big)\\
  &\le 2^{1-1/\tau}/\delta+
       (\eta+160\sqrt{\eta})(\eta\delta)^{-\tau}<1 .
 \end{split}
\]
This contradiction proves the bound with exponent $\tau/2$ for $h$.
\end{proof}

\subsection{Two six-vertex consequences}

\begin{corollary}\label{cor:bothleaves}
Let $H$ be a prime graph on six vertices having a vertex of degree
one and a vertex of degree four. Then $H$ has the Erd\H{o}s--Hajnal
property.
\end{corollary}
\begin{proof}
Both $H$ and $\overline H$ have a leaf. In each graph its neighbor
has another neighbor, since a component of order two is a module.
Both leaf deletions have EH by Theorem~\ref{thm:five}. For an
$H$-free graph $G$, apply Lemma~\ref{lem:smallleaf} to $G$ with
target $H$ or to $\overline G$ with target $\overline H$, whichever
graph is sparse. Taking the larger of the two size exponents gives
Lemma~\ref{lem:bulk}(i) or (iii), as required.
\end{proof}

This is the case of the two-deletion argument of Nguyen, Scott and
Seymour \cite[Theorem~7.8]{ordered} that we need. It gives the two
graphs $N,J$ in Table~\ref{tab:cases}.
\begingroup
\section{A square with leaves at adjacent corners}\label{lf:squaresec}

\begin{theorem}\label{thm:square}
A square with one private leaf at each of two adjacent corners has
the Erd\H{o}s--Hajnal property.
\end{theorem}

In this section $H$ is the graph in Theorem~\ref{thm:square}.
Here and in the next two sections we apply Theorem~\ref{thm:transfer}
in the original $H$-free graph $G$. In the trace problem we have
disjoint sets $R$ of rows and $P$ of pins, and an edge $er$ outside
them. The vertex $e$ is complete to $P$ and anticomplete to $R$,
and $r$ is anticomplete to both. Put
\[
 n=|P|,\qquad h=h(G[R]),\qquad U=n+h+2,\qquad W_a=N_G(a)\cap P\quad(a\in R).
\]
We may assume $n,h\ge1$, since otherwise there is at most one trace.
We make no assumption on the adjacencies among the pins.

Given two sets of rows separated by a pin, we first partition the
edges between them into complete rectangles whose number is polynomial
in $h$. We then use this partition to bound the rank of the
adjacency matrix between the sets. Applying the rank bound to
every pair of positions in a fixed ten-vertex graph controls the
number of different sets of pins missed by copies of that graph
and, in turn, the number of traces.

\subsection{A partition of the crossing edges}

Let $D_s$ be the graph formed by substituting a stable set of
size $s$ at each vertex of a pentagon. Its five stable sets,
called layers, are indexed cyclically modulo five. Consecutive layers
are complete to one another and other distinct layers are anticomplete.
For each fixed $s$, the graph $D_s$ has EH by
Theorems~\ref{thm:five} and~\ref{thm:substitution}.

\begin{lemma}\label{lf:single}
No vertex outside a copy of $D_2$ in $G$ is adjacent to exactly one
vertex of the copy.
\end{lemma}
\begin{proof}
Suppose $x$ has the unique neighbor $v$ there. Number the layer of $v$
as $0$, let $v'$ be its other vertex and take $z_j$ from layer $j$ for
$j=1,2,4$. Then $v,z_1,v',z_4,v$ is a square, with diagonals $vv'$
and $z_1z_4$ absent. The nonadjacent vertices $x,z_2$ are private leaves
at $v,z_1$ respectively, since $z_2$ has no neighbor in layers $0,4$.
This gives $H$.
\end{proof}

A rectangle between two disjoint sets $A,B$ is a product $X\times Y$
with $X\subseteq A$ and $Y\subseteq B$. It is complete if all the
corresponding edges are present.

\begin{lemma}\label{lf:rectangles}
Suppose a pin $p$ is complete to $A\subseteq R$ and anticomplete
to $B\subseteq R$, where $A,B$ are disjoint. For an absolute constant
$\sigma>0$ the edges between $A$ and $B$ can be partitioned into at most
\[
                    L=2h(4h+1)h^{1/\sigma}
\]
complete rectangles.
\end{lemma}
\begin{proof}
First consider two nonadjacent vertices $a,a'\in A$ and two
nonadjacent vertices $b,b'\in B$. There cannot be exactly three edges
between the pairs. If $a'b'$ is the missing edge, the square
$p,a',b,a,p$ has missing diagonals $pb,a'a$. The vertex $e$ has only
$p$ as a neighbor on the square, while $b'$ has only $a$, and $eb'$
is absent. This is $H$.

For an edge $ab$ from $A$ to $B$, let $X$ be the co-component of
$G[A\cap N(b)]$ containing $a$ and $Y$ the co-component of
$G[B\cap N(a)]$ containing $b$. If $b'\in Y$ is nonadjacent to $b$,
the first co-component for $ab'$ equals $X$. Indeed, follow a path
of nonedges from $a$ to any member of $X$ within $X$. Whenever $b'$
is adjacent to a vertex on this path, it must be adjacent to the
next, by the three-edge prohibition. This gives one inclusion, and
interchanging $b$ and $b'$ gives the other. Repetition along a path
of nonedges in $Y$ gives the same conclusion for every $b'\in Y$.

Thus $X\times Y$ is complete. Starting from $ab'$ and applying the
same argument on the other side shows that every $a'b'$ in this
rectangle yields the identical rectangle. Hence the rectangles
partition the edges. At any one vertex their opposite sides are
distinct co-components of its neighborhood on the other side,
so they are pairwise complete. By choosing one vertex from each we
see that at most $h$ rectangles contain any given vertex.

Suppose there are $l>0$ rectangles. Choose one edge in each.
Greedily taking an edge and deleting all chosen edges incident with
its ends gives a matching of size at least $l/(2h)$. Denote its
edges by $a_i b_i$, with rectangles $X_i\times Y_i$. We keep a
submatching in which, for distinct indices $i,j$,
\begin{equation}\label{lf:cross}
 a_i b_j\in E(G)\quad\Longrightarrow\quad
 a_i a_j\in E(G)\ \text{ and }\ b_i b_j\in E(G).
\end{equation}
Indeed, if $a_i b_j$ is present but $b_i b_j$ absent, then
$b_j\in Y_i$. For fixed $j$ this occurs at most $h$ times.
If $a_i b_j$ is present but $a_i a_j$ absent, then $a_i\in X_j$,
which occurs at most $h$ times for fixed $i$. In the graph joining
indices of any such exception, every induced subgraph has average
degree at most $4h$. Deleting a vertex of degree at most $4h$ at
each step and coloring in reverse order gives a $(4h+1)$-coloring.
A largest color class retains at least $l/(2h(4h+1))$ indices.

We show that the retained $b_i$ contain no $D_s$ for a sufficiently
large absolute $s$. Suppose there is such a copy, with vertices
$v_{d,t}$ numbered $1\le t\le s$ within each layer $d$. For $v=b_i$
write $a(v)=a_i$. Color a pair of numbers $t<t'$ by the $50$
adjacency bits of the pairs
\[
 a(v_{d,t})v_{d',t'},\qquad a(v_{d',t'})v_{d,t}
 \qquad(0\le d,d'\le4).
\]
Take $s$ large enough that Ramsey's theorem gives ten numbers of
one color. Use the two smallest in layer zero, the next two in
layer one, and so on. This selects a $D_2$. For distinct layers
$d,d'$ the adjacency of $a(v)$ to $w$ is now constant over
$v$ in layer $d$ and $w$ in layer $d'$.

For each selected $v$, the vertex $a(v)$ is adjacent to $v$ but
neither to the twin of $v$ in $D_2$ nor to any vertex of either
nonconsecutive layer, by~\eqref{lf:cross}. It is complete to at least
one neighboring layer by Lemma~\ref{lf:single} and the uniformity
above. If complete to both, number the layer of $v$
as $0$, use $v'$ for the twin and choose $z_j$ in layer $j$ for
$j=1,2,4$. Then $a(v),z_4,v',z_1,a(v)$ is a square with missing
diagonals $a(v)v',z_4z_1$. The pin $p$ is adjacent only to $a(v)$
on this square. The vertex $z_2$ is adjacent only to $z_1$ there
and is nonadjacent to $p$, giving $H$.

By the uniformity between distinct layers, each layer $d$ has a
unique neighboring layer $f$ such that, for every $v$ in $d$,
$a(v)$ is complete to $f$ and anticomplete to the other neighboring
layer of $d$. Draw the arrow $d\to f$. Follow two arrows
$d\to f\to g$, allowing $d=g$. Take a path $z_1,z_2,z_3,z_4$ in
four consecutive layers with $z_2$ in $f$ and $z_3$ in $g$. The
layer $d$ contains $z_1$ or $z_3$. Take unused vertices $v,w$ from
$d,f$ respectively. Now $a(v)$ is adjacent to $w$, so
\eqref{lf:cross} gives $a(v)a(w)\in E(G)$. On the path, $a(v)$ is
adjacent only to $z_2$ and $a(w)$ only to $z_3$. Thus
$a(v),z_2,z_3,a(w),a(v)$ is a square with absent diagonals
$a(v)z_3,a(w)z_2$. The two nonadjacent vertices $z_1,z_4$ are
private leaves at $z_2,z_3$, a contradiction.

Taking $\sigma$ to be an EH exponent of this fixed $D_s$ now gives
$l/(2h(4h+1))\le h^{1/\sigma}$ as required.
\end{proof}

\subsection{Counting traces by matrix rank}

Keep one representative of each trace and work first with all
representatives of a fixed trace size. Their traces are pairwise
incomparable. To a copy $C$ of $D_2$ among them assign the set
\[
                  K(C)=P\setminus\bigcup_{a\in C}W_a.
\]
Write $q$ for the number of distinct sets $K(C)$ and let $\eta$
be an EH exponent of $D_2$. The number of representatives at this
trace size is at most
\begin{equation}\label{lf:assign}
                         h^{1/\eta}(1+nq).
\end{equation}
Indeed, the rows in no copy induce a $D_2$-free graph. For every
other row $a$ choose an inclusion-maximal $K(C)$ among copies
containing $a$, and a pin outside $K(C)$ nonadjacent to $a$.
Such a pin exists since every other row in $C$ has a trace
incomparable to $W_a$. Rows with the same two choices induce no
$D_2$, since all its vertices would miss every pin of the assigned
set and also the extra pin. This would contradict maximality.

Choose one copy per distinct set $K(C)$. Use the vertices of a fixed
labeled $D_2$ as positions in each copy, and let $u_i$ be the row
in position $u$ of copy $i$. For each ordered pair of distinct
positions $u,v$ choose a pin adjacent to $u_i$ and nonadjacent
to $v_i$. Partition the copies according to all $90$ choices, into
at most $n^{90}$ classes.

Fix a class of $m$ copies. For distinct $u,v$, let $M_{uv}$ be the
$m$ by $m$ zero-one matrix with entry $ij$ equal to the adjacency
of $u_i$ and $v_j$. A single pin is complete to the $u$-list and
anticomplete to the $v$-list. In particular the lists are disjoint.
By Lemma~\ref{lf:rectangles}, $M_{uv}$ has real rank at most $L$.
Indeed, on the two underlying sets its matrix is the sum of at most
$L$ rectangle indicators of rank one, and repeating rows or columns
does not increase rank.

If $uv$ is an edge of $D_2$ keep $M_{uv}$, and otherwise subtract
it from the all-ones matrix. Multiply the resulting $90$ matrices
entrywise. Their product $M$ has rank at most $(L+1)^{90}$.
To see this, decompose each factor as a sum of at most $L+1$
rank-one matrices and expand. The entrywise product of outer
products is itself an outer product.

We claim that $M$ is the identity. Its diagonal is all ones by the
definition of a copy. It is symmetric since both orders of each pair
of positions occur. If $i\ne j$, we may interchange them so that some
pin $x$ belongs to $K(C_j)\setminus K(C_i)$. Choose $u_i$ adjacent
to $x$. If $M_{ij}=1$, replacing $u_j$ by $u_i$ in copy $j$ would
give another induced $D_2$. All nine required relations are
preserved, and the separating pins ensure that $u_i$ differs from
the other nine rows. On the new copy the pin $x$ has a unique
neighbor, contradicting Lemma~\ref{lf:single}.

Consequently $m\le(L+1)^{90}$ and $q\le n^{90}(L+1)^{90}$.
Using $L+1\le U^{4+1/\sigma}$ in~\eqref{lf:assign} and summing
over at most $n+1$ trace sizes gives at most
$U^{453+90/\sigma+1/\eta}$ traces.

\subsection{The block condition}

Figure~\ref{lf:patterns} shows the index graphs for this and the
next two applications of Theorem~\ref{thm:transfer}. In each case we
choose nonneighbors of the outside vertex $z$ first, since there
may be only one choice in each block. In the last two applications
the two indices are adjacent. Although every vertex in either block
has at most $\lambda s$ nonneighbors in the other, our two choices
could still be nonadjacent. We treat both possibilities.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=.84cm,thick,
  block/.style={draw,circle,fill=white,minimum size=5.1mm,inner sep=0pt,font=\small},
  first/.style={block,fill=black,text=white}]
\begin{scope}
  \node[block] (a1) at (0,0) {$1$};
  \node[first] (a2) at (1.1,0) {$2$};
  \node[block] (a3) at (2.2,0) {$3$};
  \node[first] (a4) at (3.3,0) {$4$};
  \node[block] at (1.65,1.65) {$*$};
  \draw (a1)--(a2)--(a3)--(a4);
  \node[font=\small] at (1.65,-1.95) {Square with two leaves};
\end{scope}
\begin{scope}[xshift=5.35cm]
  \node[block] (b0) at (0,0) {$0$};
  \node[block] (b1) at (1.65,.65) {$1$};
  \node[first] (b2) at (3.3,0) {$2$};
  \node[block] (b3) at (2.75,-1.1) {$3$};
  \node[block] (b4) at (.55,-1.1) {$4$};
  \node[first] (b5) at (1.65,2) {$5$};
  \node[block] at (3.3,2) {$*$};
  \draw (b5)--(b0)--(b1)--(b2)--(b3)--(b4)--(b0);
  \draw[dashed] (b5)--(b2);
  \node[font=\small] at (1.65,-1.95) {Pentagon with a leaf};
\end{scope}
\begin{scope}[xshift=10.7cm]
  \node[first] (c0) at (1.65,1.15) {$0$};
  \node[block] (c1) at (1.65,0) {$1$};
  \node[first] (c2) at (3.3,0) {$2$};
  \node[block] (c3) at (1.65,-1.1) {$3$};
  \node[block] (c4) at (0,0) {$4$};
  \node[block] (c5) at (1.65,2.25) {$5$};
  \node[block] at (3.3,2) {$*$};
  \draw (c5)--(c0)--(c1)--(c2)--(c3)--(c4)--(c0) (c1)--(c4);
  \draw[dashed] (c0)--(c2);
  \node[font=\small] at (1.65,-1.95) {House with a leaf};
\end{scope}
\end{tikzpicture}
\caption{Index graphs for the block condition. Each circle denotes
a block and the star denotes an isolated index. Both solid and dashed
lines require minimum degree at least $(1-\lambda)s$ between blocks.
Unjoined blocks are anticomplete. In the black circles we choose
nonneighbors of $z$. A dashed line is the extra edge added to the target.}
\label{lf:patterns}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{thm:square}]
Deleting a leaf leaves a graph covered by Theorem~\ref{thm:five}.
It remains to check the block condition in Theorem~\ref{thm:transfer}.
Use the path $1,2,3,4$ together with an isolated vertex as the
index graph, which also has EH by Theorem~\ref{thm:five}.
Take $0<\lambda<1/12$. Suppose that in every block of size $s$ an
outside vertex $z$ has more than $s/2$ neighbors and at least one
nonneighbor. Choose nonneighbors $x_2,x_4$ in blocks $2,4$.
Choose a neighbor $x_1$ of $z$ in block $1$ adjacent to $x_2$,
and a neighbor $x_3$ of $z$ in block $3$ adjacent to both $x_2,x_4$.
Each choice has more than $(1/2-2\lambda)s$ possibilities. The square
$z,x_1,x_2,x_3,z$ lacks $zx_2,x_1x_3$. The vertex $x_4$ is adjacent
only to $x_3$ there. A neighbor of $z$ from the isolated block is a
private leaf at $z$ nonadjacent to $x_4$. This gives $H$, so the
trace bound just proved and Theorem~\ref{thm:transfer} apply.
\end{proof}

\section{A pentagon with a leaf}\label{lf:pentsec}

\begin{theorem}\label{thm:pentagon}
A pentagon with a private leaf at one vertex has the
Erd\H{o}s--Hajnal property.
\end{theorem}

Let $H$ now be the graph in Theorem~\ref{thm:pentagon}, and use
$G,R,P,e,r,n,h,U,W_a$ as in Section~\ref{lf:squaresec}.
Fix an EH exponent $\eta\le1$ of $C_5$ by Theorem~\ref{thm:five}
and put $\tau=1/\eta$. We have two restrictions.
\begin{enumerate}[label=\textnormal{(\roman*)}]
\item\label{lf:ends} No pin is adjacent to just the ends of a
four-vertex induced path of rows. Indeed, for a path $a,b,c,d$
and such a pin $p$, the pentagon $p,a,b,c,d,p$ lacks
$pb,pc,ac,ad,bd$, and $e$ is a private leaf at $p$.
\item\label{lf:once} No outside vertex is adjacent to exactly one
vertex of an induced pentagon, since it would be a private leaf.
\end{enumerate}

We select disjoint pentagons, each time minimizing the union of the
traces on the chosen pentagon. The advantage is that for each earlier
pentagon and each later row there is a pin adjacent to the row and
to no vertex of the pentagon. To use these pins we need a regular
pattern of edges between different pentagons. We obtain it by comparing
two lists of rows at a time. Strictly nested neighborhoods into the
second list already force the first list to be pentagon-free, by~\ref{lf:once}.
For incomparable neighborhoods we use two elementary selection
lemmas from the net argument \cite[Lemmas~2.1--2.2]{net}. We give
the proofs in the form needed here.

\subsection{Prime subgraphs and incomparable sets}

\begin{lemma}\label{lf:prime}
Put $B=(4h+2)nh^2$. Among any $m\ge1$ rows with distinct traces
there are at least $m/B$ rows inducing a graph which is prime if
it has more than three vertices.
\end{lemma}
\begin{proof}
We can assume $m\ge2$. Use a recursive partition into modules
as in the modular decomposition of Gallai \cite{gallai}. At a node
with vertex set $X$ of size at least two, begin with singleton parts.
The parts are modules of $G[X]$, so any two are complete or
anticomplete to one another. Join complete pairs to form the quotient.
If it has a nontrivial proper module, merge the parts of that module.
The union is again a module in $G[X]$. Continue until the quotient
has no nontrivial proper module, making the remaining parts the
children of $X$. There are at least two. Recurse on each child.
Two disjoint nodes in this tree are complete or anticomplete to one
another by the relation at their lowest common ancestor.

Keep only the nonsingleton nodes of the tree. Suppose the resulting
tree has $t$ leaves. From each such node choose two vertices.
A fixed pin distinguishes the chosen vertices in at most $h^2$
of these nodes. In fact, choose one representative per distinguished
node. An induced four-vertex path on representatives would persist
if at the two ends we chose neighbors of the pin and at the two
middle positions nonneighbors. This violates~\ref{lf:ends}. Thus
Lemma~\ref{lem:cograph} gives the bound $h^2$. Every chosen pair
is distinguished by some pin, so $t\le nh^2$.

The number $b$ of nodes with at least two children in the reduced
tree is at most $t-1$, by counting edges. The nodes with just one
child form at most $t+b$ maximal chains. Indeed, a chain starts at
the root or at a child of a branching node, and the total number of
children of branching nodes is $t+b-1$. At each node in such a
chain, select one singleton child in the original tree. Its vertex
is complete or anticomplete to all later selections on the chain.
The vertices of the first kind form a clique and those of the second
kind a stable set. Thus each chain has length at most $2h$. In all
there are at most $(1+2h)(t+b)\le B$ nonsingleton nodes.

Every row occurs as a singleton child exactly once. Some node has
at least $m/B$ singleton children. Choose a representative of every
child of this node to obtain the required quotient.
\end{proof}

\begin{lemma}\label{lf:petals}
Let $Q$ be a prime graph on a set $I$ of at least four vertices.
Let $(F_i:i\in I)$ be pairwise incomparable subsets of a finite
column set $Z$. Write $U_x=\{i:x\in F_i\}$ for the support of
column $x$. Suppose that for each $x,y\in Z$, the sets
$U_x\setminus U_y$ and $U_y\setminus U_x$ are complete or anticomplete
to one another in $Q$. Then either the $F_i$ or their complements
in $Z$ have the form
\[
               C\cup E_i\qquad(i\in I),
\]
where the $E_i$ are nonempty and $C,(E_i:i\in I)$ are pairwise
disjoint. We call $C$ the \emph{core} and the $E_i$ the \emph{petals}.
\end{lemma}
\begin{proof}
Write $d(i,j)$ for the adjacency bit in $Q$. Thus when two rows
use a pair of columns oppositely, their adjacency is determined by
the column pair. Complementing all sets preserves the hypothesis.

\paragraph{Growing a prime graph.}
We recall the prime extension argument of Ehrenfeucht and Rozenberg
\cite{er} and of Schmerl and Trotter \cite[Theorem~2.2]{st}. A prime
graph of order at least four contains an induced $P_4$, since
both it and its complement are connected and Lemma~\ref{lem:cograph}
rules this out for a $P_4$-free graph.

Let $W\subsetneq I$ induce a prime graph on at least four vertices.
We claim that it can be enlarged by one or two vertices while
remaining prime. Suppose no single vertex works. For $i\in W$
let $T_i$ consist of the $x\notin W$ such that $x,i$ are twins in
$Q[W\cup\{x\}]$. The twin condition here concerns only adjacencies
to $W\setminus\{i\}$. By the test in Section~\ref{sec:known},
each $x\notin W$ is uniform on $W$ or belongs to some $T_i$. These alternatives are disjoint
and $i$ is unique, since each $i$ is mixed on $W\setminus\{i\}$ and
a third vertex of $W$ distinguishes any two vertices of $W$.

Suppose $x\in T_i$, $y\in T_j$ with $i\ne j$ and $d(x,y)\ne d(i,j)$,
or $x$ is uniform on $W$ with bit $b$, $y\in T_j$ and $d(x,y)\ne b$.
In either case $W\cup\{x,y\}$ induces a prime graph. Indeed, a module
intersects $W$ in the empty set, a singleton or all of $W$.
If disjoint, the only possible nonsingleton module is $\{x,y\}$,
distinguished by a vertex of $W$. In the singleton case a
nonsingleton module could only consist of $i$ and $x\in T_i$ or
of $j$ and $y\in T_j$. The other new vertex distinguishes this
pair. A module containing $W$ contains every new vertex mixed
on $W$, and in the second case $d(x,y)\ne b$ forces it to contain
$x$ as well.

If neither enlargement occurs, each $\{i\}\cup T_i$ is a proper
module of $Q$, so all $T_i$ are empty. But then $W$ itself is
a proper module, proving the claim.

\paragraph{The initial path.}
Begin with an induced path $1,2,3,4$. Every triple on this path
has one or two edges. Its \emph{middle row} is the unique vertex
having equal adjacencies to the other two. On the triple, let $S_1$
be the indices occurring alone as the support of a column, and
$S_2$ those omitted alone. Only the middle row can belong to
$S_1\cap S_2$, since a column pair witnessing both would force
equal adjacencies. For distinct $i,j$ in the triple, incomparability
gives $i\in S_1$ or $j\in S_2$. If just one index were missing from
$S_1$, both others would belong to $S_1\cap S_2$. If two or more
are missing from $S_1$, then $S_2$ is the whole triple. Thus either
all singletons occur and only the middle row can be omitted alone
(sign $+$), or the complementary rule holds (sign $-$).

List the signs by deleted vertex, complementing all columns if needed
to make the first sign $+$. The following table gives all possible
nonconstant supports. To check a row, restrict each of the fourteen
nonempty proper subsets to the four triples. Discard it whenever
a two-element restriction on a $+$ triple omits a nonmiddle row
or a singleton on a $-$ triple is a nonmiddle row. For deleted
vertices $1,2,3,4$ the middle rows are $3,1,4,2$ respectively.
A string such as $12$ denotes $\{1,2\}$.
\[
\begin{array}{c|l@{\qquad}c|l}
++++&1,2,3,4 & +++-&2,12,4\\
++-+&3,4,24 & ++--&12,4,24,234\\
+-++&1,2,13 & +-+-&2,12,13,124\\
+--+&14 & +---&12,124,234
\end{array}
\]
Reading across each row, the seven cases after $++++$ force
$F_i\subseteq F_j$ for the following pairs $(i,j)$, respectively.
\[
          (1,2),\ (1,2),\ (1,2),\ (3,1),\ (3,1),\ (1,4),\ (1,2).
\]
Thus all nonconstant supports are singletons and
each singleton occurs by incomparability. This proves the lemma
on the path.

\paragraph{Extending the representation.}
Suppose the conclusion holds on a prime set $W$ and we enlarge it
to a prime set $W'$ by one or two rows. After complementation if
necessary let $F_i=C\cup E_i$ on $W$ as in the statement. A column
outside $C\cup\bigcup_{i\in W}E_i$ is called fresh. For a new row
$z$ put
\[
                       P(z)=\{i\in W:F_z\cap E_i\ne\varnothing\}.
\]
If $i\notin P(z)$ and $j\in P(z)$, a column in $E_i$ and one in
$F_z\cap E_j$ give $d(z,i)=d(j,i)$. Thus $P(z)$ is a module in
$Q[W]$ and is empty, a singleton or all of $W$.

If $P(z)=W$, then $F_z$ contains all of every $E_i$. Otherwise
a missed column of $E_i$ paired with a column in $F_z\cap E_j$
for each $j\ne i$ gives $d(z,i)=d(j,i)$ for every such $j$, contrary
to mixedness of $i$. Incomparability forces $z$ to miss a column
of $C$. Pairing it with a column of $E_j$ determines $d(z,i)$
identically for all $i\ne j$. Since $j$ can be chosen outside any
two indices, $z$ is uniform on $W$.

If $P(z)=\{i\}$, incomparability with $i$ gives $z$ a fresh column.
Then $F_z$ contains $C$, since missing a core column would imply
uniformity on $W$ by comparison with this fresh column. But $z$
agrees with $i$ on $W\setminus\{i\}$. We show that $i$ and all
such new rows form a module in $Q[W']$. Another singleton type
$\{j\}$ has the required adjacency $d(i,j)$ by comparing columns
in the respective $E_i,E_j$ used by the two new rows. For a new
row $t$ with $P(t)=\varnothing$, compare a column of $F_z\cap E_i$
with one of $F_t\setminus F_z$. The latter is fresh, so
$d(t,z)=d(t,i)$. If $P(t)=W$, a core column missed by $t$ and a
column in $E_j$ for $j\ne i$ give the same equality. The module is
proper, so no new row of singleton type occurs.

Some new row $t$ must be mixed on $W$ by primeness of $Q[W']$.
Thus $P(t)=\varnothing$, and $F_t$ has a fresh column by
incomparability. It contains all of $C$, since otherwise a missing
core column paired with the fresh column gives uniformity.
If a second new row $z$ has $P(z)=W$, its missed core column and
a column of $E_j$ show that $d(z,t)=d(z,i)$ for every $i\ne j$.
This would make $z$ uniform on all other rows, a contradiction.
Hence $P(z)=\varnothing$. If $F_z,F_t$ share a fresh column,
pairing it with columns in each $E_i$ gives $d(z,i)=d(t,i)$
throughout $W$, making $\{z,t\}$ a module. So their fresh columns
are disjoint. Now $F_z$ has a fresh column and must contain $C$,
since a missing core column and this fresh column would make $z$
uniform on $W\cup\{t\}$. Thus the fresh columns used by the new
rows give disjoint nonempty petals extending the representation.
\end{proof}

\subsection{Regularizing two lists of rows}

We consider disjoint lists $(a_i:i\in I)$ and $(b_i:i\in I)$ of
rows, without repetitions within either list. Suppose there is a pin
complete to the first list and anticomplete to the second, and
another with the reverse adjacencies. Then whenever two rows of each
list have just two disjoint edges between the pairs, the two
within-list adjacency bits agree. Indeed, if just one of the
within-list edges is present, those four vertices form a path with
both ends on the independent side. The pin for that side violates
\ref{lf:ends}.

\begin{lemma}\label{lf:two}
Suppose these lists have length $m\ge1$, the $a_i$ have distinct
traces, and the diagonal adjacency bit of $a_i b_i$ is constant.
There is a subset of at least
\[
                    \frac{\sqrt m}{3Bh^{2\tau}}
\]
indices on which all off-diagonal bits $a_i b_j$, $i\ne j$, agree.
\end{lemma}
\begin{proof}
For each $i$, take the profile $F_i=N(a_i)\cap\{b_j:j\in I\}$
on the full second list. If some profile occurs at least $\sqrt m$
times, use the corresponding indices. Each retained column is
constant on the retained rows, with the given diagonal bit.

Otherwise choose one index for each distinct profile, obtaining at
least $\sqrt m$ profiles. A strict chain by inclusion has length at
most $h^\tau$. Indeed, if the corresponding first-list rows contain
a pentagon, select an element of the largest of its five profiles
outside the second largest. This second-list vertex lies outside
the pentagon and is adjacent to just one of its vertices, violating
\ref{lf:once}. Thus the chain induces a pentagon-free graph on the
first side. Grouping the profiles by the maximum length of a chain
ending at them gives at least $\sqrt m/h^\tau$ pairwise incomparable
profiles in one group.

Apply Lemma~\ref{lf:prime} using the original pins. It gives
$k\ge\sqrt m/(Bh^\tau)$ first-list rows which induce a prime graph
if $k>3$. If $k\le3$, a single index suffices. Otherwise keep the
profiles of the selected rows on the \emph{full} second list, so
they remain incomparable. The hypothesis on column supports in
Lemma~\ref{lf:petals} holds, because rows using two columns
oppositely have the same adjacency as the pair of column vertices
by the preceding observation.

If the profiles have the form $C\cup E_i$ in that lemma, each row
has a private neighbor in the second list. Hence the first-list
rows induce no pentagon by~\ref{lf:once}, so $k\le h^\tau$ and
again a single index suffices. In the other case each column is
constant or has a single zero among the $k$ rows. Consider the
$k$ columns paired with these rows. If the diagonal bit is zero,
each of these columns is all zero or is zero just on the diagonal.
Keep the larger type. If the diagonal bit is one, direct an arc from
the index of each nonconstant paired column to the index of its
unique zero. The outdegree is at most one, so every induced
subgraph of the underlying graph has average degree at most two.
A three-coloring as in Lemma~\ref{lf:rectangles} leaves at least
$k/3$ indices with all off-diagonal bits one. This proves the bound.
\end{proof}

\subsection{Selecting pentagons with small unions of traces}

Keep one row per trace, and within these a largest class of traces
of a common size. This costs at most a factor $n+1$. While a
pentagon remains, select a labeled pentagon for which the union
$Y$ of its five traces is inclusion-minimal among all pentagons in
the current rows. Record the pentagon and discard all current rows
whose traces are contained in $Y$. This costs at most $1+nh^\tau$
rows per step. Indeed, at most one trace equals $Y$, and for each
$p\in Y$ the discarded rows whose traces omit $p$ induce no
pentagon by minimality. At termination at most $h^\tau$ rows
remain. The records are disjoint.

Write $v_{i,u}$ for the row in position $u\in\{0,1,2,3,4\}$ of
the $i$th recorded pentagon in cyclic order. A later row has a trace
not contained in the union of any earlier record. In particular,
\begin{equation}\label{lf:witness}
  i<j\quad\Longrightarrow\quad
  \text{some pin is adjacent to $v_{j,0}$ and to no row of record $i$.}
\end{equation}
This one direction of separation suffices. It persists on every
subsequence of the records.

For each of the five pairs of positions
\[
                            01,\ 04,\ 02,\ 03,\ 23
\]
choose in each record two pins distinguishing the positions
oppositely, possible by incomparability of the traces. Keep a
largest class with all ten choices fixed, at cost at most $n^{10}$.
For each pair of positions the corresponding two lists of rows
now have separating pins in both directions. Apply Lemma~\ref{lf:two}
successively to the five pairs. For each pair $uv$ the adjacency
of $v_{i,u}$ to $v_{j,v}$ is now independent of $i,j$ for $i\ne j$.
We may assume at least two records remain, since we seek an upper
bound on their number.

If a pair among $01,04,23$ has off-diagonal adjacency bit zero, its
only crossing edges are the diagonal pairs. A pentagon on the
first list would have a private leaf in the other list, contradicting
\ref{lf:once}. Thus in this case there are at most $h^\tau$ retained
indices. Otherwise all three pairs are complete across their lists.

For the remaining two pairs put
\[
 T=\{u\in\{2,3\}:v_{i,0}v_{j,u}\in E(G)\text{ for all }i\ne j\}.
\]
If $T=\varnothing$, there can be at most one record. Indeed, for
$i<j$ replace $v_{i,0}$ in pentagon $i$ by
$v_{j,0}$. Its neighbors on the other four vertices are precisely
$v_{i,1},v_{i,4}$, so~\eqref{lf:witness} contradicts~\ref{lf:once}.

Define the graph $Q$ on the indices by adjacency at position $0$.
For every $u\in T$ the graph on indices at position $u$ is also $Q$. Indeed,
on any two indices, the two off-diagonal edges between positions
$0,u$ are a matching, so the observation before
Lemma~\ref{lf:two} applies. In what follows put
$x_i=v_{i,0}$, $y_i=v_{i,2}$ and $z_i=v_{i,3}$.

\paragraph{Discarding exceptions.}
Suppose $u\in T$ and a pin $p$ is adjacent to $x_j,v_{j,u}$.
There is at most one index $i\ne j$ nonadjacent to $j$ in $Q$
whose entire record is missed by $p$. Otherwise, for two such
indices $i,l$, the vertices
\[
                       x_j,\ v_{i,u},\ x_l,\ v_{j,u}
\]
form a path. Its edges follow from $u\in T$ and
its missing chords are $x_jx_l,v_{i,u}v_{j,u},x_jv_{j,u}$.
The pin $p$ is adjacent to just its ends, violating~\ref{lf:ends}.

For each such test draw an arc from $j$ to the exceptional $i$ if
one exists. There are at most $2n$ arcs out of any index. As before,
a $(4n+1)$-coloring of the underlying graph lets us retain at least
a $1/(4n+1)$ fraction of the indices with no arcs. We restrict $Q$
to these indices. If $i<j$ are nonadjacent in $Q$, every witness
pin from~\eqref{lf:witness} is now nonadjacent to the rows in
record $j$ at all positions in $T$.

\paragraph{Both off-diagonal bits are one.}
Suppose $T=\{2,3\}$. For each pin $p$ the indices $j$ for which
$p$ is adjacent to $x_j$ and nonadjacent to $y_j,z_j$ form a
clique in $Q$. Indeed, if $j,l$ are nonadjacent such indices, then
\[
                            x_j,\ y_l,\ z_j,\ x_l
\]
is a path. The middle edge is present by completeness of $23$.
The other two edges follow from $2,3\in T$, and the missing chords
are $x_jz_j,y_lx_l,x_jx_l$. This violates~\ref{lf:ends}. At most
$nh$ indices lie in these cliques. All remaining indices form a
clique, since for any nonadjacent $i<j$ the witness pin would put
$j$ in one of the cliques. There are at most $nh+h$ indices.

\paragraph{Just one off-diagonal bit is one.}
Reversing the pentagon if necessary, assume $T=\{2\}$.
Apply Lemma~\ref{lf:prime} to the $x_i$, at a cost of
a factor at most $B$. We may assume that more than three indices
remain, so that the restricted graph $Q$ is prime.

Fix a pin $p$ missing a whole retained record, say record $k$, and put
\[
                   S=\{j:px_j\in E(G),\ py_j\notin E(G)\}.
\]
We claim that $S$ is a clique in $Q$. Let $j,l$ be nonadjacent
indices in $S$. Every $i$ outside $S$ has the same adjacency to
$j$ and $l$ in $Q$, as follows.
\begin{itemize}
\item If $px_i$ is absent, suppose by symmetry that $i$ is
nonadjacent to $j$ but adjacent to $l$. Then
$x_j,y_l,x_i,x_l$ is a path with missing chords $x_jx_i,x_jx_l,y_lx_l$.
The pin $p$ is adjacent just to its ends.
\item If $p$ is adjacent to both $x_i,y_i$, then $i$ must be
complete to $S$ in $Q$. Indeed, if $i$ is nonadjacent to $j$ there,
the path $x_i,y_j,z_k,y_i$ uses the edge $x_i y_j$ given by $2\in T$
and two edges between positions $2,3$. Its missing chords
$x_i z_k,x_i y_i,y_jy_i$ follow from $3\notin T$, the diagonal and the nonedge
$ij$, respectively. Again $p$ is adjacent just to the ends.
\end{itemize}
Both contradictions use~\ref{lf:ends}. An index outside $S$ thus
has constant adjacency along each path of nonedges in $S$.
Every co-component of $Q[S]$ is a module of $Q$, since the other
co-components are complete to it. Each module is proper,
since $k\notin S$. Primeness proves the claim. As in the preceding
case the union of these cliques over all eligible pins has size at
most $nh$, and the remaining indices form a clique by~\eqref{lf:witness}
and the removal of the exceptional arcs.

\paragraph{The bound.}
In all cases the number immediately after the five two-list
selections is at most
\[
 \max\{h^\tau,(4n+1)B\max(3,nh+h)\}\le U^{10+\tau}.
\]
Indeed, $U\ge4$, $B\le6U^4\le U^6$, $4n+1\le U^2$ and $nh+h\le U^2$.
By Lemma~\ref{lf:two}, if a selection leaves at most $U^b$ indices,
there were at most $U^{2b+2(7+2\tau)}$ before it since $3B\le U^7$.
Undoing five selections replaces $b=10+\tau$ by
$32b+62(7+2\tau)=754+156\tau$. Before fixing the ten pins there
were therefore at most $U^{764+156\tau}$ records. The total number
of traces is at most
\[
     (n+1)\big((1+nh^\tau)U^{764+156\tau}+h^\tau\big)
                       \le U^{770+157\tau}.
\]

\begin{proof}[Proof of Theorem~\ref{thm:pentagon}]
It remains to check the block condition, since deleting the leaf
gives $C_5$. Number the cycle $0,1,2,3,4,0$ with leaf $5$ at $0$.
Add the edge $52$ to $H$, and take the resulting graph together
with an isolated vertex as index graph (Figure~\ref{lf:patterns}).
This duplicates vertex $1$ of $C_5$ into two nonadjacent twins
and adds an isolate. Both steps
are substitutions into graphs with EH, so the index graph has EH.

Take $0<\lambda<1/12$. Suppose an outside vertex $z$ has more
than $s/2$ neighbors and at least one nonneighbor in every block.
Choose nonneighbors $x_5,x_2$ in the indicated blocks. If these are
nonadjacent, choose representatives from the remaining four
nonisolated blocks successively to realize $H$. Each required edge
to an earlier choice excludes at most $\lambda s$ candidates, there
are at most five tests per choice, and all remaining nonedges
are automatic.

If $x_5x_2$ is present, choose neighbors $x_0,x_3$ of $z$ in the
indicated blocks adjacent to $x_5,x_2$ respectively. Each choice
has more than $(1/2-\lambda)s$ possibilities. Then
$z,x_0,x_5,x_2,x_3,z$ is a pentagon. Its chords $zx_5,zx_2$ are
absent by choice, and $x_0x_2,x_0x_3,x_5x_3$ by the index nonedges.
A neighbor of $z$ in the isolated block supplies the forbidden
leaf. Theorem~\ref{thm:transfer} now proves the assertion.
\end{proof}

\section{A house with a leaf at its roof}\label{lf:housesec}

\begin{theorem}\label{thm:house}
A house with a private leaf at its roof has the
Erd\H{o}s--Hajnal property.
\end{theorem}

Let $H$ have edges $01,12,23,34,40,14,05$. Thus its square is
$1,2,3,4,1$, its roof is $0$, and $5$ is the leaf at the roof.
Put $F=H-5$. This house is the complement of $P_5$, so it has an
EH exponent $\eta>0$ by Theorem~\ref{thm:five}. We again use
the trace setting of Section~\ref{lf:squaresec}.

Our argument counts traces that occur in two disjoint sets of rows.
Both extreme cases, when the sets are anticomplete or complete
to one another, give polynomial bounds. To reach one of them we
show that, after a polynomial loss, eight pins can be prescribed
independently of the remaining trace. These pins let us control
all triples with one row from each of three sets.

\subsection{Two sets of rows realizing the same traces}

We use the following three restrictions.
\begin{enumerate}[label=\textnormal{(\roman*)}]
\item\label{lf:roof} A pin cannot be adjacent to precisely two
consecutive vertices on a square of rows. It would be the roof
and $e$ would be its private leaf.
\item\label{lf:opposite} If adjacent rows $a,b$ distinguish pins
$x,y$ oppositely, then $xy$ is absent. Indeed, suppose $ax,by$ are
present and $ay,bx$ absent. If $xy$ is present then $a,b,y,x,a$
is a square with roof $e$ adjacent to $x,y$ and private leaf $r$.
\item\label{lf:triple} If rows $a,b,c$ span just the edge $ab$,
three pairwise nonadjacent pins $p,x,y$ cannot have respective
neighborhoods $\{a,b,c\},\{a,c\},\{b\}$ on these rows.
Indeed, $a,p,c,x,a$ is a square with diagonals $ac,px$ absent,
$b$ is a roof adjacent just to $a,p$ on the square, and $y$ is a
private leaf at $b$.
\end{enumerate}

For $Y\subseteq P$ the projection of $W_a$ to $Y$ is the trace
$W_a^Y=W_a\cap Y$. A set of rows realizes a family $\mathcal W$
on $Y$ if every member occurs as $W_a^Y$ for some row in that set.

\begin{lemma}\label{lf:anticopies}
Suppose two disjoint sets $A,A'\subseteq R$ anticomplete to one
another both realize $\mathcal W$ on $Y\subseteq P$. Then
$|\mathcal W|\le U^{10+1/\eta}$.
\end{lemma}
\begin{proof}
Retain one representative for each trace in each set. For a pin
$p\in Y$ put $D_p=Y\setminus N[p]$.
Among the rows of $A$ adjacent to $p$, at most
\[
                                L=(n+1)h
\]
different traces occur on $D_p$. Indeed, take one representative
for each such projected trace and group them by its size.
If two representatives $a,b$ in a group are adjacent, there exist
$x,y\in D_p$ adjacent respectively to $a$ alone and $b$ alone
on this pair. The pins $x,y$ are nonadjacent by~\ref{lf:opposite}.
Take $c\in A'$ with $W_c^Y=W_a^Y$. Now $a,b,c$ span just the
edge $ab$, and $p,x,y$ violate~\ref{lf:triple}. Thus each group
is independent, proving the bound.

Next work in $A$ at a fixed size of the traces on $Y$. Give each
edge $ab$ in this group the color $C=W_a^Y\cap W_b^Y$. There exist
$p\in W_a^Y\setminus W_b^Y$ and $q\in W_b^Y\setminus W_a^Y$ since
the traces are distinct and of the same size. Fix such an ordered
pair $p,q$. By~\ref{lf:opposite} these pins are nonadjacent.
Choose $W_a^{D_p},W_b^{D_q}$ in at most $L^2$ ways. These two
choices determine $C$ outside the set
\[
                         E=Y\cap N(p)\cap N(q).
\]
Indeed, $p,q$ do not belong to $C$, and on $D_p\cap D_q$ both
entries are known. For a pin in $D_p\cap N(q)$ its adjacency to
$a$ forces adjacency to $b$ by~\ref{lf:opposite} with $q$, so the
known entry for $a$ determines membership in $C$. The same argument
with $p$ handles $D_q\cap N(p)$.

On $E$ the two traces agree, since a difference would violate
\ref{lf:opposite} with $p$ or $q$. For the fixed $p,q$ choose an
edge $a_i b_i$ for every distinct restriction $C_i\cap E$ that
occurs. The two lists are disjoint by their entries on $p,q$, and
the different restrictions exclude repetitions within either list.
For $i\ne j$, the traces of $a_i,b_j$ differ on $E$ and still have
the prescribed entries on $p,q$, so $a_i b_j$ is absent. Therefore
the $b_i$ induce no house. Otherwise, if $b_i$ is its roof, $a_i$
is a private leaf at $b_i$. There are at most $h^{1/\eta}$ such
edges and hence at most $n^2L^2 h^{1/\eta}$ colors in the group.

The isolated rows of the group form a stable set. Assign to every
other row an inclusion-maximal incident color and a pin in its trace
outside the assigned color. Such a pin exists by incomparability.
Rows with the same assignment are pairwise nonadjacent, since an
edge between them would have a color strictly containing the
assigned one. Summing over all trace sizes gives
\[
             |\mathcal W|\le(n+1)h\big(1+n^3L^2 h^{1/\eta}\big)
                       \le U^{10+1/\eta}.\qedhere
\]
\end{proof}

\begin{lemma}\label{lf:joincopies}
Suppose instead that $A,A'$ are complete to one another and both
realize $\mathcal W$ on $Y$. Then $|\mathcal W|\le h^2$.
\end{lemma}
\begin{proof}
Keep one representative per trace on each side. Each side has at
most $h$ co-components, since they are pairwise complete. A pin
cannot be mixed on a co-component on each side. Otherwise a path
of nonedges in each co-component yields a nonadjacent pair that
the pin distinguishes. The two pairs form a square on which
the pin is adjacent to precisely two consecutive vertices,
contrary to~\ref{lf:roof}. Thus for each pin there is a side on
which the pin is constant on every individual co-component.
The two co-components containing the representatives of a trace
therefore determine its entry on every pin.
\end{proof}

\subsection{Eight freely prescribed pins}

For disjoint $Y,D\subseteq P$ call $D$ \emph{free} for $\mathcal W$
on $Y$ if for every $W\in\mathcal W$ and every $X\subseteq D$
there is a row $a$ with $W_a^Y=W$ and $W_a^D=X$. We show that
if $|D|=8$ then
\[
                         |\mathcal W|\le U^{10+1/\eta}.
\]
Assume $\mathcal W$ is nonempty. If two pins in $D$ are adjacent,
prescribe opposite bits $10$ and $01$ on them to obtain two
disjoint sets of rows realizing the family. They are anticomplete
to one another by~\ref{lf:opposite}, so Lemma~\ref{lf:anticopies}
applies.

Otherwise $D$ is independent. Index its pins by the eight binary
triples. For each $i\in\{1,2,3\}$ take a set of rows realizing
$\mathcal W$ with its bit on every pin of $D$ equal to the $i$th
entry of that pin's triple. These three sets are disjoint, since
their prescriptions differ. On any three rows, one from each set,
the eight pins realize every subset as a neighborhood.

Each such triple of rows spans either zero edges or three edges.
One edge is excluded by~\ref{lf:triple}. For two edges, label the
path $a,b,c$ and choose pins $p,q$ in $D$ adjacent on this triple
to $\{a,b\}$ and $\{a\}$ respectively. The square $a,p,e,q,a$
lacks $ae,pq$. The row $b$ is adjacent just to $a,p$ on this
square, so it is a roof. The row $c$ is adjacent only to $b$
among the five vertices, giving $H$.

Changing one row of such a triple preserves the adjacency bit of
the other pair. Since any two triples are linked by successive
changes of one row, all pairs between distinct sets have the same
adjacency bit. Applying Lemma~\ref{lf:anticopies} or
Lemma~\ref{lf:joincopies} to the first two sets proves the bound.

To remove the free pins, keep $R,P$ fixed. For $0\le j\le8$ and
$0\le m\le n$, let $f_j(m)$ be the maximum of $|\mathcal W|$ over
disjoint $Y,D\subseteq P$ with $|Y|=m$, $|D|=j$ and families
$\mathcal W\subseteq 2^Y$ for which $D$ is free for $\mathcal W$ on $Y$.
Set $f_j(m)=0$ if $m+j>n$. For $j<8$ and $m\ge1$ we have
\[
             f_j(m)\le f_j(m-1)+f_{j+1}(m-1),\qquad f_j(0)\le1.
\]
Indeed, project away one of the $m$ pins. All projected traces
retain the $j$ free pins, and the traces with both extensions have
the forgotten pin free as well. These two counts add to the
original count. If $f_{j+1}(m)\le M$ for all $m\le n$ with
$M\ge1$, summing gives $f_j(m)\le 1+nM\le(n+1)M$. Hence there are
at most $f_0(n)\le(n+1)^8U^{10+1/\eta}\le U^{18+1/\eta}$
distinct traces on $P$.

\begin{proof}[Proof of Theorem~\ref{thm:house}]
For the remaining block condition, add edge $02$ to $H$ to form a
graph $W'$. Then $2,4$ are nonadjacent twins with common neighborhood
$\{0,1,3\}$. The graph $W'-2$ is a bull. Thus $W'$ together with an
isolated vertex has EH by Theorems~\ref{thm:five} and~\ref{thm:substitution}.
Use it as the index graph (Figure~\ref{lf:patterns}), with $0<\lambda<1/12$.

Suppose that in every block an outside vertex $z$ has more than
$s/2$ neighbors and at least one nonneighbor. Take nonneighbors
$x_0,x_2$ in the indicated blocks. If they are nonadjacent, extend
to a copy of $H$ by choosing one vertex in each of the other
four blocks indexed by $W'$. At most $5\lambda s$ choices are lost
to required edges at each step, and all remaining nonedges are
automatic.

Otherwise $x_0x_2$ is present. Choose $x_4$ in block $4$ adjacent
to $z,x_0$, then $x_3$ in block $3$ adjacent to $z,x_2,x_4$.
There are more than $(1/2-2\lambda)s$ choices at each step.
The square $x_4,x_0,x_2,x_3,x_4$ lacks the diagonals
$x_4x_2,x_0x_3$ by the index nonedges. The vertex $z$ is a roof
adjacent just to $x_4,x_3$. A neighbor of $z$ from the isolated
block supplies its private leaf. This contradiction proves the
block condition. Deleting the leaf gives the house $F$, so the
trace bound and Theorem~\ref{thm:transfer} give the result.
\end{proof}
\endgroup
\section{Other applications of the leaf criterion}\label{xp:sec}

We give short proofs of some earlier results to show how the two
conditions of Theorem~\ref{thm:transfer} interact. In this section
$E$ and the bird $B$ are the graphs of Huang, Ju and Zhou
\cite[Theorems~1.10 and 1.11]{hjz}. The case $P_6$ is also covered by
the known path theorems \cite{hzz,nguyenpaths}. Number the vertices
of a path $0,1,2,3,4$ in order and adjoin vertex $5$. Its neighbors
are $\{2\}$ for $E$, $\{1,2\}$ for $B$, and $\{4\}$ for $P_6$.

\begin{theorem}\label{xp:three}
Each of $E$, the bird and $P_6$ has the Erd\H{o}s--Hajnal property.
\end{theorem}

Delete vertex $5$ for $E$ and $P_6$, leaving $P_5$. For the bird
delete vertex $4$, leaving the bull. Both deletions have EH by
Theorem~\ref{thm:five}, and the attachment vertex is nonisolated.

\subsection{Three short trace bounds}

Use the notation of Section~\ref{lf:squaresec}. In particular $er$
is the marker edge. We may assume $n,h\ge1$, since otherwise there
is at most one trace. Retain one row for each distinct trace.
For $E$ and $B$ it suffices to find a five-vertex graph on which
a given pair of vertices cannot be distinguished by a pin.
Indeed, the retained rows then omit this graph, so their number
is at most $h^{1/\eta}$ for an EH exponent $\eta$ of that graph.
This uses the purity idea of \cite[\S6]{hjz} on just one pair.

For $E$ consider the five rows $a,b,c,x,y$ with edges
$ab,bc,ax,ay$. For $B$ consider the same five rows with $a$
universal and the other four inducing the path $x,c,b,y$.
In either case, if a pin distinguishes $x,y$, we may assume it is
adjacent to $x$ and nonadjacent to $y$ by symmetry. Write $p$ for
this pin. The table gives a forbidden copy in every case.
A string lists the images of $0,1,2,3,4,5$ in order. The bits are
the adjacencies of $p$ to $a,b,c$ in order, and a star permits either
bit.
\[
\begin{array}{cc@{\qquad\qquad}cc}
\multicolumn{2}{c}{E}&\multicolumn{2}{c}{B}\\
\text{bits}&\text{copy}&\text{bits}&\text{copy}\\ \midrule
000& cbaxpy & 0{*}0 & yaxpec\\
100& cbapey & 001 & epcbyx\\
{*}10 & cbperx & 011 & ybperc\\
0{*}1 & axperc & 1{*}{*} & yaperx\\
1{*}1 & yaperc & &
\end{array}
\]
For example, the second bird entry denotes the path $e,p,c,b,y$
with $x$ adjacent just to $p,c$ on it. In every entry the images
of $0,1,2,3,4$ induce a path in that order. The image of $5$ is
adjacent on this path just to the image of $2$ for $E$, or to the
images of $1,2$ for $B$. All these tests use only the specified
row edges, the indicated bits and the marker adjacencies.

For $P_6$, a pin cannot be adjacent to only the first vertex of an
induced path $a,b,c$ of rows. Otherwise $r,e,p,a,b,c$ is an induced
path, since the marker vertices are anticomplete to the rows,
$rp,pb,pc,ac$ are absent, and $re,ep$ are present. In particular
no pin is adjacent to just the ends of a four-vertex path of rows.
Thus the proof of Lemma~\ref{lf:prime} applies to our $m$ retained
rows. It gives at least $m/((4h+2)nh^2)$ rows inducing a graph $Q$
which is prime if $|V(Q)|>3$. We may assume $|V(Q)|>3$, since
otherwise the desired polynomial bound already follows.

If a pin $p$ has a neighbor in $Q$, its nonneighbors in $Q$
induce a stable set. Indeed, each of their connected
components is a proper module, since a neighbor of $p$ mixed on
one component distinguishes the ends of an edge in it and gives
the forbidden three-vertex path. Thus each such pin is missed by
at most $h$ vertices. All but at most one row of $Q$ are nonadjacent to some
pin with a neighbor there, by distinctness of traces. This gives
$m\le(4h+2)nh^2\max(3,nh+1)$, as required.

\subsection{Completing the three applications}

Use $\lambda_*=1/12$ for the block condition. Suppose an outside
vertex $z$ has more than $s/2$ neighbors and at least one nonneighbor
in every block. In any one block we can choose adjacent vertices
with opposite adjacencies to $z$ by connectedness.

For $E$ use three independent indices. In two blocks take such
edges, and in the third block a neighbor of $z$. These give the
two arms of length two and the short arm at $z$ with no extra
edges by pairwise anticompleteness.

For $B$ and $P_6$ add the edge $02$ to the target and append an
isolated index. In the augmented target $0,1$ are adjacent twins
for $P_6$ and $0,5$ are nonadjacent twins for $B$. Hence both
index graphs have EH by
Theorems~\ref{thm:five} and~\ref{thm:substitution}. Choose nonneighbors
$x_0,x_2$ of $z$ in the indicated blocks. If they are nonadjacent,
choose one vertex from each of blocks $1,3,4,5$ in turn to complete
the original target $B$ or $P_6$. At each step at most five required
edges exclude at most $5\lambda s<s$ choices in total, and all
remaining required nonedges are automatic. Thus $x_0x_2$ is present.

For $B$, choose a neighbor $x_3$ of $z$ adjacent to $x_2$, then
a neighbor $x_4$ of $z$ adjacent to $x_3$, in their respective
blocks. Each step has more than $(1/2-\lambda)s$ choices. The
triangle $z,x_3,x_4$ has the arm $x_3,x_2,x_0$ since $x_4$ is
nonadjacent to both $x_2,x_0$, $x_3$ is nonadjacent to $x_0$ and
$z$ is nonadjacent to $x_2,x_0$. A neighbor of $z$ in the isolated
block gives the other arm. For $P_6$, take $x_3$ as before and
choose an edge $uv$ in the isolated block with $u$ adjacent to $z$
and $v$ nonadjacent to $z$. Then $v,u,z,x_3,x_2,x_0$ is a path
since $x_3x_0,zx_2,zx_0$ are absent and the isolated block is
anticomplete to the other blocks. These contradictions verify the
block condition and complete the proof of Theorem~\ref{xp:three} by
Theorem~\ref{thm:transfer}.
\begingroup
\section{A house with a leaf opposite the roof}\label{xp:secF}

\begin{theorem}[Tran and Nguyen \cite{tran}]\label{xp:graphF}
The graph $F$ with edges $01,12,23,34,05,15,35$ has the
Erd\H{o}s--Hajnal property.
\end{theorem}

Deleting vertex $4$ leaves a house. The leaf is attached at a
corner of the square outside the triangle. We give a shorter proof
using the handle selection and rectangle arguments of Tran and Nguyen
\cite[\S\S3--6, 8]{tran}. Our main observation is that the graph
recording pairs on which both sides vary is $P_4$-free. After taking
a stable set in that graph the remaining nonconstant pairs define a
partial order. These two facts suffice because the refinement in
Section~\ref{sec:transfer} accepts a blockade in which each pair is
complete or anticomplete. The choice may vary from pair to pair.
Call such a blockade \emph{pure}.

Let $G$ be $F$-free and put $J=\overline G$. We work in $J$ until
the last subsection. An ordered six-tuple is forbidden if its
edges, with positions numbered from $0$, are exactly
\begin{equation}\label{xp:T}
                    02,03,04,13,14,24,25,45,
\end{equation}
since this is $\overline F$. We seek a pure blockade in a rooted
comb of length $T$ with teeth $B_i$, handles $h_i$ and root $r$.
Thus $r$ is complete to the teeth and anticomplete to the handles,
and the neighbors of $h_i$ among the teeth are exactly $B_i$.

\subsection{Choosing the handles}

Two observations from \cite[Lemmas~8.1--8.2]{tran} will be useful.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $h_0,h_1,h_2,h_3$ have all edges except $h_2h_3$, then
$B_0$ is anticomplete to $B_2$. Indeed, an edge $z_0z_2$ with
$z_i\in B_i$ gives~\eqref{xp:T} on
$(h_2,z_0,h_1,z_2,h_0,h_3)$.
\item If $h_ih_j$ is an edge and $x\in B_i$, $y\in B_j$ are
adjacent, then $x,y$ have identical neighbors in every third tooth.
Otherwise, say $z$ in a third tooth is adjacent to $x$ and nonadjacent to $y$.
Then $(y,h_i,r,h_j,x,z)$ gives~\eqref{xp:T}.
\end{enumerate}
In both tuples the displayed tooth edges and the comb incidences
account for every pair involving a tooth vertex.

\begin{lemma}\label{xp:handles}
Suppose the width is at least $w>0$ and $T$ is sufficiently large.
Either there is a pure blockade of length between $T^{1/10}$ and
$T$ and width at least $w/(16T)$, or there are at least $T^{1/4}$
indices such that $B_i,B_j$ are anticomplete whenever the
corresponding handles are adjacent.
\end{lemma}
\begin{proof}
If the maximum degree on the handles is less than $\sqrt T$,
greedy selection gives at least $T/(1+\sqrt T)$ independent handles.
Otherwise take the graph on the neighbors of a handle $h_*$ among
the handles and group vertices with identical closed neighborhoods
in this graph. Each class is a clique. If every class has fewer
than $T^{1/4}$ members, take one handle per class. For two adjacent
representatives a third neighbor of $h_*$ distinguishes them.
Together with $h_*$ this gives the four handles of (i), one
representative in position $0$ and the other in position $2$.
This proves the second outcome.

It remains to deal with a clique of $m\ge T^{1/4}$ handles.
Trim their teeth to the same size $W=\lceil w\rceil$, keeping
only edges between distinct teeth for the following component
argument. Continue to write $B_i$ for the trimmed teeth.
By (ii), a path of two edges through three distinct
teeth has adjacent ends. Every component meeting at least three
teeth is therefore complete between its different teeth.
Indeed, it contains a triangle in three teeth, since otherwise
any two incident edges would use the same two teeth, and by
connectivity this would hold throughout the component.
Grow the triangle by adding a vertex $v$
adjacent to a vertex $u$ already included. It is adjacent to all included
vertices outside the two teeth of $u,v$ by (ii). Using one such
vertex in place of $u$ shows it is also adjacent to all included vertices
in the tooth of $u$.

Call an intersection of a tooth with a component large if it has
size at least $W/(16m)$. If one component has at least $\sqrt m$
large intersections, these form a complete blockade. Otherwise,
if at least $m/2$ teeth have a large intersection, assign each such
tooth to one corresponding component. At least $\sqrt m/2$
components are used. Keep one assigned intersection per component,
giving an anticomplete blockade.

In the remaining case at least $m/2$ teeth have only small
intersections. Independently assign each component to a uniform
one of the $m$ teeth. In a tooth having only small intersections
keep the vertices of components assigned to it. Their number has
mean $W/m$ and variance at most
\[
       \frac1m\sum_C |B_i\cap C|^2\le \frac{W^2}{16m^2},
\]
where $C$ ranges over components of the trimmed graph.
By Chebyshev's inequality the probability of retaining fewer than
$W/(2m)$ vertices is at most $1/4$. Some assignment thus gives
at least $3m/8$ anticomplete blocks of that size. In all cases
the width is at least $W/(16m)\ge w/(16T)$, and the length lies
between $\sqrt m/2\ge T^{1/10}$ and $T$ for sufficiently large $T$.
\end{proof}

\subsection{The pairs on which both sides vary}

Here are the rectangle restrictions of \cite[Lemmas~3.4--3.6]{tran}.
For a nonedge $xx'$ in $B_i$ and adjacent tooth vertices $y,z$
outside $B_i$, there cannot be just one edge between $\{x,x'\}$
and $\{y,z\}$. If it is $xy$, then $(x,x',y,h_i,r,z)$
gives~\eqref{xp:T}. In particular,
\begin{equation}\label{xp:zero}
\begin{gathered}
 \text{if $y,z$ are tooth vertices outside $B_i$, $y$ sees exactly one}\\
 \text{of $x,x'$ and $z$ sees neither, then $y,z$ are nonadjacent.}
\end{gathered}
\end{equation}
If $y,z\in B_j$ and $h_i,h_j$ are nonadjacent, three crossing
edges are also impossible. With $x'z$ the missing edge,
$(x,x',z,h_i,y,h_j)$ has exactly the edges of~\eqref{xp:T}.

Take the indices in the second outcome of Lemma~\ref{xp:handles}.
Unless we already have a pure blockade of length $T$ and width
at least $w/(4T^2)$, for each such index we can choose
\[
 X_i\subseteq C_i\subseteq B_i,\qquad
 |X_i|\ge w/(4T^2),\qquad
 J[C_i]\text{ connected},\quad \overline J[X_i]\text{ connected}.
\]
Indeed, if no component of $J[B_i]$ has at least $w/(2T)$ vertices,
gather whole components until their total first reaches $w/(2T)$
and repeat. Each group uses fewer than $w/T$ vertices, so we
obtain $T$ anticomplete sets. Otherwise take a component $C_i$ of
size at least $w/(2T)$ and apply the same argument in its complement
with threshold $|C_i|/(2T)$.

Write $M(x,y)$ for the adjacency bit in $J$. For each pair $i,j$
we have binary functions such that
\begin{equation}\label{xp:aff}
 M(x,y)=f_{ij}(x)+f_{ji}(y)\pmod 2
                \qquad (x\in X_i,\ y\in X_j).
\end{equation}
For adjacent handles the matrix is zero. Otherwise take a nonedge
$xx'$ in $X_i$ and an edge $yz$ in $C_j$. The rectangle restrictions
exclude one and three crossing edges, so
\[
 M(x,y)+M(x',y)\equiv M(x,z)+M(x',z)\pmod 2.
\]
Since $J[C_j]$ is connected, the sum of the two rows is constant
modulo two on $C_j$. Summing along a path in $\overline J[X_i]$
cancels the intermediate rows in pairs, so this holds for any two
rows. Fix $x_0\in X_i$. On $X_j$ take $f_{ji}(y)=M(x_0,y)$ and let
$f_{ij}(x)$ be the common value of $M(x,y)+M(x_0,y)$ modulo two.
This gives~\eqref{xp:aff}.

Say $i$ \emph{varies towards} $j$ when $f_{ij}$ is nonconstant.
Then some nonedge $xx'$ of $X_i$ has different values under
$f_{ij}$, by connectivity in the complement. We say this nonedge
\emph{crosses} the cut towards $j$. Every vertex in $X_j$ then
is adjacent to exactly one of $x,x'$. If $j$ also varies towards $i$,
both choices of this neighbor occur. When only $i$ varies we
write $i\to j$. In that case each vertex in $X_i$ is complete
or anticomplete to $X_j$, and both possibilities occur.

\begin{lemma}\label{xp:double}
Form a graph $K$ by joining two indices when they both vary
towards one another. Then $K$ is $P_4$-free. For any two neighbors
$j,k$ of $i$ in $K$, the cuts of $X_i$ towards $j,k$ agree up to
interchanging their sides.
\end{lemma}
\begin{proof}
Take two neighbors $j,k$ of $i$ in $K$.
First, if $j,k$ are nonadjacent in $K$, then $X_j,X_k$ are complete
to one another. Otherwise, interchanging them if necessary, some
$z\in X_k$ is anticomplete to $X_j$. Take a nonedge of $X_j$
crossing its cut towards $i$. Since $i$ varies towards $k$, there
is a neighbor of $z$ in $X_i$. This neighbor is adjacent to exactly one
end of the nonedge, contrary to~\eqref{xp:zero}.

In either case every $z\in X_k$ has a neighbor in $X_j$, by
completeness or by variation. If a nonedge of $X_i$ crosses the
cut towards $j$ but not towards $k$, choose $z\in X_k$ missing
both its ends, possible by variation at $k$. Its neighbor in $X_j$
contradicts~\eqref{xp:zero} again. By symmetry the two functions
have identical differences on every nonedge, so their sum modulo
two is constant on $X_i$. This proves the assertion about cuts.

Suppose $A,B,C,D$ is an induced path in $K$. We have complete
pairs $X_A,X_C$ and $X_B,X_D$. Also $X_A,X_D$ cannot be
anticomplete. A nonedge of $X_A$ crossing the cut towards $B$,
together with any edge between $X_B$ and $X_D$, would
violate~\eqref{xp:zero}. Take a nonedge $bb'$ in $X_B$ crossing
both cuts towards $A,C$. We can find $x\in X_A$, $z\in X_C$,
$d\in X_D$ such that $xd$ is an edge, $zd$ is absent, and
$x,z$ see the same one of $b,b'$.
\begin{itemize}
\item If some $d\in X_D$ is complete to $X_A$, first choose this
$d$, then a nonneighbor $z\in X_C$ using variation at $C$, then
$x\in X_A$ matching the choice of $z$ on $b,b'$.
\item Otherwise $A\to D$, since $AD$ is absent from $K$.
Choose $x$ complete to $X_D$, then $z$ matching $x$ on $b,b'$,
then a nonneighbor $d$ of $z$ using variation at $D$.
\end{itemize}
Name the common neighbor $b'$. The tuple $(d,h_B,x,b,b',z)$
now gives~\eqref{xp:T}. Indeed, the only neighbors of $d$ are $x,b,b'$,
those of $h_B$ are $b,b'$, and the last four vertices have just the triangle
on $x,b',z$. This proves the lemma.
\end{proof}

\begin{lemma}\label{xp:pure}
Every sufficiently long rooted comb in $J$ of length $T$ and
width at least $w>0$ gives a pure blockade of some length
$T^{1/16}\le k\le T$ and width at least $w/T^4$.
\end{lemma}
\begin{proof}
The earlier immediate outcomes suffice, so assume we have the
sets $X_i$ and graph $K$ on at least $T^{1/4}$ indices.
By Lemmas~\ref{lem:cograph} and~\ref{xp:double}, $K$ has a clique
or stable set of size at least $T^{1/8}$. In the clique case,
take the larger side of the common cut at each index. This fixes
every adjacency between these sets by~\eqref{xp:aff}.

On a stable set of $K$, the relation $i\to j$ is transitive.
Indeed, given $i\to j\to k$, if $x\in X_i$ is anticomplete to $X_j$
then $x$ is anticomplete to $X_k$. Otherwise a neighbor in $X_k$
and a nonedge of $X_j$ crossing its cut towards $k$ contradict
\eqref{xp:zero}. Thus $X_i,X_k$ are not complete and $k\to i$
is impossible. They cannot be anticomplete either, since a
nonedge of $X_i$ crossing its cut towards $j$ and an edge from
$X_j$ to $X_k$ would contradict~\eqref{xp:zero}. Hence $i\to k$.
Moreover the vertices of $X_i$ complete to $X_k$ are a subset of
those complete to $X_j$.

Grouping indices by the longest chain ending at each gives a
chain or antichain of size at least $T^{1/16}$. An antichain
already gives a pure blockade. In a chain, at each index the
sets of vertices complete to the successive later blocks are
nested by the inclusion just proved. There are at most $T$
distinct membership patterns. Keep a largest class at each index.
All pairs are now pure and the width is at least
$w/(4T^3)\ge w/T^4$.
\end{proof}

\subsection{The reduction and the outside vertex}

We explain how the weaker length guarantee in Lemma~\ref{xp:pure}
fits the proof in Section~\ref{sec:transfer}. This is the role of
the polynomial length alternative in \cite[\S7]{tran}.

\begin{lemma}\label{xp:transfer}
In Theorem~\ref{thm:transfer}, condition \textup{(a)} may be
replaced by the following hypothesis. There are constants
$0<\delta\le1$, $q\ge1$ and $T_0$ such that in the complement
of every $H$-free graph, a rooted comb of length $T\ge T_0$ and
width at least $w>0$ yields a pure blockade of length
$T^\delta\le k\le T$ and width at least $w/T^q$.
\end{lemma}
\begin{proof}
The proof of Theorem~\ref{thm:transfer} uses the trace bound only
through Lemma~\ref{tr:one}. In its proof keep $a,f,b$ and set
\[
 A=\max\{9,4b,(q+7)/\delta\},\qquad C=A+2,\qquad
 c=\min\{2^{-10},1/T_0,e^{-4a},4^{-1/\delta}\}.
\]
For $x\le y\le c$ the repeated pair selection in that proof gives
\eqref{tr:onea} or \eqref{tr:oneb} as before unless it meets a comb
in a remaining graph of order $m\ge cn$. Such a comb has length
$1/y\le T\le x^{-2}$ and width at least $m/T^6$.
Apply the new hypothesis. Every incomplete pair of the resulting
pure blockade is anticomplete, so its density is zero. The width
is at least
\[
 \frac{m}{T^{q+6}}\ge\frac{n}{T^{q+7}}\ge\frac{n}{k^C},
\]
since $c\ge y\ge1/T$. Thus we always have \eqref{tr:onea}
or \eqref{tr:oneb}, with $y^{-\delta}\le k\le x^{-2}$.

Keep $S=3C+3$ and $\xi=c^{10}$. In the iteration starting at
$\lambda=\xi$, the only update needed is
$\lambda'=y^{11/3}=\lambda^{11/10}$ for $y=\lambda^{3/10}$,
so the invariant of order at least $\lambda^S n$ and the terminal
bound $x^{10S}n$ are unchanged. For the blockade outcome use
\[
 \lambda^S=y^{10S/3}\ge k^{-10S/(3\delta)},\qquad
 L=C+10S/(3\delta).
\]
Its width is at least $n/k^L$ and $4\le c^{-\delta}\le k\le x^{-2}$.
The final application of Lemma~\ref{lem:fixed} and truncation to
$\lfloor\sqrt k\rfloor$ blocks therefore work with this $L$ and
the same prescription for $d$. This proves the conclusion of
Lemma~\ref{tr:one}, as required.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{xp:graphF}]
The graph $F-4$ has EH by Theorem~\ref{thm:five}, since its
complement is the path $5,2,0,3,1$. Vertex $3$ is nonisolated in
$F-4$. Lemma~\ref{xp:pure} supplies the hypothesis of
Lemma~\ref{xp:transfer} with $\delta=1/16$ and $q=4$.

For condition \textup{(b)} use the graph of
\cite[Proposition~3.3]{tran}. Let $A$ have edges
\[
                         02,03,04,05,12,13,14,23
\]
and put $W=\overline A$. Starting with the path $5,0,2,1$,
first duplicate $2$ by adding a nonadjacent twin $4$, then
duplicate $2$ by adding an adjacent twin $3$. This gives $A$,
so $W$ has EH by Lemma~\ref{lem:cograph}, two applications
of Theorem~\ref{thm:substitution} and complementation.
Take $0<\lambda<1/12$. In $J$ the pairs for edges of $A$ are
complete. For nonedges of $A$ every vertex has at most $\lambda s$
neighbors in the opposite block. Suppose a vertex $z$ outside the
blocks has at least one neighbor and fewer than $s/2$ neighbors
in each block in $J$.

Choose neighbors $x_2,x_5$ of $z$ in their respective blocks.
In the other four blocks choose nonneighbors $x_i$ of $z$ in
turn, avoiding all edges to earlier choices prescribed to be
nonedges by $A$. At each step more than $(1/2-5\lambda)s$ choices
remain. Thus the six representatives induce $A$ except possibly
for $x_2x_5$, and only $x_2,x_5$ are adjacent to $z$ among them. Use
$(x_0,x_1,x_5,x_4,x_2,z)$ if $x_2x_5$ is present and
$(x_0,z,x_3,x_5,x_2,x_1)$ otherwise. In both orders we obtain
the forbidden graph~\eqref{xp:T}, proving the block condition
and hence the theorem by Lemma~\ref{xp:transfer}. Indeed, the
neighbors in later positions, starting at position $0$, are
\[
              \{2,3,4\},\quad \{3,4\},\quad \{4,5\},
              \quad \varnothing,\quad \{5\},\quad \varnothing.\qedhere
\]
\end{proof}
\endgroup
\begingroup
\section{The ordinary net}\label{xp:secnet}

The author previously proved this result as the case $k=1$ of
\cite[Theorem~1.1]{net}. We include the proof for completeness,
simplifying the argument of \cite[\S\S3--5]{net} for the local bound
and applying Theorem~\ref{thm:transfer} to finish the proof.

\begin{theorem}\label{xp:net}
The net, a triangle with a private leaf at each vertex, has the
Erd\H{o}s--Hajnal property.
\end{theorem}

The main task is to count the distinct traces of rows on pins.
We first arrange that the entries at a few additional pins can be
prescribed freely for every trace. When these pins are independent,
we obtain two anticomplete sets of rows with the same traces.
When they form a clique, we use them to exclude three singleton
patterns on any independent triple of pins. The key in this case
is to count the sets of pins missed in common by two nonadjacent
rows.

\subsection{Two restrictions and a counting lemma}

Let $G$ be net-free. Take disjoint sets $R,P$ of rows and pins,
and a marker edge $er$ outside them as in Theorem~\ref{thm:transfer}.
Thus $e$ is complete to $P$ and anticomplete to $R$, and $r$
is anticomplete to both. Put $n=|P|$, $h=h(R)$ and $U=n+h+2$.
Assume $n,h\ge1$, since otherwise there is at most one trace.
For $Y\subseteq P$ write $M_a=Y\setminus N(a)$ for the omissions
of a row $a$ on $Y$. These sets are the complements in $Y$ of the
traces $Y\cap N(a)$. Projecting to $Y'\subseteq Y$ means intersecting
each set with $Y'$. A \emph{rank} consists of the sets of one
cardinality, measured after projection when we restrict the pins.
Two pins distinguish two rows oppositely if the edges
between the two pairs form a matching of size two.

\begin{enumerate}[label=\textup{(\roman*)}]
\item\label{xp:opp} If adjacent pins distinguish two rows oppositely,
the rows are adjacent. Otherwise the triangle of the two pins
and $e$ has the two rows and $r$ as pairwise nonadjacent private
leaves.
\item\label{xp:mid} No pin is adjacent just to the middle two vertices
of an induced four-vertex path of rows. The pin and the middle
vertices would form a triangle with private leaves $e$ and the
ends of the path. The leaves are independent since the path is
induced and $e$ is anticomplete to the rows.
\end{enumerate}

For use throughout put
\[
 B_h=(4h+2)nh^2\le U^5,\qquad K=(n+1)B_h\max\{3,n\}\le U^7,
 \qquad L=(n+1)h\le U^2 .
\]
Among $m\ge1$ rows with distinct traces we can select at least
$m/B_h$ inducing a graph which is prime if it has more than three
vertices. To adapt the proof of Lemma~\ref{lf:prime}, consider the
leaves of the tree left after deleting the singleton nodes.
These leaves are disjoint modules in the graph on the $m$ rows.
Suppose a pin is mixed on four such modules whose representatives
induce a path. Choose neighbors of the pin in the two middle
modules and nonneighbors at the ends. This preserves the path
and contradicts~\ref{xp:mid}. Thus by Lemma~\ref{lem:cograph} a
pin is mixed on at most $h^2$ of these modules, and the rest of
the proof is unchanged.

\begin{lemma}\label{xp:match}
Suppose on a set of rows and a set of pins the two within-pair
adjacency bits agree whenever the crossing edges form a matching
of size two. Then the number of distinct traces is at most $K$.
\end{lemma}
\begin{proof}
Choose one row per trace. In a rank of size $m$ the traces are
incomparable. Make the preceding selection of $t\ge m/B_h$ rows.
If $t>3$, Lemma~\ref{lf:petals} applies, since all row pairs using
two columns oppositely have the adjacency of the columns. The
traces or their complements have disjoint nonempty petals,
so $t\le n$. Summing over at most $n+1$ ranks proves the bound.
\end{proof}

As in Section~\ref{lf:housesec}, $D\subseteq P\setminus Y$ is free
for a family $\mathcal F$ of traces on $Y$ if each trace occurs with
every assignment of bits on $D$. We prove $|\mathcal F|\le U^{130}$
in each of the following cases, always assuming $\mathcal F\ne\varnothing$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $D$ consists of four independent pins, all complete to $Y$
or all anticomplete to $Y$.
\item $D$ consists of three pairwise adjacent pins, all complete to
$Y$ or all anticomplete to $Y$.
\end{enumerate}
We explain how to obtain these cases at the end of the proof.

\subsection{Four independent free pins}

Write $D=\{s,p_1,p_2,p_3\}$. For each $i=1,2,3$ choose a list of
rows, one per trace in $\mathcal F$, each adjacent just to $s,p_i$
in $D$. The three lists are disjoint by their entries on $D$.
We use a parity observation. Suppose three rows have common
neighbor $s$ and three independent pins nonadjacent to $s$ each
have exactly one neighbor on the triple, these neighbors being
distinct. The rows span an even number of edges. A triangle
would have the three pins as leaves. If the only edge were $ab$
and the third row were $c$, the triangle $s,a,b$ would have
independent private leaves $c$ and the pins belonging to $a,b$.

In particular every triple with one row from each list spans an
even number of edges, using $p_1,p_2,p_3$. Hence we can give
the rows binary labels so that rows in distinct lists are adjacent
exactly when their labels differ. First choose one base row per
list and label the three accordingly. For any other row, parity
on its triple with the two base rows in the other lists makes the
two prescriptions for its label agree. For any pair in different
lists, parity with the base row in the third list now gives the
required adjacency.

Keep at least $|\mathcal F|/8$ traces with the same ordered triple
of labels. Two of the three labels coincide. The corresponding
lists $A,A'$ are anticomplete, with private pins $p,p'$.
For $a\in A$ write $a'$ for the unique row of $A'$ with the same
trace on $Y$ as $a$. If $D$ is complete to $Y$, two distinct
retained traces would give a pin $y\in Y$ adjacent to some
$a\in A$ and nonadjacent to some $b'\in A'$. The adjacent pins
$y,p'$ distinguish $a,b'$ oppositely, violating~\ref{xp:opp}.
Thus $|\mathcal F|\le8$ in this case.

Assume then that $D$ is anticomplete to $Y$. Keep a largest rank
of size $m\ge |\mathcal F|/(8(n+1))$. In $A$ select $t\ge m/B_h$
rows as above and keep the corresponding rows in $A'$. Assume
$t>3$, so the selected set $X\subseteq A$ induces a prime graph.
Delete pins of $Y$ constant on $X$ and keep one pin per remaining
neighborhood on $X$. This preserves incomparability, since both
directions of every difference persist. On this reduced set of pins
write $O_y=\{a\in X:y\in M_a\}$. These supports are distinct,
nonempty and proper.

If $O_i,O_j$ are incomparable, take opposite witnesses in $X$
and replace one by the corresponding row in $A'$. The two rows
are now nonadjacent, so $ij$ is absent by~\ref{xp:opp}.
Thus adjacent pins have strictly nested supports. Moreover, if
$ab$ is an edge in $X$ and $i\in M_a\setminus M_b$,
$j\in M_b\setminus M_a$, no row $w\in X$
omits both $i,j$. Otherwise $a,b,w'$ have common neighbor $s$
and independent private pins $j,i,p'$ nonadjacent to $s$. Their
only edge is $ab$, contrary to parity.

Consequently, for $w\in X$ and any set of pins $Z\subseteq M_w$,
the rows of $X$ have at most $L$ distinct traces on $Z$.
Indeed, take one representative per trace and group them by trace
size on $Z$. If $a,b$ in the same group were adjacent, their
distinct projections of equal size would give
$i\in Z\cap(M_a\setminus M_b)$ and $j\in Z\cap(M_b\setminus M_a)$.
But $w$ omits both, which we have just ruled out. Thus each of
the at most $n+1$ groups is a stable set of size at most $h$.

\paragraph{Minimal omissions.}
For each $y$ put
\[
 D_y=\{x:xy\in E(G),\ O_x\subsetneq O_y\},\qquad
 Z_y=O_y\setminus\bigcup_{x\in D_y}O_x .
\]
The $Z_y$ cover $X$. Indeed, every row has an omission by
incomparability, and we can choose one with inclusion-minimal
support among its omissions.

Suppose first that $D_y$ is empty. We claim that each component
of $G[O_y]$ is a module in $G[X]$. If a component is not a
module, some $a\in X\setminus O_y$ is mixed on it, so it contains
an edge $bv$ with $ab$ present and $av$ absent.
Choose $x\in M_v\setminus M_b$ by
incomparability. If $x\in M_a$, then $x$ and $y\in M_b\setminus M_a$
distinguish $a,b$ oppositely, yet $v$ omits both. This is impossible
by the property of row edges just proved, so $ax$ is present.

If $xy$ is absent, the triangle $x,a,b$ has independent private
leaves $b',y,v$, respectively. Indeed, $b'$ agrees with $b$ on
$x,y$ and is anticomplete to $X$, while $v$ is nonadjacent to
$a,x,y$. Thus $xy$ is present, and nesting with
$b\in O_y\setminus O_x$ gives $x\in D_y$, a contradiction.
Since $O_y$ is proper, primeness makes its
components singletons. Hence $|Z_y|\le h$.

Now suppose $D_y$ is nonempty and fix $x\in D_y$.
Every row in $Z_y$ is adjacent to $x$
and nonadjacent to $y$. A pin mixed on $Z_y$ is nonadjacent to
$y$. Indeed, if its support contained $O_y$ it would miss all of
$Z_y$, and if strictly contained in $O_y$ it would belong to $D_y$
and see all of $Z_y$. These are the only possibilities for a
neighbor of $y$ by nesting.

Among pins mixed on $Z_y$, those adjacent to $x$ have supports
strictly containing $O_x$, again by nesting since $Z_y$ is disjoint
from $O_x$. They are all omitted by any one row in $O_x$, so give
at most $L$ projections. On the remaining mixed pins
Lemma~\ref{xp:match} applies. One direction follows from~\ref{xp:opp}.
For the other, suppose adjacent rows $a,b\in Z_y$ have nonadjacent
pins $i,j$ in this group seeing just $a,b$, respectively, on the
pair. The triangle $x,a,b$ then has independent private leaves
$y,i,j$ in that order. Indeed, there are no edges from $i,j$
to $x,y$, and $y$ is nonadjacent to both rows. Since the two
projections together cover every pin mixed on $Z_y$, they
determine the entire trace. Thus $|Z_y|\le LK$. Including the
case $t\le3$ gives
\[
             |\mathcal F|\le8(n+1)B_h\max\{3,nLK\}\le U^{18}.
\]

\subsection{Three pairwise adjacent free pins}

If the three pins are anticomplete to $Y$, keep one row per trace
adjacent to the first pin and nonadjacent to the second. For
Lemma~\ref{xp:match}, one direction is~\ref{xp:opp}. Conversely
if adjacent rows have nonadjacent opposite pins in $Y$, those
rows and the first free pin form a triangle. The two opposite
pins and the second free pin are independent private leaves,
a contradiction. Thus at most $K$ traces occur.

Assume that the three free pins are complete to $Y$. For each of
them choose a list of rows realizing every trace in $\mathcal F$
once, each row adjacent to just that pin among the three. The lists
are pairwise disjoint and pairwise complete by~\ref{xp:opp}. Hence
\begin{equation}\label{xp:triple}
 \text{no independent triple in $Y$ has all three singleton
 projections in $\mathcal F$.}
\end{equation}
Indeed, suppose the projections to independent pins $x,y,z\in Y$
include $\{x\},\{y\},\{z\}$. Choose rows realizing these singletons
in the first, second and third lists respectively. They form a
triangle with $x,y,z$ as independent private leaves.

Keep the first list. Condition~\eqref{xp:triple} persists under
restricting the rows or projecting to fewer pins, since each
singleton in the projection already occurred on that triple.
Whenever pins distinguishing two rows oppositely must be adjacent,
there are at most $L$ distinct traces on those pins. Indeed, take
one representative per projected trace. In each rank, distinct
traces are incomparable and hence admit opposite distinguishers.
By~\ref{xp:opp} the representatives in that rank form a clique.

\paragraph{Counting by intersections.}
On a rank of distinct omissions color each row nonedge $ab$
by $M_a\cap M_b$. If at most $\kappa$ colors occur, there are at
most $h(1+n\kappa)$ rows. Rows incident with no nonedge form a clique.
Give each other row an inclusion-maximal incident color and a
pin in its omission set outside that color, possible by
incomparability. Rows with both choices the same form a clique,
since otherwise their nonedge would have a strictly larger color.

For a nonedge $ab$ choose
$p\in M_a\setminus M_b$, $q\in M_b\setminus M_a$.
Fix $p,q$ and let $A,B$ be the classes with bits $01,10$
on $p,q$, respectively. Here $a\in A$ and $b\in B$.
Between these classes, whenever the crossing edges on two rows
from each form a matching of size two, the within-class bits
agree. Otherwise the four rows induce a path with $p$ or $q$
adjacent just to its middles, violating~\ref{xp:mid}.

\paragraph{Pins adjacent to both distinguishers.}
On $Y_{11}=Y\cap N(p)\cap N(q)$ the traces of nonadjacent $a,b$
agree by~\ref{xp:opp}, since any difference would oppose $p$
or $q$. There are at most $Z=(n+1)L$ such common traces.
Indeed, choose one nonedge $a_i b_i$ per distinct common trace
of a fixed size. For $i\ne j$ all $a_i b_j$ are edges since
the common traces differ. Thus the two internal graphs on
indices coincide by the matching observation. If a pin of $Y_{11}$
omitted at $i$ occurs at two distinct nonneighbors $j,k$ of $i$
in this graph, it is adjacent just to the middles of the induced
path $a_i,b_j,a_k,b_i$. This violates~\ref{xp:mid}. Every
nonneighbor of $i$ contains a pin omitted at $i$ by equality
of sizes. The complement degree is therefore at most $n$,
and greedy coloring of the complement gives at most $(n+1)h$
indices. Summing over sizes gives $Z$.

\paragraph{Overlapping supports.}
For any restricted family put $O_x=\{a:x\in M_a\}$. Suppose
that for all pins $x,y$ retained in this family
\begin{equation}\label{xp:overlap}
 O_x,O_y\text{ intersect and are incomparable}
       \quad\Longrightarrow\quad xy\in E(G).
\end{equation}
Then the number of traces is at most
\[
                     P_0=(n+1)h(1+n^3ZL^2)\le U^{13}.
\]
Indeed, the implication persists on taking representatives and
ranks. Use $p,q$ as above in a rank, and let
$V_p=\{y:O_p\subseteq O_y\}$. Every pin of $V_p$ is omitted by
$a$, hence opposite distinguishers in $V_p$ are adjacent
by~\eqref{xp:overlap}, giving at most $L$ projections. If a common
omission $y$ is nonadjacent to $p$, then $O_p,O_y$ intersect at
$a$ and are comparable, with $b\in O_y\setminus O_p$. Thus $y\in V_p$.
The symmetric statement holds for $q$. The color is the union
of its part in $Y_{11}$, $M_b\cap V_p$ and $M_a\cap V_q$. This
gives at most $n^2ZL^2$ colors, proving the bound.

\paragraph{Pins adjacent to exactly one distinguisher.}
Return to an arbitrary rank and the fixed $p,q$. For any nonedge
$ab$ with $a\in A$, $b\in B$, project to the pins adjacent to $p$
but not to $q$, excluding $p,q$ themselves. On these pins we have
$M_b\subseteq M_a$. Indeed, a pin omitted by $b$ and seen by $a$
would distinguish these rows oppositely to $p$, violating~\ref{xp:opp}.

Consider the rows of $B$ with a nonadjacent partner in $A$.
Their projections satisfy~\eqref{xp:overlap}. If $b$ omits $x,y$,
so does its partner $a$, which sees $q$. If $O_x,O_y$ are also
incomparable, two rows of $B$ see just $x$ and just $y$ on
$q,x,y$, respectively, since both miss $q$. The row $a$ sees
just $q$. As $q$ misses $x,y$, these three singletons force $xy$
by~\eqref{xp:triple}. This part of the color is the projection
of $M_b$, so has at most $P_0$ values. The same bound applies
on pins adjacent only to $q$.

\subsection{Pins adjacent to neither distinguisher}

The main difficulty is that a fixed endpoint gives few
intersections, but both endpoints can vary. We first bound the
number when the two lists are anticomplete. To reduce to such
pairs of lists, we sample nonedges and order their first endpoints
by inclusion of their neighborhoods on the second list.

More precisely, it remains to count
\[
     C(a,b)=M_a\cap M_b\qquad (a\in A,\ b\in B,\ ab\notin E(G)),
\]
where in this subsection we project omissions to the pins of
$Y\setminus\{p,q\}$ adjacent to neither $p$ nor $q$.
For fixed $a\in A$ the rows in $B$ have at most $L$ projections
on $M_a$. Indeed, opposite distinguishers $x,y$ there must be
adjacent by~\eqref{xp:triple} on $q,x,y$, using $a$ for the
singleton $q$. The symmetric bound holds on $M_b$ for fixed
$b\in B$. Thus the sets $C(a,b)$ have at most $L^2$ projections
on $M_v$ for any fixed endpoint $v$. For example, if $v\in A$,
choose $X=M_b\cap M_v$ in at most $L$ ways. For each such $X$ fix
a row $b_0\in B$ omitting all of $X$. The bound on $M_{b_0}$
then gives at most $L$ choices for $M_a\cap X$.

\paragraph{Anticomplete pairs of sets.}
For anticomplete $A_0\subseteq A$ and $B_0\subseteq B$,
at most $T=1+n^2L^2$ distinct $C(a,b)$ occur between them.
Write $A_x,B_x$ for the omission supports of $x$ on $A_0,B_0$.
Fix a nonempty $C=C(a,b)$ with $a\in A_0$, $b\in B_0$.
For $x,y\in C$ with $A_x,A_y$ incomparable, we have $xy$
present by the preceding argument on $M_b$. Hence $B_x=B_y$.
Otherwise some row in $B_0$ distinguishes $x,y$ oppositely to
one of the $A_0$ witnesses, contradicting~\ref{xp:opp}.
The symmetric implication holds as well.

Choose $s,t\in C$ minimizing $A_s,B_t$ respectively under
inclusion among the pins in $C$. Outside the two sets
\[
                 \{x:B_x=B_s\},\qquad \{x:A_x=A_t\},
\]
membership in $C$ is equivalent to $A_s\subseteq A_x$ and
$B_t\subseteq B_x$. Indeed, membership forces comparability
by the two implications and then inclusion by minimality.
Conversely $a\in A_s,b\in B_t$. All pins of the first exceptional
set are omitted by $b$, so the projection of $C$ there is an
$A_0$ projection on that fixed set, with at most $L$ possibilities.
The second set is symmetric. Choosing $s,t$ and both projections,
and allowing the empty intersection, proves the bound.

\paragraph{A sample with a distinguishing pin for every triple.}
Let $m$ count all distinct $C(a,b)$ and put $d=U^{24}$. Suppose
$m>2+L^8d^3$. Select one nonedge per distinct set and sample $d$
of them uniformly without replacement. For two fixed indices
$j,k$ at most $L^8$ distinct sets are contained in
\[
                 M_{a_j}\cup M_{b_j}\cup M_{a_k}\cup M_{b_k}
\]
by the four projection bounds $L^2$. Conditional on the choices
at $j,k$, the set at any other index is uniform among the $m-2$
remaining sets. The expected number of
ordered triples of distinct indices $i,j,k$ with $C(a_i,b_i)$
so contained is at most $d^3L^8/(m-2)<1$. Fix a sample with none.
All $a_i$ are distinct, as are all $b_i$, since a repeated
endpoint gives such a containment. For each triple $i,j,k$
there is now a pin missing both endpoints at $i$ and adjacent to
all four endpoints at $j,k$. By~\ref{xp:mid} there is no induced
path from $a_i$ to $b_i$ with one middle vertex at $j$ and one at
$k$.

\paragraph{Chains.}
Order indices by inclusion of the neighborhoods of $a_i$ on
$B_* = \{b_1,\ldots,b_d\}$, breaking ties in a fixed order.
Renumber a chain $1,\ldots,l$ by increasing inclusion. Within the
chain $a_i b_j$ is an edge precisely when $i>s_j$ for some
$j\le s_j\le l$, since $a_j b_j$ is absent. At most $T$ of
the intervals $[j,s_j]$ contain any one point. Their two lists
are anticomplete and their common omissions are distinct.
Partition the intervals into at most $T$ classes of disjoint
intervals, assigning each in turn by increasing left endpoint
to a class with no earlier interval covering that endpoint.

Within one class $a_j b_i$ is an edge precisely when $i<j$.
For $i<j<k$ we cannot have both $b_i b_j$ and $a_j a_k$ absent,
since $a_j,b_i,a_k,b_j$ would be the forbidden path. Thus indices
$j$ having an earlier $B$-nonneighbor give a clique of $a_j$,
and the remaining indices a clique of $b_j$. Each class has
size at most $2h$, so every chain has length at most $2hT$.

\paragraph{Incomparable neighborhoods.}
Grouping by the maximum chain length ending at an index gives
at least $d/(2hT)$ incomparable neighborhoods. These $a_i$ have
distinct traces on the original $Y$, so the selection preceding
Lemma~\ref{xp:match} gives at least $d/(2hTB_h)$ rows, inducing
a prime graph if there are more than three. In that case apply
Lemma~\ref{lf:petals} with the full $B_*$ as columns. The
neighborhoods remain incomparable and the matching observation
for $A,B$ verifies the hypothesis. Each matched $b_i$ has at
most one neighbor or at most one nonneighbor among the selected
rows. Indeed, constant columns have this property as well as
columns belonging to a single petal.

For indices of the first kind join $i,j$ if $a_i b_j$ or $a_j b_i$
is present. Every induced subgraph has at most as many edges
as vertices, by counting at the $b_i$. Deleting vertices of
degree at most two successively and coloring in reverse order
gives three colors. Each color class gives two anticomplete
lists, hence has size at most $T$. On the remaining indices
the only missing crossing pairs are diagonal, so the two
internal graphs coincide by the matching observation. No $i$
has two distinct internal nonneighbors $j,k$, by the forbidden
path $a_i,b_j,a_k,b_i$. The complement has maximum degree at
most one, giving at most $2h$ indices by two-coloring. Even
allowing a selection of size at most three we have
\[
  d\le(2hT)B_h(3T+2h+4)\le U^9 U^5 U^9<U^{24},
\]
since $T\le U^7$. This contradiction gives $m\le2+L^8d^3\le U^{89}$.

Thus on any original rank the number of colors is at most
$n^2 ZP_0^2U^{89}\le U^{120}$, by choosing $p,q$ and the
four parts of the color. Neither $p$ nor $q$ belongs to it.
Counting by intersections and summing over ranks now gives
\[
             |\mathcal F|\le(n+1)h(1+nU^{120})\le U^{130}.
\]

\subsection{Removing the free pins and applying the criterion}

\begin{proof}[Proof of Theorem~\ref{xp:net}]
First suppose a family on $Y$ has twenty free pins. Partition
$Y$ by adjacency to them into at most $2^{20}$ classes. On
each class at least ten free pins are all complete to it or
all anticomplete to it. Among ten vertices there is a triangle
or a stable set of size four. Indeed, separating neighbors
and nonneighbors of one vertex gives the Ramsey recurrence
$R(s,t)\le R(s-1,t)+R(s,t-1)$ and hence $R(3,4)\le\binom52=10$.
Projection to a class preserves all assignments on the chosen
pins. The bounds above apply to each projection, and their
product bounds the family by $U^{130\cdot2^{20}}$.

Keeping $R,P$ fixed, let $f_j(l)$ be the largest $|\mathcal F|$
over disjoint $Y,D\subseteq P$ of sizes $l,j$, respectively, with
$D$ free for $\mathcal F$ on $Y$. Set $f_j(l)=0$ if $l+j>n$.
For $0\le j<20$ and $1\le l\le n$,
\[
              f_j(l)\le f_j(l-1)+f_{j+1}(l-1),\qquad f_j(0)\le1.
\]
Indeed, after forgetting one coordinate, every projected trace
keeps the $j$ free pins, and on the traces with both extensions
the forgotten pin is free as well. Thus a uniform bound $M\ge1$
for $f_{j+1}$ on $0\le l\le n$ gives the bound $(n+1)M$ for
$f_j$ by summation. This proves the trace condition with
\[
             f_0(n)\le(n+1)^{20}U^{130\cdot2^{20}}
                    \le U^{20+130\cdot2^{20}}.
\]

Deleting a leaf of the net gives the bull, and the attachment
vertex still belongs to the triangle. Take as index graph $W$
a four-vertex path together with an isolate. Both the bull and
$W$ have EH by Theorem~\ref{thm:five}, proved in
Section~\ref{sec:five}.

For the block condition let $0<\lambda<1/4$
and suppose $v$ is as in the forbidden situation of
Theorem~\ref{thm:transfer}\ref{it:mix}. Choose nonneighbors $p,q$
of $v$ in the first and last blocks of the path, respectively.
In the second choose a neighbor $a$ of $v$ adjacent to
$p$, and in the third a neighbor $b$ of $v$ adjacent to $a,q$.
There are more than $(1/2-\lambda)s$ and $(1/2-2\lambda)s$
choices respectively. Take a neighbor $u$ of $v$ in the isolated
block. The triangle $v,a,b$ has private leaves $u,p,q$, respectively.
Indeed, $u$ misses the path blocks, $p,q$ miss $v$ and
$pq,pb,qa$ are absent by the path nonedges. This net is
forbidden. Theorem~\ref{thm:transfer} completes the proof.
\end{proof}
\endgroup
\clearpage
\begingroup
\def\eps{\varepsilon}
\def\topic#1{\par\smallskip\noindent\textbf{#1.}\enspace}
\section{The domino and paired blocks}\label{dm:sec:domino}
Let $D$ be the domino, with outer cycle $0,1,2,3,4,5,0$ and sole
chord $03$. Its two squares share the edge $03$.

\begin{theorem}\label{thm:domino}
The domino has the Erd\H{o}s--Hajnal property.
\end{theorem}

Throughout the proof, $G$ is domino-free and $J=\overline G$.
Equivalently, in $J$ the edges between two disjoint triangles
cannot form a matching of size two. Indeed, label
the triangles $a,a',c$ and $b,b',d$ with matching edges $ab,cd$.
In $G$ the cycle in Figure~\ref{dm:fig:signs}
\[
                         a,b',c,b,a',d,a
\]
has sole chord $a'b'$. The eight missing chords are exactly the
six triangle edges and the two matching edges in $J$.
Thus it will suffice to exhibit the two triangles and their
crossing edges in $J$ whenever we use this description.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.08cm,y=1cm,
 dot/.style={circle,draw,fill=black,inner sep=1.4pt},
 every label/.style={font=\small,inner sep=2pt}]
 \node[dot,label=above:$a$] (a) at (-1,.55) {};
 \node[dot,label=above:$b'$] (bp) at (0,.55) {};
 \node[dot,label=above:$c$] (c) at (1,.55) {};
 \node[dot,label=below:$b$] (b) at (1,-.55) {};
 \node[dot,label=below:$a'$] (ap) at (0,-.55) {};
 \node[dot,label=below:$d$] (d) at (-1,-.55) {};
 \draw (a)--(bp)--(c)--(b)--(ap)--(d)--(a) (ap)--(bp);
 \begin{scope}[xshift=5cm]
 \node[dot,label=above:$a$] (a2) at (0,.55) {};
 \node[dot,label=left:$a'$] (ap2) at (-.86,0) {};
 \node[dot,label=below:$c$] (c2) at (0,-.55) {};
 \node[dot,label=above:$b$] (b2) at (1.1,.55) {};
 \node[dot,label=right:$b'$] (bp2) at (1.96,0) {};
 \node[dot,label=below:$d$] (d2) at (1.1,-.55) {};
 \draw (a2)--(ap2)--(c2)--(a2) (b2)--(bp2)--(d2)--(b2)
       (a2)--(b2) (c2)--(d2);
 \end{scope}
\end{tikzpicture}
\caption{The forbidden configurations in $G$ (left) and $J$ (right).
Equal labels identify the same vertices.}\label{dm:fig:signs}
\end{figure}

\topic{Terminology}
We use the terminology of Section~\ref{sec:common}.
A subblockade consists of nonempty subsets of
distinct blocks, and its relative width is the least fraction
retained in a block used. If a blockade lies in a specified ambient
set, we also speak of its width relative to the order of that set.
The \emph{error} of a pair of nonempty blocks is the smaller
of its densities in $G$ and $J$. When the error is below $1/2$,
the majority bit in $G$ is $1$ if the density in $G$ exceeds $1/2$
and $0$ otherwise. An error is a vertex pair whose adjacency
disagrees with that bit. The error of a blockade is the largest
error of its pairs.

As for a rooted comb, a \emph{handle} of a block is a vertex
outside the blockade complete to that block and anticomplete to
all the others. Here we require no root. For two disjoint nonempty
sets $A,B$, a \emph{distinguishing pair} $(u,v)$ consists of
distinct vertices outside $A\cup B$ whose neighborhoods in
$A\cup B$ are $A$ and $B$, respectively. We allow either
adjacency between $u,v$. If $(u,v)$ distinguishes $A,B$ in $G$,
then $(v,u)$ distinguishes $A,B$ in $J$.

\topic{Strategy}
Neither $D$ nor its complement has a leaf. Instead of growing a
forbidden graph from a leaf deletion, we will first obtain
blockades of small error and then use induced paths to force
exact nonadjacencies. The principal local step is
Corollary~\ref{dm:both}. Suppose $A,B$ admit a distinguishing pair $(u,v)$
and have low density in $G$ or $J$. We can either reduce this
density to a prescribed value by deleting few vertices or find,
inside one of the sets, a restricted set
or a blockade of small error. The order lost in the last two outcomes
is polynomial in the scale at which we succeed.

\begin{enumerate}
\item We first treat low density in $G$. If $u,v$ are nonadjacent
in $G$, the crossing edges partition into complete bipartite graphs. We
select disjoint ones with little interaction. This gives two
sequences of blocks, paired by complete joins. The key is to handle
the possibility that the sparser of the two sequences varies with
the pair of indices. A family of adjacency tests and an ordering
argument make many of the pairs nearly homogeneous within a single
sequence. We develop this part first, before constructing the paired
blocks in Section~\ref{dm:sec:rect}.
\item For low density in $J$ (Section~\ref{dm:sec:j}) a different
restriction holds. When $u,v$ are nonadjacent in $J$, take two
adjacent vertices $a,b$ of the first side. In the second side the
neighbors of $a$ but not $b$ are anticomplete to the neighbors of
$b$ but not $a$. We show that on a small set of test vertices,
many vertices then have identical neighborhoods. Two successive
minimizations balance the size of a set against the number of edges
from it to the rest of a neighborhood.
Sampling and another application of the low-density result in $G$
give the desired estimates.
\item In Section~\ref{dm:sec:both} we iterate these steps, finding
new distinguishing pairs as needed. Section~\ref{dm:sec:mixed} uses the pentagon
with a leaf (Theorem~\ref{thm:pentagon}) to pass from the approximate
blockades to an exact complete or anticomplete pair with one large
side. Repetition and induction on the order give
Theorem~\ref{thm:domino}.
\end{enumerate}
This last part adapts the sparsification approach of
\cite{hjz,net}. We use Lemmas~\ref{lem:fixed}
and~\ref{lem:bulk} for the initial restriction and the final
induction, respectively. All assertions for
sufficiently small parameters below are uniform in the host order.

\subsection{Squares in four distinct blocks}\label{dm:sec:square}
The first observation concerns an arbitrary blockade. If an induced
square cannot meet four distinct blocks, we obtain either complete
pairs or very sparse pairs among many of the blocks. The length in
this statement is independent of the desired density.

\begin{lemma}\label{dm:trans}
Let $t$ be sufficiently large, let $0<\eps\le t^{-16}$, and let $U_1,\ldots,U_t$ be a
blockade in an arbitrary graph. If no square meets four distinct blocks, some subblockade of
length $k=\lceil t^{1/100}\rceil$ and relative width at least $\eps^3$ is either
complete or has all pair densities at most $\eps$.
\end{lemma}

\begin{proof}
Give each vertex of $U_i$ weight $1/|U_i|$. Write $\mu$ for this measure, of total mass
$t$, and use product weights on ordered tuples. Only edges between distinct blocks are
counted. Write $N(x)$ for the neighbors of $x$ in other blocks, and $d(x)=\mu(N(x))$.

Suppose that the complete conclusion fails. For every two nonadjacent vertices $x,y$ of
distinct blocks, fewer than $k$ other indices $j$ satisfy
\[
                   \mu(N(x)\cap N(y)\cap U_j)\ge\eps^3.
\]
Indeed, these common neighborhoods are pairwise complete, since a nonedge between two of
them would complete a square in four distinct blocks with $x,y$. In particular $\mu(N(x)\cap
N(y))\le k+t\eps^3\le2k$.

\topic{Many edges}
Suppose the total ordered edge weight is at least $t^{19/10}$. For each center $z$ let
$b(z)$ be the weight of ordered nonadjacent pairs in $N(z)$ from distinct blocks. We
write integrals for sums with respect to the vertex weights. By the preceding bound,
\[
                      \int b(z)\,d\mu(z)\le2kt^2.
\]
The centers with $b(z)>t^{6/5}$ have mass at most $2kt^{4/5}=o(t^{9/10})$. Since
$d(z)\le t$, some other center has $d(z)\ge t^{9/10}/2$.

For this $z$, at least $t^{9/10}/4$ sets $N(z)\cap U_j$ have mass at least $t^{-1/5}$,
as all smaller ones together have mass at most $t^{4/5}$. Among these sets the mean
nonedge density over distinct pairs is at most
\[
               \frac{t^{6/5}}{(t^{9/10}/4)(t^{9/10}/4-1)t^{-2/5}}
                      =O(t^{-1/5}).
\]
Thus $2k$ of them have nonedge density at most $t^{-1/10}$ on every pair, by taking a
uniform sample without replacement and applying the union bound. Discard from each set
the vertices with nonneighbor fraction greater than $t^{-1/25}$ in any other sampled
set. The fraction lost is at most $2kt^{-3/50}<1/2$ per set. If all pairs are now
complete, we are done. Otherwise take a remaining nonadjacent pair from distinct sets.
In every other sampled set their common neighborhood has mass at least
$(1/2-2t^{-1/25})t^{-1/5}\ge\eps^3$. This contradicts the first paragraph.

\topic{Few edges}
We may now assume that the ordered edge weight is below $t^{19/10}$. Discard the
vertices with $d(x)>t^{24/25}$, of total mass at most $t^{47/50}$. Keep a residual
subset of every block not yet used, initially the part left by this deletion. Set
$s=\eps^2$. As long as fewer than $k$ outputs have been selected, look for a remaining
vertex $x$ with at least $t^{1/20}$ distinct other indices $j$ such that
\[
               S_j=N(x)\cap \{\text{remaining vertices of }U_j\}
                    \quad\text{has mass at least }s.
\]
If one exists, remove its whole block and all neighbors of $x$ from the residual sets,
remembering the sets $S_j$ as they stood before these removals. Each remaining vertex
$y$ is nonadjacent to $x$ and in a different block. Hence $\mu(N(y)\cap S_j)\ge\eps^3$
for fewer than $k$ of the candidate indices. Choose an index $j$ for which the total
mass of these exceptional $y$ is at most $kt^{19/20}$. Save $S_j$ as an output block,
remove the remainder of $U_j$, and discard the exceptional vertices. Each later vertex
has at most an $\eps^3/s=\eps$ fraction of neighbors in this output block.

Over $k$ steps the discarded and used mass is at most
\[
                t^{47/50}+k(2+t^{24/25}+kt^{19/20})=o(t).
\]
If $k$ outputs have been selected, these suffice. If no suitable $x$ exists earlier, use
only the residual sets of mass at least $1/2$, of which there are at least $t/2$. Choose
$k$ of these indices uniformly without replacement. For any vertex $y$ of a selected
set, conditional on its index being selected, the probability of having at least $s$
neighborhood mass in another selected set is at most $kt^{1/20}/(t/2-1)$. The expected
total mass of such vertices in the $k$ chosen sets is at most $k^2t^{1/20}/(t/2-1)<1/4$.
Make a choice meeting this bound and discard these vertices. Each set retains mass at
least $1/4$ and each pair has density at most $4s\le\eps$.
\end{proof}

\begin{lemma}\label{dm:sqedge}
In a graph on $r\ge1$ vertices with clique number $h$, the edges lying in no square form a
graph of average degree at most $2h\sqrt r$.
\end{lemma}
\begin{proof}
Write $K$ for the graph of those edges and $d_i$ for its degrees. Each $K$-neighborhood
contains at least $d_i(d_i-h)/(2h)$ nonedges of the original graph by Tur\'an's theorem.
Indeed, if the complement on this neighborhood has $q$ edges
and $d_i>0$, put its vertices in random order and keep those
preceding all their neighbors. This gives a stable set of expected
size $\sum_v(1+\deg(v))^{-1}\ge d_i^2/(d_i+2q)$ by
Cauchy--Schwarz, and that size is at most $h$.
Each nonedge is counted at most $h$ times, since nonadjacent common $K$-neighbors of its
ends would give a square through a $K$-edge. Thus the mean degree $\bar d$ of $K$
satisfies $\bar d(\bar d-h)\le h^2r$ by convexity. The stated estimate follows.
\end{proof}

\begin{corollary}\label{dm:comb}
Let $G$ be domino-free and let the blockade $U_1,\ldots,U_t$ have distinct handles $b_i$ outside all
blocks, with $b_i$ complete to $U_i$ and anticomplete to every other block. Let $t$ be
sufficiently large and $0<\eps\le t^{-16}$. If the handles contain a clique of order
$r\ge t^{1/10}$, there is a subblockade of length at least $t^{1/1000}$ and relative
width at least $\eps^3$ which is complete or has all densities at most $\eps$. Otherwise
one can retain at least $t^{3/10}$ indices such that adjacent handles have anticomplete
blocks.
\end{corollary}
\begin{proof}
If a square $a,b,c,d,a$ among four distinct blocks has $a\in U_i,b\in U_j$ with $b_i
b_j$ an edge, the cycle
\[
                         a,b_i,b_j,b,c,d,a
\]
has sole chord $ab$. Indeed, $ac,bd$ are absent and each handle is anticomplete to the three
blocks other than its own. Thus the clique case follows from Lemma~\ref{dm:trans}. Conversely, if
$b_i,b_j,c,d,b_i$ is a square on handles and $a\in U_i,b\in U_j$ are adjacent, then
$b_i,a,b,b_j,c,d,b_i$ has sole chord $b_i b_j$ by the same reasoning. When the clique
case fails, Lemma~\ref{dm:sqedge} and Tur\'an's bound for the independence number yield
at least $t/(1+2t^{3/5})\ge t^{3/10}$ indices such that every edge
between their handles lies in a square of the original handle graph.
\end{proof}

\subsection{Two sequences of blocks}\label{dm:sec:paired}
Consider two sequences $(A_i)_{i=1}^t$ and $(B_i)_{i=1}^t$ of blocks
in a domino-free graph, with all $2t$ blocks disjoint. We call
the pairs $A_i,B_j$ with $i\ne j$ off-diagonal. Consider the
following conditions.
\begin{enumerate}[label=(\roman*)]
\item Each $A_i$ is complete to $B_i$.
\item For every off-diagonal pair $A_i,B_j$, each vertex of either block
has at most a $\lambda$ fraction of neighbors in the other.
\item An edge $ab$ with $a\in A_i,b\in B_j$ and $i\ne j$ implies that $a$ is complete to $A_j$ and
$b$ is complete to $B_i$.
\item For each ordered pair $(i,j)$ of distinct indices, either every
vertex of $A_i$ is uniform on $A_j$, or every vertex of $B_i$ is
uniform on $B_j$.
\end{enumerate}
We begin with just the first two conditions. All widths and degrees
below are relative to the indicated blocks, which may have different orders.

\begin{lemma}\label{dm:cover}
Let $r$ be sufficiently large and let $0<\eps\le r^{-16}$. Assume (i)--(ii) on $r$
indices with $\lambda\le r^{-4}$, and suppose that for each $i\ne j$ at least one
of the pairs $A_i,A_j$ and $B_i,B_j$ is complete. One of the two
sequences contains a subblockade of length
at least $r^{1/1000}$, relative width at least $\eps^3/2$ and error at most $\eps$.
\end{lemma}
\begin{proof}
Suppose one sequence contains a clique of order $u\ge r^{1/10}$
whose vertices lie in distinct blocks. Retain the corresponding
indices in the other sequence and discard all off-diagonal neighbors
of the clique, costing at most $r\lambda<1/2$ of each block.
The clique now supplies handles for these $u$ blocks. As in the
proof of Corollary~\ref{dm:comb}, no square meets four of them.
Lemma~\ref{dm:trans} gives length at least $u^{1/100}\ge r^{1/1000}$.

Suppose there is no such clique. Let $K_A$ consist of the pairs $ij$ for which $A_i,A_j$
are complete and there is an edge between $B_i,B_j$. For each of these pairs fix one
witnessing edge. Choose one representative $a_\ell$ from each $A_\ell$ nonadjacent to
every chosen endpoint outside $B_\ell$. The fraction forbidden in each block is at most
$r^2\lambda<1$. Each edge indexed by $K_A$ lies in no induced square of the
representative graph. Indeed, for a putative square $a_i,a_j,a_s,a_d,a_i$ and the chosen
edge $b_i b_j$ of that pair, the cycle $a_i,b_i,b_j,a_j,a_s,a_d,a_i$ has sole chord $a_i
a_j$. The missing chords are the two diagonals of the square and the six off-diagonal
pairs to the chosen endpoints. By Lemma~\ref{dm:sqedge}, $K_A$ has average degree at
most $2r^{3/5}$. The same argument bounds $K_B$ with $A$ and $B$ interchanged. The union
has a stable set of size at least $r/(1+4r^{3/5})\ge r^{3/10}$. On these indices
every pair is complete in one sequence and anticomplete in the other.
\end{proof}

\begin{theorem}\label{dm:paired}
Let $t$ be sufficiently large, let $0<\eps\le t^{-16}$, and suppose (i)--(iii) hold with
$\lambda\le\eps^4$. Fix $0<z\le\eps$. At least one of the following holds.
\begin{enumerate}
\item One sequence contains a subblockade of length at least $t^{1/10000}$, relative width
at least $z^6$ and error at most $z$.
\item There are $r=\lceil t^{1/10}\rceil$ indices and subsets retaining at least half of
each of their $2r$ blocks such that for each pair of indices there
is a choice of sequence in which every vertex of either retained
block has at most an $\eps$ fraction of neighbors in the other.
\end{enumerate}
\end{theorem}
\begin{proof}
For $x\in A_i$ let $S_A(x)$ consist of indices $j\ne i$ where $x$ has at least an
$\eps^2$ fraction of neighbors in $A_j$. Define $S_B(y)$ analogously for $y\in B_i$.

Suppose first that some $x\in A_i,y\in B_i$ have at least $r$ common indices in these
lists. Retain $r$ such indices, with blocks
\[
               A_j'=A_j\cap (N(x)\setminus N(y)),\qquad
               B_j'=B_j\cap (N(y)\setminus N(x)).
\]
The retained fraction is at least $\eps^2-\lambda\ge\eps^2/2$, so the new value in (ii)
is at most $2\lambda/\eps^2\le2\eps^2\le r^{-4}$. If for two retained indices $j,\ell$
there are nonedges $a_j a_\ell,b_j b_\ell$ with $a_h\in A_h'$,
$b_h\in B_h'$ for $h=j,\ell$, the cycle
\[
                        x,a_j,b_j,y,b_\ell,a_\ell,x
\]
has sole chord $xy$. The other eight possible chords are absent. Four are excluded by
the definitions of $A_j',B_j',A_\ell',B_\ell'$, two are the chosen nonedges, and $a_j
b_\ell,a_\ell b_j$ are excluded by (iii) and the first nonedge. Thus
Lemma~\ref{dm:cover} applies at accuracy $z$. It gives the first outcome since
$(\eps^2/2)(z^3/2)\ge z^6$.

We may assume $|S_A(x)\cap S_B(y)|<t^{1/10}$ for all $i,x,y$. Let $p_{ij}$ be the
fraction of $x\in A_i$ with $j\in S_A(x)$, and $q_{ij}$ the analogous fraction for
$B_i$. Taking $x,y$ uniformly and independently gives
\[
                         \sum_{j\ne i}p_{ij}q_{ij}<t^{1/10}.
\]
Consequently for each $i$ fewer than $t^{1/2}$ indices $j$ have both fractions above
$t^{-1/5}$. By Tur\'an's bound the graph joining indices exceptional in either order has
a stable set of order at least $t/(1+2t^{1/2})\ge r$. Retain $r$ such indices.

For each retained pair use the order $i<j$ and select a sequence with
corresponding fraction $p_{ij}$ or $q_{ij}$ at most $t^{-1/5}$.
In that sequence discard the vertices in block $i$ having at least an $\eps^2$
fraction of neighbors in block $j$. Of block $j$ discard the vertices with more than an
$\eps/2$ fraction of the original order of block $i$ as neighbors among the vertices
kept for this pair. The first cost is at most $t^{-1/5}$ and the second at most $2\eps$
by edge counting. Compute all deletions relative to the original blocks, then take their
union. Each block loses at most $r(t^{-1/5}+2\eps)<1/2$ of its vertices. The desired
degree bounds follow by dividing by the retained fractions.
\end{proof}

\subsection{Finding one sequence with small error}

In the second outcome of Theorem~\ref{dm:paired}, the sequence
providing the sparse pair may depend on the two indices. We will
study one sequence in which the pairs known to be sparse form an
index graph of small independence number. First we arrange that
the blocks remain connected in the complement after small deletions.

\begin{lemma}\label{dm:robust}
Let $r$ be sufficiently large, $0<\theta\le r^{-1}$, and let $W$ be a nonempty vertex
set. Either $W$ has a subset of order at least $|W|/8$ with maximum degree in the
complement at most $\theta^{70}$ times its order, or there is $T\subseteq W$ of order at
least $\theta^{101}|W|$ which remains connected in the complement after any deletion of
at most $\theta^{500}|W|$ of its vertices.
\end{lemma}
\begin{proof}
Put $s=|W|$. In the complement repeatedly remove a vertex of current degree less than
$\theta^{100}s$ while possible. If at least $s/4$ are removed, their induced average
degree is at most $2\theta^{100}s$ by charging edges to the earlier endpoint. At least
half have induced degree at most $4\theta^{100}s$, giving the first outcome. Otherwise
the remaining graph has minimum degree at least $\theta^{100}s$.

Starting with this last set as one part, whenever a part can be disconnected by deletion
of at most $\theta^{500}s$ vertices, remove them and split it into two nonempty sets
without a complement edge between them. For the first $\lceil 3\theta^{-100}\rceil$
steps the total loss is below $\theta^{100}s/2$. Every part throughout these steps
therefore has minimum degree in the complement greater than $\theta^{100}s/2$, since
vertices in different parts have no complement edges. There cannot be more than
$2\theta^{-100}$ parts. Thus the process stops earlier and any final part works.
\end{proof}

\begin{lemma}\label{dm:order}
Let $r$ be sufficiently large, $0<\theta\le r^{-1}$, and let $(V_i:i\le r)$ be a
blockade in a domino-free graph. Suppose that outside their union there are distinct
handles $b_i$ complete to $V_i$ and anticomplete to all $V_j$ for $j\ne i$. Let $F$ be a
graph on the indices such that
\begin{enumerate}[label=(\roman*)]
\item $\alpha(F)<r^{1/10000}$,
\item if $ij\in E(F)$, every vertex of either of $V_i,V_j$ has at most a $\theta^{2000}$
fraction of neighbors in the other.
\end{enumerate}
One of the following holds.
\begin{enumerate}
\item A clique of size at least $\lceil r^{3/1000}\rceil$ has its
vertices in distinct blocks of the blockade.
\item In some $V_i$ a subset of relative order at least $\theta^{201}$ has maximum
degree in the complement at most $\theta^{70}$ times its order.
\item A subblockade of length at least $r^{1/100000}$ has relative width at least
$\theta^{305}$ and error at most $\theta^{180}$.
\end{enumerate}
\end{lemma}

\begin{proof}
Set $m=\lceil r^{3/1000}\rceil$. Give $V_i$ mass one, distributed uniformly over its
vertices, writing $\mu$ for the resulting measure. Thus for
$S\subseteq U\subseteq V_i$ with $U$ nonempty, the mass of $S$ is
$|S|/|V_i|$ and its fraction in $U$ is $\mu(S)/\mu(U)$.
The neighborhoods below are in the graph itself. Assume the first two outcomes fail.

\topic{Ordering by adjacency tests}
We first find $m$ sets $L_1,\ldots,L_m$ in the union of the blocks, each with at least
$r^{1/2}$ indices $i$ for which $\mu(L_j\cap V_i)\ge \theta^{200}$. There will be a set
$P$ of at most $m$ test vertices, also in the union of the blocks, such that whenever
$j<k$ a vertex in $P$ is complete to $L_j$ and has no neighbors in $L_k$. When choosing
individual blocks from the sets below, we will avoid all indices meeting $P$.

Start with the whole union as one part. As long as there are fewer than $m$ parts,
choose a largest part $U$, of mass $M\ge r/m\ge r^{99/100}$. If some $y\in U$ has both
neighbor and nonneighbor mass at least $r^{-1/100}M$ in $U$ (counting $y$ itself as a
nonneighbor), split $U$ in place into its neighbors and then its nonneighbors, adding
$y$ to $P$. If this produces $m$ parts, any two are separated in the asserted order by
the first test parting them. Each has mass at least $r^{98/100}$ and so has the
requisite number of indices.

If a split is unavailable, let $H$ be the vertices in $U$ with nonneighbor mass less
than $r^{-1/100}M$. If $\mu(H)\ge M/2$, we can greedily choose $m$ pairwise adjacent
vertices from distinct blocks in $H$. Each choice rules out at most $1+r^{-1/100}M$ mass
and $m(1+r^{-1/100}M)<M/2$. This contradicts the first assumption. We may thus work in
$U\setminus H$, of mass greater than $M/2$, where every vertex has neighbor mass less
than $r^{-1/100}M$ in $U$.

In this last case ignore the previous parts and tests. Starting with $U\setminus H$,
whenever a remaining $y$ has neighbor mass at least $\theta^{200}$ in each of at least
$r^{1/2}$ remaining blocks other than its own, save the set of its remaining neighbors
outside its own block as the next $L_j$. Take $y$ as a test, and discard its whole block
and its neighbors. If $m$ steps succeed the order and size requirements hold. Otherwise
the residual set still has mass at least $M/3$, by the same loss bound. At least
$r^{9/10}$ residual blocks have mass at least $r^{-1/10}$. Choose $m$ such indices
uniformly without replacement. Conditional on a vertex's index being chosen, the chance
that it has neighbor mass at least $\theta^{200}$ in another chosen block is at most
\[
                     mr^{1/2}/(r^{9/10}-1).
\]
The expected sum of the exceptional fractions of the chosen residual blocks is at most
$m^2r^{1/2}/(r^{9/10}-1)<1/2$. Discard all these vertices for a choice attaining this
bound. The sets left have mass at least $r^{-1/10}/2$ apiece and pair densities at most
$2\theta^{200}r^{1/10}\le \theta^{180}$, giving the third outcome. This completes the
construction of the ordered sets whenever we still need them.

\topic{The local observation}
For each $L_j$ and each eligible index $i$ with $\mu(L_j\cap V_i)\ge \theta^{200}$
outside the indices meeting $P$, apply Lemma~\ref{dm:robust} to $L_j\cap V_i$. The first
case would give our second outcome, since $\theta^{200}/8\ge \theta^{201}$. Write
$T_{ji}$ for the set from the second case. It has mass at least $\theta^{301}$ and
remains connected in the complement after deletions of mass at most $\theta^{700}$.

We record a property of any list of such sets $T_i\subseteq V_i$ with distinct indices.
Let $p,y$ be distinct nonadjacent vertices in the union of the original blocks,
excluding their indices from the list. Consider the indices $i$ for which
\begin{enumerate}[label=(\alph*)]
\item the nonneighbors of $y$ have mass at most $\theta^{1000}$ in $T_i$,
\item each of $N(p)\cap T_i$ and $T_i\setminus N(p)$ has mass at least $\theta^{900}$.
\end{enumerate}
There are fewer than $r^{1/10000}$ such indices. Indeed, otherwise there are two of
them, $i,\ell$, joined in $F$. Choose $z\in T_\ell$ adjacent to both $p,y$, possible by
(a)--(b). From $T_i$ remove the nonneighbors of $y$ and the neighbors of $z$, of total
mass at most $\theta^{1000}+\theta^{2000}<\theta^{900}$. The set left is connected in
the complement and contains both neighbors and nonneighbors of $p$. Hence it contains
nonadjacent $x,x'$ respectively adjacent and nonadjacent to $p$. Then
\[
                           x,p,z,y,x',b_i,x
\]
has sole chord $xy$. The absent chords are $xz,xx',py,px',pb_i,zx',zb_i,yb_i$. The
first, second, fourth and sixth follow from the choices, the third was assumed, and the
last incidences to $b_i$ follow from the distinct indices. This is impossible.

\topic{The adjacency of later vertices to earlier sets}
For each $j$ independently choose a uniform index $i_j$ from its
list of at least $r^{1/2}-m$ eligible indices. For $j<k$, call
$p\in T_{k i_k}$ exceptional for this pair if $i_j=i_k$ or if
$p$ satisfies (b) on $T_{j i_j}$. We will discard such vertices
so that all remaining ones are nearly uniform on earlier sets.

Fix $j<k$, condition on $i_k$ and take any $p\in T_{k i_k}$.
A test $y\in P$ is complete to $L_j$ and has no neighbors in $L_k$.
Its index was excluded from both lists, so $p,y$ are distinct
and nonadjacent. Condition (a) holds for every eligible set in
$L_j$. Thus, apart from the index $i_k$, fewer than $r^{1/10000}$
indices in the list for $j$ can make $p$ exceptional, by the local
observation. Averaging over $p$ and then $i_k$ gives an expected
exceptional fraction at most $(1+r^{1/10000})/(r^{1/2}-m)$.
Summing over all $j<k$ gives a bound of
\[
                  \frac{m^2(1+r^{1/10000})}{r^{1/2}-m}<1/2 .
\]
Choose indices meeting this bound. They are distinct, as a coincidence would
contribute one. Abbreviate $T_j=T_{j i_j}$. Viewing vertices as rows of the adjacency
matrix, remove from $T_k$ all rows exceptional for any earlier $j$ and write $W_k$ for
the remaining set, of mass at least $\mu(T_k)/2$. For every $v\in W_k$ and $j<k$ there
is a bit $f_j(v)$ (one for adjacency and zero for nonadjacency) giving its adjacency to
all but a set of mass less than $\theta^{900}$ in $T_j$. We keep the
original measure $\mu$ through all further deletions. In particular
the last error bound gives a fraction less than $\theta^{900}/\mu(T_j)$ in $T_j$.

\topic{A second use of the local observation}
For $i<j$ put an arc $i\to j$ if each value of $f_i$ occurs on at least a $\theta^{200}$
fraction of $W_j$. Fix $i<k$ and $y\in W_k$ with $f_i(y)=0$. We claim
\begin{equation}\label{dm:cnt}
          \bigl|\{j:i<j<k,\ i\to j,\ f_j(y)=1\}\bigr|<r^{1/10000}.
\end{equation}
To see this, choose $p$ uniformly in $T_i$. The probability of $py$ being an edge is at
most $\theta^{900}/\mu(T_i)\le \theta^{599}$. For each indicated $j$, the expected
fraction of $v\in W_j$ with $pv$ disagreeing with $f_i(v)$ is at most $\theta^{599}$ by
the same bound. By Markov's inequality and the union bound, the probability
that $py$ is an edge or some disagreement fraction is at least
$\theta^{200}/2$ is at most
\[
       \theta^{599}+m\frac{\theta^{599}}{\theta^{200}/2}
             =\theta^{599}+2m\theta^{399}<1 .
\]
Choose $p$ avoiding all these events. For each indicated $j$ the arc
$i\to j$ ensures that $p$ has both neighbor and nonneighbor mass at least
\[
                        (\theta^{200}/2)\mu(W_j)\ge \theta^{501}/4
\]
in $T_j$. Also the nonneighbors of $y$ have mass less than $\theta^{900}$ in $T_j$. For
this application of the local observation we may replace the bound $\theta^{1000}$ in
(a) by $\theta^{900}$ and $\theta^{900}$ in (b) by $\theta^{800}$. The proof is
identical because $\theta^{900}+\theta^{2000}<\theta^{800}<\theta^{700}$. This proves
\eqref{dm:cnt}.

\topic{A path or a stable set}
Take $\ell=\lceil r^{1/2000}\rceil$ positions uniformly without replacement from the $m$
ordered positions. For each selected triple $i<j<k$ with $i\to j$, charge the fraction
of $y\in W_k$ with $f_i(y)=0,f_j(y)=1$. Conditional on $i,k$ being selected, each
intervening position has probability $(\ell-2)/(m-2)$ of being selected. By
\eqref{dm:cnt}, averaging over rows and then over selected endpoints, the expected total
charge is at most
\[
                   \binom{\ell}{2}\frac{(\ell-2)r^{1/10000}}{m-2}.
\]
This estimate is $O(r^{-14/10000})=o(1)$. Fix a choice with total charge below $1/2$.
From each selected $W_k$ discard all rows charged in any triple. Denote the resulting
sets by $D_k$. They have at least half the order of $W_k$, and every surviving row has
$f_i(y)\ge f_j(y)$ whenever $i\to j$ and $i<j<k$ are selected.

Consider the arcs induced on these positions. Either there is a directed path of at
least $\sqrt\ell$ vertices or there are at least $\sqrt\ell$ vertices without arcs
between them. Indeed, the number of vertices in a longest directed path ending at a
given position strictly increases along every arc, so its level sets are independent.

In the independent case retain the corresponding $D_k$. For each $i<j$ there, a bit
occurs on all but at most a $2\theta^{200}$ fraction of $D_j$. Its rows having this bit
each disagree on mass at most $\theta^{900}$ of $D_i$, which has mass at least
$\theta^{301}/4$. The resulting pair error is at most $2\theta^{200}+4\theta^{599}\le
\theta^{180}$.

In the path case, the bits of any row of $D_k$ along the earlier positions of the path
are nonincreasing by the consecutive arcs. There are at most $\ell+1$
possible strings of bits. In each $D_k$ on the path retain the rows
with a most frequent string. The retained sets have mass at
least $\theta^{301}/(4(\ell+1))\ge \theta^{305}$. On every pair the later rows have a
common bit into the earlier set, with error fraction at most
$\theta^{900}/\theta^{305}\le \theta^{180}$. Since $\sqrt\ell\ge r^{1/100000}$, both
cases give the third outcome.
\end{proof}

\subsection{Arbitrary precision in one sequence}
We apply the previous lemma after finding, for each pair of
indices, a sequence in which the two blocks are anticomplete.
This is why the desired final error $z$ in the next theorem may be
much smaller than the original bound $\lambda$.

\begin{theorem}\label{dm:finishpaired}
Let $t$ be sufficiently large and assume (i)--(iv) of Section~\ref{dm:sec:paired} with
$\lambda\le t^{-2000}$. Fix any $0<z\le t^{-500}$. Then one of the following holds.
\begin{enumerate}
\item In one sequence there is a subblockade of length at least $t^{1/10^7}$, relative
width at least $z^{310}$ and error at most $z$.
\item In one block there is a subset of relative order at least $z^{310}$ whose maximum
degree in the complement is at most $z$ times its order.
\end{enumerate}
\end{theorem}
\begin{proof}
Apply Theorem~\ref{dm:paired} with $\eps=t^{-500}$ and the specified $z$. Its first
outcome suffices. In the other outcome put $s=\lceil t^{1/10}\rceil$. The retained
blocks have at least half their initial orders. Conditions (i), (iii), (iv) persist, and
the parameter in (ii) is at most $2\lambda$.

Suppose one sequence contains a clique of size $u\ge s^{1/10}$ with
vertices in distinct blocks. In the other sequence keep the same
indices and discard the off-diagonal neighbors of these vertices,
making them handles. Each block loses at most a $t\lambda$ fraction
of its original order in this step and retains at least a third.
By the square argument in Corollary~\ref{dm:comb}, no square meets
four of these blocks. Apply
Lemma~\ref{dm:trans} with accuracy $z$, giving length at least $u^{1/100}$ and relative
width $z^3/3$.

Suppose therefore that neither sequence admits such a clique.
For each pair of indices $i,j$, consider a sequence in which each
vertex of either block has at most an $\eps$ fraction of neighbors
in the other. If there is an edge between these two blocks, each
endpoint is mixed on the block containing the other endpoint.
By (iv) in both orders, in the other sequence every vertex of
either block is uniform on the opposite block. The two blocks
therefore form a complete or anticomplete pair there. It follows
that if there are edges between blocks $i,j$ in both sequences,
$ij$ belongs to $K_A\cup K_B$ from the proof
of Lemma~\ref{dm:cover}. That proof bounds the average degree of this union by
$4s^{3/5}$, since it uses just the clique bound and $2\lambda\le s^{-4}$ for this
estimate. Retain
\[
                        r=\lceil s^{3/10}\rceil
\]
indices avoiding the union. This is possible by $s/(1+4s^{3/5})\ge r$.
For each retained pair of indices, $A_i,A_j$ or $B_i,B_j$ are now
anticomplete, where we use the original labels for the retained blocks.

Let $F$ be the graph on these indices joining $i,j$ when $A_i,A_j$
are anticomplete. If $\alpha(F)\ge r^{1/10000}$, the $B_i$ on
a stable set of this size are pairwise anticomplete and
suffice. Otherwise choose $b_i\in B_i$ for each index and delete
its neighbors in all $A_j$ with $j\ne i$. This makes the $b_i$
handles for the remaining sets $V_i\subseteq A_i$, each of which
retains at least a third of its original order. On the edges of $F$
they remain anticomplete, so Lemma~\ref{dm:order} applies
with $\theta=z$, however small $z$ is. Its second and third outcomes suffice since $r\ge
t^{3/100}$, $r^{1/100000}\ge t^{1/10^7}$, and $z^{305}/3\ge z^{310}$.

In the first outcome take $u=\lceil r^{3/1000}\rceil$ vertices
of the clique in distinct $V_i$ and repeat the clique argument
above on these vertices. The resulting subsets of the $B_i$ have relative
width at least $z^3/3$ and the length is at least $u^{1/100}\ge t^{9/10^7}$. This
completes the proof.
\end{proof}

\section{Distinguishing pairs and low density in the domino-free graph}\label{dm:sec:rect}

We now construct the paired blocks. Theorem~\ref{dm:cut} at the end
of this section treats low density in $G$ for both possible
adjacencies within the distinguishing pair.

\subsection{A nonadjacent distinguishing pair and complete rectangles}

Let $(u,v)$ distinguish $A,B$ in $G$ and suppose $uv$ is absent.
Write $M=|A|$ and $N=|B|$. A set is co-connected if it induces
a connected graph in the complement. A rectangle is a Cartesian product of
two nonempty sets, one on each side. It is complete when all its pairs are edges.

\begin{lemma}\label{dm:rect}
The edges between $A,B$ partition into complete rectangles $C\times D$. Each side of
each rectangle is co-connected. For any fixed $a\in A$, the sides $D$ of rectangles
containing $a$ on their first side are the co-components of $N(a)\cap B$. The symmetric
assertion holds for $b\in B$.
\end{lemma}

\begin{proof}
For independent pairs $a,a'\in A$ and $b,b'\in B$, exactly three of the four cross pairs
cannot be edges. Indeed, if only $a'b'$ is missing, then
\[
 u,a',b,v,b',a,u
\]
has chord $ab$. The other possible chords $ub,uv,ub',a'v,a'b',a'a,bb',va$ are absent.

For an edge $ab$, take $C$ to be the co-component of $a$ in $A\cap N(b)$ and $D$ that of
$b$ in $B\cap N(a)$. If $a'$ is a nonneighbor of $a$ in $C$, follow a complement path in
$D$ starting at $b$. At the first step from a neighbor to a nonneighbor of $a'$ we
contradict the three-edge exclusion. Thus $a'$ is complete to $D$. This shows inclusion
of $D$ in the co-component of $b$ in $B\cap N(a')$. Interchanging $a$ and $a'$ gives the
reverse inclusion. Iterating along complement paths in $C$ and then doing the same in
$D$ shows every pair in $C\times D$ is an edge with the very same two assigned sets.
This gives the partition.
\end{proof}

\begin{lemma}\label{dm:extract}
Fix $L\ge 10$ and $0<x<1/4$. Let $0<q_0$ be sufficiently small and assume $e(A,B)\le
q_0MN$. Then one of the following holds.
\begin{enumerate}
\item Deleting at most a $2q_0^{1/4}$ fraction of each side leaves at most $xMN/4$ cross
edges.
\item For some $x/4\le q\le q_0$, in one of the two sides there is a subset of relative
size at least $q^3$ whose complement graph has maximum degree at most $q^L$ times its
order.
\item For some $x/4\le q\le q_0$ and $k=\lceil q^{-1/32}\rceil$, there are pairwise
disjoint sets $A_i\subset A,B_i\subset B$ for $1\le i\le k$, each of relative size at
least $q^{L+5}$ on its side. The following hold.
\begin{enumerate}[label=(\alph*)]
\item $A_i$ is complete to $B_i$. On $A_i,B_j$ for $i\ne j$ each vertex is adjacent to
at most a $q^{1/20}$ fraction of the opposite set. For $i\ne j$, an edge $ab$ with $a\in
A_i,b\in B_j$ implies $a$ is complete to $A_j$ and $b$ is complete to $B_i$.
\item For each ordered pair $(i,j)$ of distinct indices, either no vertex of $A_j$ is
mixed on $A_i$, or no vertex of $B_j$ is mixed on $B_i$.
\end{enumerate}
\end{enumerate}
\end{lemma}

\begin{proof}
Run rounds with $q$ equal to the number of edges remaining divided by the original $MN$.
Stop if $q\le x/4$. Discard vertices of cross degree greater than $q^{1/2}$ times the
original opposite size, costing at most a $q^{1/2}$ fraction on each side. While at
least $q^2 MN$ edges remain select one rectangle from the preceding lemma on the
remaining vertices, both sides of relative size at least $q^{L+4}$ compared to the
original sets. If no such rectangle exists, by exchanging the sides if necessary,
rectangles with small second side account for at least $q^2MN/2$ edges. Some vertex $a$
belongs to rectangles of this kind with total opposite size at least $q^2 N/2$. Their
second sides are pairwise complete, so their union gives the second outcome, since
$2q^{L+2}\le q^L$.

When a rectangle $C_i\times D_i$ is selected, remove from eligibility all vertices
adjacent to more than a $q^{1/8}$ fraction of the opposite selected set, including both
selected sides themselves. By double counting, the fraction removed on each side is at
most $q^{3/8}$. Stop successfully on obtaining $k$ rectangles in a round. For this step
apply Lemma~\ref{dm:rect} afresh on the eligible sets at each selection, so the
co-connectivity refers to the selected sides before any subsequent deletions. If the
edge count falls below $q^2MN$ first, restart on the remaining eligible vertices. The
round parameters satisfy $q_r\le q_0^{2^r}$ for $r\ge0$. Thus if no round succeeds, the
finite descent to the stopping threshold costs at most
\[
 \sum_{r\ge0} (q_r^{1/2}+2q_r^{11/32})
 \le 3 q_0^{11/32}/(1-q_0^{11/32})\le 2q_0^{1/4}
\]
on each side.

In a successful round, for $j>i$ all vertices of $C_j$ are adjacent to at most a
$q^{1/8}$ fraction of $D_i$, and similarly for $D_j,C_i$. From each earlier set remove
vertices adjacent to more than a $q^{1/16}$ fraction of any later opposite set. This
loses at most $kq^{1/16}<1/2$ of each set. Call the surviving sets $A_i,B_i$. The degree
bound in (a) follows from $2q^{1/16}\le q^{1/20}$. Every surviving vertex has a
nonneighbor in each original off-diagonal opposite set, by the selection rule in one
order and the new deletions in the other. If $a\in A_i$ has a neighbor in $D_j$, it is
mixed there and therefore has a neighbor and a nonneighbor which are nonadjacent to each
other, by co-connectivity of $D_j$. Any nonneighbor $c$ of $a$ in $C_j$ would contradict
the three-edge exclusion applied to $a,c$ and this pair in $D_j$. Hence $a$ is complete
to all of $C_j$. This proves (a), including the symmetric conclusion.

If (b) fails, choose $a'\in A_j,b'\in B_j$ mixed on $A_i,B_i$ respectively. The
strengthened (a) just proved implies that $a'$ is anticomplete to $D_i$ and $b'$ is
anticomplete to $C_i$. In $C_i$ choose nonadjacent $a,s$ respectively adjacent and
nonadjacent to $a'$, and in $D_i$ choose nonadjacent $b,t$ respectively adjacent and
nonadjacent to $b'$. Then
\[
 a,a',b',b,s,t,a
\]
has chord $ab$ and no other chord, since $ab',as,a'b,a's,a't,b's,b't,bt$ are absent.

\end{proof}

\subsection{Thinning a bipartite graph}\label{dm:sec:g}
We need a variant of the thinning argument in
\cite[Lemma~7.4]{net}. We truncate high degrees on both sides and
stop while a large collection of rows remains available. The counts continue to use the original sizes
of both sets after vertices have been discarded.

\begin{lemma}\label{dm:thin}
In any graph let disjoint nonempty sets $A,B$ have orders $M,N$
and density at most $p$ between them. For
sufficiently small $p>0$ and $0<x<1/4$ we can delete at most a $2p^{1/8}$ fraction of
each side so that either at most $xMN/4$ edges remain between the sides, or the
following holds. For some $x/4\le q\le p$ there is a set $R$ of at least $q^{1/8}M$
remaining rows in $A$, with neighborhoods $W_r$ in the remaining columns of $B$, such
that
\[
 q^2 N\le |W_r|\le q^{1/2}N,\qquad
 |\{r\in R:b\in W_r\}|\le q^{1/2} M \quad (b\in B).
\]
\end{lemma}
\begin{proof}
At the start of a round let $q$ be the current number of crossing edges divided by the
original $MN$. Stop for $q\le x/4$. Otherwise delete columns with current degree greater
than $q^{1/2}M$ and rows with degree greater than $q^{1/2}N$, costing at most $q^{1/2}$
of each original side. If at least $q^{1/8}M$ remaining rows have degree at least
$q^2N$, they give $R$. Otherwise delete all rows of degree at least $q^2N$
and repeat. Every surviving row now has degree less than $q^2N$,
so the next normalized count is at most $q^2$. Thus the process terminates.
The total fraction deleted
on either side is bounded by
\[
                \sum_{j\ge0}(p^{2^j/8}+p^{2^j/2})\le2p^{1/8}.
\]
\end{proof}
\subsection{A pair of small density in the domino-free graph}

\begin{theorem}\label{dm:cut}
Suppose $(u,v)$ distinguishes $A,B$ in $G$ and the density
between $A$ and $B$ in $G$ is at most $p$. For $p>0$
sufficiently small, $0<x<1/4$ and $L=10^6$, one of the following holds.
\begin{enumerate}
\item Deleting at most a $3p^{1/8}$ fraction of each side leaves at most $x|A||B|/4$
edges.
\item For some $x/4\le q\le p$ one side contains a blockade of length at least
$q^{-1/10^{13}}$, relative width at least $q^{312L}$ and error at most $q^L$.
\item For some $x/4\le q\le p$ one side contains a $q^L$-sparse set in $J$ of relative
order at least $q^{312L}$.
\end{enumerate}
Relative width here and below is measured against the original order of the side used.
\end{theorem}
\begin{proof}
If $uv$ is absent, apply Lemma~\ref{dm:extract} at $q_0=p$. Its first two outcomes
suffice. In its last outcome we have the four conditions of Section~\ref{dm:sec:paired}
with $\lambda=q^{1/20}$. Keep $t=\lfloor q^{-1/50000}\rfloor$ indices. Since $\lambda\le
t^{-2000}$ and $z=q^L\le t^{-500}$, Theorem~\ref{dm:finishpaired} applies. We have $t\ge
q^{-1/100000}$, hence the output length when applicable is at least $q^{-1/10^{13}}$.
Its relative width or size is at least $q^{L+5}z^{310}\ge q^{312L}$.

Suppose $uv$ is present. Apply Lemma~\ref{dm:thin} and assume we get its row set. Write
$M=|A|$, $N=|B|$ and $s=|R|$. Since at least one column has a neighbor, $M\ge q^{-1/2}$,
so $s\ge q^{-3/8}$. Choose $t=\lfloor q^{-1/8}\rfloor$ rows independently and uniformly
from $R$. Repetitions have probability at most $t^2/(2s)$.
Conditional on the row in one position, the expected fraction of its
neighbors shared with the rows in other positions is at most
$tq^{1/2}M/s\le tq^{3/8}$. Markov's inequality and a union bound
over the $t$ positions show that with probability at least
\[
      1-\frac{t^2}{2s}-2t^2q^{3/8}\ \ge\ 1-\frac52 q^{1/8}
\]
the rows are distinct and every row retains at least half its
neighbors as private columns. These private sets are
disjoint and have order at least $q^2N/2$.

If the row clique number is at least $t^{1/10}$, apply Corollary~\ref{dm:comb} at
accuracy $z=q^L\le t^{-16}$, giving a width factor at least $z^3$. Otherwise retain
$t^{3/10}$ indices for which adjacent rows have anticomplete private sets. Writing $a_i$
for the sampled rows, we claim that the private sets of nonadjacent
rows are complete to one another. Indeed, for nonadjacent rows
$a_i,a_j$ and nonadjacent $x',y'$ in their respective private sets,
the cycle $u,a_i,x',v,y',a_j,u$ has sole chord $uv$. The pairs
$ux',uy',a_i v,va_j$ are nonedges because $(u,v)$ distinguishes $A,B$,
while $a_i y',x'a_j$ are absent by privacy and $a_i a_j,x'y'$ by choice.
Thus every pair of remaining private sets is
complete or anticomplete in $G$. In both cases the length is at least $t^{1/1000}\ge
q^{-1/10^{13}}$ and the relative width is at least $q^2 z^3/2\ge q^{312L}$, with
$z=q^L$.
\end{proof}

\section{Distinguishing pairs and low density in the complement}\label{dm:sec:j}

Let $(u,v)$ distinguish $A,B$ in $J$. If $uv$ is present, the
restriction on pairs of triangles in $J$ lets us choose the
required blocks greedily. If $uv$ is absent, we must examine the
neighborhoods in $B$ much more closely.

\subsection{An adjacent distinguishing pair}

\begin{lemma}\label{dm:negative}
Suppose $(u,v)$ distinguishes $A,B$ in $J$, $uv$ is an edge of $J$
and the density between $A$ and $B$ in $J$ is at most $p$.
For sufficiently small $p>0$ and $0<x<1/4$, one of the following holds in $J$.
\begin{enumerate}
\item Deleting at most a $2p^{1/8}$ fraction of each side leaves at most $x|A||B|/4$
edges.
\item For some $x/4\le q\le p$, one side contains an anticomplete blockade of length
$\lceil q^{-1/16}\rceil$ and relative width at least $q^{20020}$.
\item For some $x/4\le q\le p$, the first side contains a $q^{20000}$-sparse set of
relative order at least $q^2$.
\end{enumerate}
\end{lemma}
\begin{proof}
Apply Lemma~\ref{dm:thin} and assume its row outcome. Write $M=|A|$, $N=|B|$. By
grouping degrees into intervals of ratio $1.01$ we can shrink the row set to a set $R$
of at least $q^{1/4}M$ rows such that
\[
         d\le |W_r|\le 1.01d\quad(r\in R),\qquad
         q^2N\le d\le q^{1/2}N.
\]
There are only $O(\log(1/q))$ intervals, justifying the size bound.
Each column lies in at most $q^{1/2}M\le q^{1/4}|R|$ of the
neighborhoods $W_r$. Hence, for any nonempty set $W$ of columns
and $\tau>0$, the fraction of $r\in R$ with
$|W_r\cap W|\ge\tau|W|$ is at most $q^{1/4}/\tau$.

\topic{Greedy pairs}
Let $k=\lceil q^{-1/16}\rceil$. Select up to $k$ disjoint pairs of adjacent rows in $R$
such that both $W_r\setminus W_s$ and $W_s\setminus W_r$ have size at
least $d/100$ for each chosen pair $(r,s)$. After each choice
remove from eligibility the two rows and all rows with more than
$d/(1000k)$ neighbors in either $W_r$ or $W_s$. The total fraction
removed is at most $5000 k^2q^{1/4}<1/2$ for small $p$ by the incidence estimate, which
also accounts for the endpoints.

If $k$ pairs are chosen, each of the $2k$ chosen rows has at least
$d/100-2kd/(1000k)\ge d/200$ private columns, adjacent to it alone
among these rows. We claim that taking the private columns of one
row per pair gives an anticomplete blockade. To see this, let $r,s$
be one pair, $t$ a chosen row from another pair, and $x,y$ private
columns of $r,t$, respectively.
If $xy$ is an edge in $J$, then $u,r,s$ and $v,x,y$ are triangles with exactly $uv,rx$
between them. The distinguishing pair excludes $ux,uy,vr,vs$ and
privacy excludes $ry,sx,sy$. This is impossible. The width
$d/200$ is at least $q^{20020}N$, as required.

\topic{When the selection stops early}
Let $R'$ denote the still eligible rows, so $|R'|\ge |R|/2$. For adjacent $r,s$ in $R'$
one of $W_r\setminus W_s,W_s\setminus W_r$ has size less than $d/100$, and the degree
bounds imply $|W_r\triangle W_s|<3d/100$. Give each row the closed ball of radius $d/20$
in $R'$ for this symmetric difference distance. If at least $|R'|/2$ rows have balls of
size less than $q^{20010}|R'|$, those rows induce a graph of maximum degree less than
$q^{20010}|R'|$ and give the third outcome.

Otherwise at least $|R'|/2$ rows have larger balls. Choose $k$ such centers with
pairwise distances greater than $d/2$. Indeed, all rows within distance
$d/2$ of a center $r$ have at least $|W_r|/2$ neighbors in $W_r$.
By the incidence bound there are at most $2q^{1/4}|R|$ such rows. Since
$2kq^{1/4}<1/4$ the choices exist. The balls are disjoint and anticomplete, since rows
in different balls have distance greater than $d/2-2d/20>3d/100$. Each ball has size at
least $q^{20010}|R'|\ge q^{20020}M$, giving the second outcome.
\end{proof}

\subsection{A nonadjacent distinguishing pair}
Suppose now $uv$ is absent in $J$. Write $W_a=N_J(a)\cap B$ for
$a\in A$. If $a,b\in A$ are adjacent and $x\in W_a\setminus
W_b$, $y\in W_b\setminus W_a$, then $xy$ is absent. Otherwise $u,a,b$ and $v,x,y$ are
two triangles with precisely $ax,by$ across. We isolate the resulting problem, allowing
unused columns so that $N$ can still denote the original order of the column set.

For the rest of this section let $M,N$ be positive integers. The graph $J$ has no
disjoint triangles with precisely two matching edges between them. There are disjoint
sets $A,B$ with $|A|=M$, $|B|\le N$, and a set $R\subseteq A$ with $|R|\ge q^{1/4}M$.
Call the elements of $R$ rows and the elements of $B$ columns, and write $W_a=N_J(a)\cap
B$ for $a\in R$. Each $W_a$ has order at least $q^2 N$, and each column is in at most
$q^{1/4}|R|$ such sets. Whenever $a,b$ in $R$ are adjacent,
$W_a\setminus W_b$ and $W_b\setminus W_a$ are anticomplete.
For a set of columns $P$, the profile of a column $x$ is $P\cap N_J(x)$. Members of $P$
are called probes. Unless specified otherwise, adjacency and neighborhoods in the
following argument refer to $J$. Always take $0<q$ sufficiently small.
\begin{theorem}\label{dm:main}
Under these assumptions at least one of the following holds, where $G=\overline J$,
$C=10^{12}$, and $\gamma=10^{-20}$.
\begin{enumerate}
\item There are at least $q^{-\gamma}$ disjoint nonempty blocks in $A$ of order at least
$q^C M$, or in $B$ of order at least $q^C N$, whose pair densities in $J$ each lie in
$[0,q^{100}]\cup[1-q^{100},1]$.
\item A nonempty subset of $B$ of order at least $q^C N$ has maximum degree in $J$ at
most $q^{100}$ times its order.
\end{enumerate}
\end{theorem}

We prove Theorem~\ref{dm:main} in the rest of this section. Throughout we may assume
that neither of its conclusions has already been obtained. We first show that a set of
substantial mass with small edge density in the natural distribution of column
incidences gives the desired blockade. We then construct large classes of identical
profiles. The exclusion of the small-density case lets us bound the clique number in the
graph of almost complete $G$-pairs between independently sampled classes.

\subsection{Sampling quadruples of columns}
We will assign to each of many rows $r$ a collection of ordered
quadruples in $W_r$. Two such quadruples will certify that their
rows are nonadjacent if each avoids the other row's neighborhood.
By sampling the quadruples we can obtain large anticomplete sets
of rows.

In this subsection and the next, put $k=\lceil q^{-1/32}\rceil$.
\begin{lemma}[Sampling quadruples]\label{dm:markers}
Let $R_0\subseteq R$ have at least $q^{1/10}|R|$ rows and fix
$C>0$. Suppose that to each $r\in R_0$ we assign at least $q^C N^4$
distinct ordered quadruples from $W_r$, allowing repeated entries
within a quadruple. Assume that for any $r,s\in R_0$, a quadruple assigned to $r$ avoiding
$W_s$ together with one assigned to $s$ avoiding $W_r$ implies that $r,s$ are
nonadjacent. Then $J[A]$ has $k$ pairwise anticomplete sets of order at least $q^{C+3}M$
each.
\end{lemma}
\begin{proof}
Take $k$ independent draws. Each chooses a row uniformly in $R_0$, followed by an
assigned quadruple uniformly from its list. Write $L_i$ for the quadruple of draw $i$.
The chance that the probability of an observed $L_i$ is less than $q/N^4$ is at most
$q$, by summing over all quadruples. For any other quadruple, conditional on observing
it the probability of any particular row is at most
\[
            (|R_0|q^C N^4)^{-1}/(q/N^4)=q^{-C-1}/|R_0|.
\]
Write $r_i$ for the sampled row at position $i$. For each ordered
pair $i\ne j$ the unconditional probability that $W_{r_i}$ meets
$L_j$ is at most $4q^{1/4-1/10}$ by independence and the incidence
bound. Thus the expected sum of the conditional probabilities of these events,
conditioning on all observed quadruples, is at most $4k^2q^{3/20}$. Since
$kq+8k^2q^{3/20}<1$, some choice avoids all low-probability quadruples and has this sum
below $1/2$.

For each $i$ take the rows $r$ assigned $L_i$ for which $W_r$
avoids every $L_j$ with $j\ne i$.
Their conditional probability is at least $1/2$. Conditioning on the other quadruples
does not alter the conditional row law given $L_i$. Thus there are at least
$q^{C+1}|R_0|/2\ge q^{C+3}M$ such rows. The sets are disjoint by the avoidance condition
and pairwise anticomplete by hypothesis.
\end{proof}

For a pair of nonadjacent distinct probes $y,p\in B$ write
\[
       X=N(p)\cap N(y),\qquad Y=N(y)\setminus N(p),\qquad
       Z=N(p)\setminus N(y).
\]
Call $r$ exceptional for this pair at level $\eta$ if both $e_J(X\cap W_r,Y\cap W_r)$
and $e_J(X\cap W_r,Z\cap W_r)$ are at least $\eta N^2$.
\begin{proposition}\label{dm:recip}
Let $D>0$ be fixed. Either there are $k$ pairwise anticomplete sets in $A$ of order at
least $q^{2D+3}M$, or for every such $p,y$ fewer than $q^{1/10}|R|$ rows are exceptional
at level $q^D$.
\end{proposition}
\begin{proof}
For any exceptional row assign all quadruples made of one ordered edge of each indicated
type, at least $q^{2D}N^4$ quadruples. If adjacent $r,s$ had mutually avoiding
quadruples, take an edge $ab$ of the first type from $r$, and $cd$ of the second type
from $s$, with $a,c\in X$, $b\in Y$, $d\in Z$. The first edge lies in
$W_r\setminus W_s$ and the second in $W_s\setminus W_r$,
so the four pairs between $\{a,b\}$ and $\{c,d\}$ are absent. The triangles $y,a,b$ and
$p,c,d$ are disjoint and have exactly $yc,pa$ between them, impossible.
Lemma~\ref{dm:markers} proves the result.
\end{proof}

\subsection{A uniformity lemma for an arbitrary distribution}

The following argument allows the distribution of probes to have arbitrary support. We
use $h$ and $\gamma$ locally for small powers of $q$. All probabilities on probes are
taken with respect to the given distribution, and need not be uniform.

\begin{theorem}\label{dm:weighted}
Suppose neither of the following two outcomes holds.
\begin{enumerate}
\item There are $k=\lceil q^{-1/32}\rceil$ pairwise anticomplete sets of order at least
$q^{4803}M$ in $A$.
\item There are $k$ disjoint sets of order at least $q^{600}N$ in $B$ with all pair
densities at most $q^{100}$.
\end{enumerate}
Let $\nu$ be any probability distribution on $B$. Except for at most $q^{1/25}|R|$ rows
$r$, the following conclusion holds for every $U_0\subseteq W_r$ of order at least
$q^3N$. There exists $C'\subseteq U_0$ of order at least $q^{300}N$ with one of these
properties.
\begin{enumerate}[label=(\alph*)]
\item Except on a set of $\nu$-mass at most $3q^{1/100}$, each probe has neighbor
fraction at most $q^{100}$ in $C'$.
\item Some $y$ in the support of $\nu$ is complete to $C'$. Except on a set of
$\nu$-mass at most $3q^{1/100}$, every probe nonadjacent to $y$ has neighbor fraction at
most $q^{100}$ or at least $1-q^{100}$ in $C'$.
\end{enumerate}
\end{theorem}
\begin{proof}
Use Proposition~\ref{dm:recip} at level $q^{2400}$. For a row $r$ let $E_r$ be the set
of ordered pairs of distinct nonadjacent probes for which that row is exceptional.
Averaging over the two independent probes and over rows gives
\[
              |R|^{-1}\sum_{r\in R}(\nu\times\nu)(E_r)\le q^{1/10}.
\]
Thus outside a set of at most $q^{1/25}|R|$ rows, $(\nu\times\nu)(E_r)\le q^{3/50}$. Fix
such a row and a set $U_0$ as in the statement. Use the constants
\[
        \tau=q^{300},\quad \delta=q^{600},\quad h=q^{1600},\quad
        \gamma=q^{110},\quad \eta=q^{100},\quad \beta=q^{1/100}.
\]

\topic{Removing small sets with few edges to the rest of a neighborhood}
Maintain a decreasing set $U$, initially $U_0$. For each probe $p$ in the support of
$\nu$ maintain a growing set $D_p$, initially empty. Write $U_p=U\cap N_J(p)$.
For $S\subseteq U_p$, its edge boundary in $U_p$ consists of
the edges between $S$ and $U_p\setminus S$. Write
\[
                    b_p(S)=e_J(S,U_p\setminus S)/N^2
\]
for its size normalized by $N^2$, using the current $U$.
Perform either of the following operations whenever
possible.
\begin{enumerate}
\item For some $p$ and some $S\subseteq U_p$ with $b_p(S)\le h$ and $\delta N\le
|S\setminus D_p|\le \tau N$, add $S$ to $D_p$.
\item Remove a vertex $x$ of $U$ if $\nu\{p:x\in D_p\}\ge\gamma$.
\end{enumerate}
The process is finite. For each fixed $p$, the newly added pieces $S\setminus D_p$ in
the first operation are pairwise disjoint. A later piece lies in the $U_p$ of every
earlier step and outside the corresponding earlier set $S$. Thus each pair has density
at most $h/\delta^2=q^{400}$. There are fewer than $k$ pieces by the second excluded
outcome, so $|D_p|\le k\tau N$. Summing the final marking probabilities over all
vertices removed by the second operation, the number of such vertices is at most $k\tau
N/\gamma$. Consequently $|U|\ge q^3N/2$ at termination.

For the final sets we have two facts. First, for every $L\subseteq U$,
\begin{equation}\label{dm:loss}
                    \mathbb E_{p\sim\nu}|L\cap D_p|\le\gamma |L|.
\end{equation}
Second, every $S\subseteq U_p$ with $b_p(S)\le h$ satisfies
\begin{equation}\label{dm:sizes}
                    |S\setminus D_p|<\delta N
               \quad\text{or}\quad |S\setminus D_p|>\tau N.
\end{equation}
Here and below statements about probes may be restricted to the support of $\nu$.

\topic{Choosing a probe}
For $S\subseteq U_p$ define
\[
                       \Phi_p(S)=|S|/N+b_p(S)/h .
\]
If $|U_p\setminus D_p|>\tau N$, call $p$ eligible and let $m_p$ be the minimum of
$\Phi_p(S)$ over $S\subseteq U_p$ with $|S\setminus D_p|>\tau N$. The entire set $U_p$
is a candidate, so $m_p\le 1$.

If the eligible probes have mass less than $\beta$, take $C'=U$. For every other probe,
\eqref{dm:sizes} applied to $U_p$ gives $|U_p|\le |U\cap D_p|+\delta N$. By
\eqref{dm:loss} and Markov's inequality, except for mass at most $2\gamma/\eta$, one has
$|U\cap D_p|\le\eta|U|/2$. Since $\delta N\le\eta|U|/2$, we have (a).

Otherwise choose an eligible $y$ such that
\[
       \nu\{p\text{ eligible}: m_p<m_y\}\le\beta,\qquad
       \nu\{p:(p,y)\in E_r\}\le\beta .
\]
Indeed, the first condition holds on mass at least $\beta$ by taking the lowest quantile,
with ties included, and the second fails on mass at most $q^{3/50}/\beta<\beta$. Fix a
minimizer $C$ for $y$ and let $C'=C\setminus D_y$. We have $|C'|>\tau N$, and $y$ is
complete to $C'$.

\topic{A mixed probe}
Consider $p$ nonadjacent to $y$ having both neighbor and nonneighbor fraction greater
than $\eta$ in $C'$. In particular $p\ne y$. Unless $(p,y)\in E_r$, at least one type of
edge in Proposition~\ref{dm:recip} occurs fewer than $q^{2400}N^2$ times. Put $S=C\cap
N_J(p)$ and $T=C\setminus N_J(p)$. Both have more than $\eta|C'|$ vertices in $C'$.

If the type between $X$ and $Y$ is scarce then $e_J(S,T)<q^{2400}N^2$, whence
\[
                  \Phi_y(S)
             \le\Phi_y(C)-|T|/N+q^{2400}/h <\Phi_y(C).
\]
The strict inequality holds since $|T|/N>\eta\tau=q^{400}>q^{2400}/h$. In particular
$b_y(S)<h$. But $|S\setminus D_y|>\eta\tau N>\delta N$, so \eqref{dm:sizes} makes $S$ a
candidate for the same minimization, a contradiction.

Thus the type between $X$ and $Z$ is scarce. Edges from $S$ to $U_p\setminus S$ with
other end in $N_J(y)$ are counted by $b_y(C)N^2$. Those with other end outside $N_J(y)$
have the scarce type. Consequently
\[
                 \Phi_p(S)\le\Phi_y(C)-|T|/N+q^{2400}/h
                                <\Phi_y(C).
\]
In particular $b_p(S)<h$. By \eqref{dm:loss} with $L=C'$, except for mass at most
$2\gamma/\eta$ one has $|D_p\cap C'|\le \eta|C'|/2$. For these probes $|S\setminus
D_p|>\eta|C'|/2>\delta N$, so \eqref{dm:sizes} makes $p$ eligible and
$m_p\le\Phi_p(S)<m_y$. This accounts for mass at most $\beta$. The total exceptional
mass is at most $2\beta+2\gamma/\eta\le3\beta$, proving (b).
\end{proof}

\begin{corollary}\label{dm:sparse}
Set $t=\lceil q^{-1/200000}\rceil$. Define $\mu$ on $B$ by choosing a uniform row $r\in
R$ and then a uniform vertex in $W_r$. Suppose there is $X\subseteq B$ such that
\[
            \mu(X)\ge t^{-4},\qquad
            \Pr_{x,z\sim\mu(\cdot\mid X)}(xz\in E(J))\le t^{-1/10},
\]
where the draws are independent. Then there are $k$ pairwise anticomplete sets in $A$ as
in Theorem~\ref{dm:weighted}, or at least $\lceil t^{1/40}\rceil$ disjoint sets in $B$,
each of order at least $q^{600}N$, with all pair densities at most $q^{100}$.
\end{corollary}
\begin{proof}
Assume neither outcome of Theorem~\ref{dm:weighted} holds, since either one suffices.
Discard from $X$ the vertices of neighbor mass greater than $2t^{-1/10}$ under the
conditional law on $X$. At most half the mass is discarded, so the remaining set $X'$
has $\mu$-mass at least $t^{-4}/2\ge q^{1/100}/2$. For $\nu=\mu(\cdot\mid X')$ each
vertex in the support has neighbor mass at most $4t^{-1/10}\le d=t^{-1/20}$ under $\nu$.

Apply Theorem~\ref{dm:weighted} to $\nu$. In addition to the exceptional rows of that
theorem exclude rows with $\nu(W_r)>q^{1/8}$. Since $|R|^{-1}\sum_r\nu(W_r)\le q^{1/4}$
by the incidence bound, these additional exclusions cost at most a $q^{1/8}$ fraction.

Maintain a set $L$ of available vertices in the support of $\nu$, initially the entire
support. Whenever $\nu(L)\ge3/4$ we have
\[
              |R|^{-1}\sum_{r\in R} \frac{|W_r\cap L|}{|W_r|}
                 =\mu(L)\ge 3q^{1/100}/8.
\]
The excluded rows contribute at most $q^{1/25}+q^{1/8}$, so some nonexcluded row has
$|W_r\cap L|\ge q|W_r|\ge q^3N$. Apply the local conclusion with $U_0=W_r\cap L$ and
save its output $C'$.

Remove from $L$ the exceptional probes, and in case (b) remove every neighbor of $y$,
costing at most $d$ in $\nu$-mass. Also remove the saved set itself if needed at cost at
most $\nu(W_r)\le q^{1/8}$. The probes with more than half of $C'$ as neighbors have
mass at most $2d$, by averaging $\nu(N_J(x))$ over $x\in C'$. Remove these probes as
well. Every remaining vertex has at most a $q^{100}$ fraction of neighbors in the saved
set. The total cost per step is at most $3q^{1/100}+3d+q^{1/8}$. Over $\lceil
t^{1/40}\rceil$ steps this is $o(1)$, giving all the desired sets.
\end{proof}

\subsection{Projection on a finite set of probes}
We next seek a set of columns on which \emph{every} probe in a small given set has
constant adjacency. Here we minimize over the probe and the vertex set jointly. The
first minimization produces a probe $p$ adjacent to all probes still having significant
variation. The second produces a probe $b$ with the same property on a smaller set.
Edges exiting the first neighborhood while retaining adjacency to $b$ will supply many
vertices adjacent to every probe still active after the second minimization. This forces
almost nested supports for all remaining nonadjacent probe pairs.
From this point put $k=\lceil q^{-1/1000}\rceil$.
Lemma~\ref{dm:markers} and Proposition~\ref{dm:recip} give at least
this many sets in their anticomplete outcomes, since
$\lceil q^{-1/32}\rceil\ge k$.

Assume there is no anticomplete blockade in $A$ of length $k$ and width $q^{5000}M$, and
no blockade in $B$ of length $k$, width $q^{50}N$, with all densities at most $q^{100}$
in $J$. Edge counts $e$ are in $J$. In particular these exclusions follow from the
assumed failure of Theorem~\ref{dm:main}, since $k\ge q^{-10^{-20}}$ and both width
fractions exceed $q^{10^{12}}$.
\begin{lemma}\label{dm:probes}
Fix any $P\subseteq B$ with $|P|\le q^{-1/100}$. Outside at most $q^{1/20}|R|$
exceptional rows $a$, one can remove at most $q^{1999}N$ vertices from $W_a$ to obtain
$W$, with $P\cap W_a=\varnothing$ and the following properties. For distinct probes
$p,r\in P$ use $X,Y,Z,O$ for the sets of vertices of $W$ with adjacency patterns
$11,10,01,00$ to $p,r$, respectively. Put $E_0=q^{2000}N^2$.
\begin{enumerate}[label=(\roman*)]
\item If $pr$ is absent, then $e(X,Y)\le E_0$ or $e(X,Z)\le E_0$.
\item If $pr$ is present and $X$ nonempty, then $e(Y,Z)\le E_0$.
\item If $pr$ is present, $z\in X$, and $xy$ is an edge from $Y$ to $O$, then $z$ is
adjacent to $x$ or $y$.
\end{enumerate}
\end{lemma}
\begin{proof}
The exceptional rows meeting $P$ number at most $|P|q^{1/4}|R|$. For (i), apply
Proposition~\ref{dm:recip} at $D=2000$. Its first outcome has width $q^{4003}M$ and was
excluded. For (ii) fix adjacent probes. Restrict to the rows anticomplete to $P$. In
rows with $|X|\ge q^{2000}N$ and $e(Y,Z)\ge E_0$, using the original sets, assign
quadruples consisting of $z\in X$, one ordered $Y$--$Z$ edge $xy$, and an arbitrary
member of $W_a$. There are at least $q^{4002}N^4$ such choices. Two adjacent rows with
mutually avoiding quadruples give a forbidden pair of triangles.
Indeed, use $p,r,z$ with $z$ from the quadruple for the first row $a$
and $b,x,y$ with $xy$ from the quadruple for the second row $b$.
Since $z\in W_a\setminus W_b$ and $x,y\in W_b\setminus W_a$,
$z$ is nonadjacent to $x,y,b$. Both probes are nonadjacent to $b$. The
only edges across are $px,ry$. By Lemma~\ref{dm:markers}, fewer than $q^{1/10}|R|$ rows
require exclusion per probe pair. Delete all smaller $X$ for adjacent pairs. There are
at most $|P|^2$ probe pairs. The exclusions thus cost at most
$(|P|q^{1/4}+2|P|^2q^{1/10})|R|\le q^{1/20}|R|$ rows and the deletions at most
$|P|^2q^{2000}N\le q^{1999}N$ columns in each remaining row. For (iii) use the triangles
$p,r,z$ and $a,x,y$. Absent the asserted adjacency the only edges across are $px,za$.
\end{proof}

\begin{lemma}\label{dm:min}
Let $U\subseteq W$, $P'\subseteq P$, $0<\delta<\tau$, $0<h\le q^{100}\delta^2$,
$\delta\ge q^{50}$. There is a subset $L$ of $U$ obtained by deleting fewer than
$2k(|P'|+1)\tau N$ vertices such that, writing $L_p=L\cap N(p)$, either all
$|L_p|<\delta N$ for $p\in P'$, or there exist $p\in P'$ and $C\subseteq L_p$ with
$|C|>\tau N$ as follows. For every $r\in P'$ and $S\subseteq C\cap N(r)$ with
$|S|\ge\delta N$, we have
\begin{equation}\label{dm:boundary}
 e(S,L_r\setminus L_p)+e(S,(C\cap N(r))\setminus S)
 \ \ge\ h N |C\setminus S|.
\end{equation}
In particular when $r=p$, this is the lower bound $e(S,C\setminus S)\ge h N|C\setminus
S|$.
\end{lemma}
\begin{proof}
Starting with $L=U$, whenever a set $S\subseteq L_p$, $p\in P'$, has size in $[\delta
N,\tau N]$ and $e(S,L_p\setminus S)\le hN^2$, remove it. All sets removed for one probe
have pair densities at most $h/\delta^2\le q^{100}$, whence fewer than $k$ such
deletions per probe. In the final set minimize
\[
 \Phi_p(C)=|C|/N+e(C,L_p\setminus C)/(h N^2)
\]
over $p\in P'$ and $C\subseteq L_p$ of order at least $\delta N$. If possible, a
minimizer has value at most one by taking an entire support, hence $|C|>\tau N$ by
termination. Compare with $\Phi_r(S)$. The edges from $S$ to $L_r\setminus S$ outside
the two displayed counts have their other endpoint in $L_p\setminus C$.
They belong to the edge boundary of $C$ in $L_p$, so their
contribution cancels against part of $e(C,L_p\setminus C)/(hN^2)$. This proves
\eqref{dm:boundary}.
\end{proof}

\begin{theorem}\label{dm:classes}
For each good row of Lemma~\ref{dm:probes} and every $U_0\subseteq W_a$ of order at
least $q^3N$, some subset of order at least $q^{10}N$ has identical neighborhoods in
$P$.
\end{theorem}
\begin{proof}
We use Lemma~\ref{dm:min} twice. The table gives the parameters.
The last two columns give the threshold on the size of each
adjacency class of a probe and the number of edges this forces
in each of two comparisons.
\begin{center}
\begin{tabular}{@{}lccccc@{}}
\toprule
Probe and set & $\tau$ & $\delta$ & $h$ & Each class & Each edge count \\
\midrule
$p,C$ & $q^5$ & $q^{40}$ & $q^{500}$ & $q^{25}N$ & $q^{525}N^2$\\
$b,D$ & $q^8$ & $q^{19}$ & $q^{300}$ & $q^{15}N$ & $q^{315}N^2$\\
\bottomrule
\end{tabular}
\end{center}
Both choices satisfy $\delta<\tau$, $\delta\ge q^{50}$ and
$h\le q^{100}\delta^2$.

\topic{The first minimum}
Apply Lemma~\ref{dm:min} with $U=U_0\cap W$ and $P'=P$.
If all supports are small, discard their union. The order remaining
is at least
\[
   \big(q^3-q^{1999}-2k(|P|+1)q^5-|P|q^{40}\big)N\ge q^{10}N
\]
and all profiles there are empty. Otherwise obtain $L,p,C$.
Call a probe $b$ \emph{eligible} if both $C\cap N(b)$ and
$C\setminus N(b)$ have at least $q^{25}N$ vertices. In particular
$p$ is ineligible. For each eligible $b$ put $S=C\cap N(b)$.
Use \eqref{dm:boundary} with $r=p$ and with $r=b$ in turn.
In the first case the first summand vanishes, while in the second
the second summand vanishes. Thus
\[
 e(S,C\setminus S)\ge q^{525}N^2,\qquad
 e(S,L_b\setminus L_p)\ge q^{525}N^2.
\]
These are edges from $X$ to $Y$ and from $X$ to $Z$, respectively,
for the ordered pair $p,b$. Since $q^{525}N^2>E_0$, condition (i) of
Lemma~\ref{dm:probes} forces $pb$ to be an edge.

\topic{The second minimum}
From $C$ discard the smaller adjacency class of each ineligible
probe to obtain $C_0$. Thus $|C_0|\ge(q^5-|P|q^{25})N$. Apply
Lemma~\ref{dm:min} again, now to $U=C_0$ and the set of eligible
probes. If all their supports are small, deleting these supports
leaves at least
\[
 \big(q^5-|P|q^{25}-2k(|P|+1)q^8-|P|q^{19}\big)N\ge q^{10}N
\]
vertices of a single profile. Otherwise write $L',b,D$ for this
second output in place of $L,p,C$. In particular $b$ is eligible.
Call a probe $s$ \emph{active} if both $D\cap N(s)$ and
$D\setminus N(s)$ have at least $q^{15}N$ vertices. Every active
probe is eligible, because all ineligible probes are constant
on $C_0\supseteq D$. The probe $b$ is inactive.
For each active $s$ the two comparisons applied now to
$D\cap N(s)$ give at least $q^{315}N^2$ edges of each of the
$X$--$Y$ and $X$--$Z$ types for $b,s$. In particular $bs$ is
present. The second count, into $(L'\cap N(s))\setminus N(b)$,
also gives
\begin{equation}\label{dm:exit}
             |(L'\cap N(s))\setminus N(b)|\ge q^{315}N .
\end{equation}

\topic{Common witnesses}
At least $q^{526}N$ vertices of $C\cap N(b)$ are adjacent to
every active probe. Crucially the witnesses sought are in the
\emph{first} minimizing set $C$. They need not lie in $D$.

Consider the ordered edges $tu$ from $C\cap N(b)$ to
$L_b\setminus L_p$. The first minimum gives at least $q^{525}N^2$
such edges. For each active probe $s$ we count those for which
$t$ is nonadjacent to $s$. The first two rows of the table
distinguish the cases $us\in E(J)$ and $us\notin E(J)$. In the second line $z$ is any vertex counted in
\eqref{dm:exit}, so $z\in L'\subseteq C\subseteq N(p)$.
The last line records the different probe order used in the
next argument. Each string gives the adjacencies of one vertex
in the indicated probe order.
\begin{center}
\begin{tabular}{@{}ccc@{}}
\toprule
Ordered probes & Ordered vertices & Adjacency strings\\
\midrule
$(p,b,s)$ & $(t,u)$   & $110,\ 011$\\
$(p,b,s)$ & $(t,u,z)$ & $110,\ 010,\ 101$\\
$(b,r,s)$ & $(x,y,t)$ & $110,\ 010,\ 111$\\
\bottomrule
\end{tabular}
\end{center}

In the first case $tu$ is a $Y$--$Z$ edge for $p,s$.
There are at most $E_0$ of these by Lemma~\ref{dm:probes}(ii),
since $ps$ is present and $D\cap N(s)$ supplies a common neighbor.

In the second case $t,u,z$ belong respectively to $Y,O,X$ for
$p,s$. Thus Lemma~\ref{dm:probes}(iii) forces $zt$ or $zu$.
If $tz$ is present it runs from $Y$ to $Z$ for $b,s$. If $zu$
is present it runs from $Y$ to $Z$ for $p,b$. Each type has at most $E_0$ edges
by (ii), using the common neighbors in $D\cap N(s)$ and $D$,
respectively. Each such edge determines two vertices and their
roles, leaving at most $N$ choices for the third. We have at
most $2E_0N$ triples and at least $q^{315}N$ choices of $z$ per
starting edge, so at most $2E_0q^{-315}$ starting edges in this case.

Summing the two bounds over the active probes removes at most
$|P|E_0(1+2q^{-315})=o(q^{525}N^2)$ starting edges. There remain
at least $q^{526}N^2$ edges. The set $T$ of their first endpoints
has order at least $q^{526}N$, proving the claim.

\topic{Nonadjacent active probes}
Let $r,s$ be nonadjacent active probes, ordered by (i) so that
$e(X,Y)\le E_0$. We claim $|D\cap Y|<q^{15}N$.
Otherwise put $S=D\cap Y$ and use \eqref{dm:boundary} for the
second minimum with comparison probe $r$. Since $s$ is active,
$|D\setminus S|\ge q^{15}N$. Hence
\[
 e(S,(L'\cap N(r))\setminus N(b))
 + e(S,(D\cap N(r))\setminus S)\ge q^{315}N^2.
\]
The second count, and all edges in the first count ending at a
neighbor of $s$, consist of edges from $Y$ to $X$.
Even bounding each separately by $E_0$, we obtain at least
$q^{315}N^2-2E_0$ edges $xy$ with $x\in S$ and $y\in L'\cap Y$
nonadjacent to $b$. Since $D\subseteq N(b)$ and every $t\in T$
is adjacent to $b,r,s$, we obtain the last line of the table. For $b,s$,
the vertices $x,y,t$ thus belong to $Y,O,X$, respectively.
By Lemma~\ref{dm:probes}(iii), $t$ is adjacent to $x$ or $y$.
For $r,s$ this gives an edge from $X$ to $Y$, with at most
$2N$ choices for the third vertex and its role. Thus
\[
    q^{526}N(q^{315}N^2-2E_0)\le |T|(q^{315}N^2-2E_0)\le 2E_0N,
\]
which is impossible for small $q$ since $526+315<2000$.

\topic{Equal ranks}
In $D$ remove the minority class of every inactive probe and the small directional class
just obtained for each nonadjacent active pair. At least $q^8N/2$ vertices remain. A
common rank (number of neighbors in $P$) occurs on at least $q^8N/(2(|P|+1))$ vertices.
Any two different profiles of this rank admit two active probes distinguishing them in
opposite directions, necessarily adjacent. For such a pair $X$ contains $T$, so all
edges between different profiles in this rank number at most $|P|^2E_0$ in total by (ii).
If no profile has order at least $q^{10}N$, we can successively form $k$ disjoint groups
of whole profiles of orders between $q^{10}N$ and $2q^{10}N$, since $q^8/(2(|P|+1))\ge
2kq^{10}$. All pair densities are at most $|P|^2 E_0/(q^{10}N)^2\le q^{100}$, a
contradiction.
\end{proof}

\subsection{Sampling a blockade}
Recall $t=\lceil q^{-1/200000}\rceil$ and let $\mu$ be the distribution in
Corollary~\ref{dm:sparse}. We may assume that every subset of $\mu$-mass at least
$t^{-4}$ has conditional ordered $J$-edge density greater than $t^{-1/10}$. Otherwise
that corollary gives Theorem~\ref{dm:main}, since $t^{1/40}\ge q^{-1/8000000}$.

\begin{lemma}\label{dm:sampling}
Under the exclusions there are $t$ disjoint sets in $B$ of common
order $m\ge q^{12}N$ with pair errors at most $t^{-200}$ and distinct
handles in $R$ for the blockade in $J$. The index graph joining pairs
of $G$-density at least $1-t^{-200}$ has clique number less than $t^{1/2}$.
\end{lemma}
\begin{proof}
Take $\lfloor q^{-1/100}\rfloor$ independent probes of law $\mu$, writing $P$ for their
support. In each good row partition by profiles on $P$. The classes of size less than
$q^{10}N$ together account for less than $q^3 N$ vertices by Theorem~\ref{dm:classes}.
Let $\Delta(x,y)=\mu(N_J(x)\triangle N_J(y))$. For any
$x,y$ with $\Delta(x,y)>q^{1/200}$ the probability of equal profiles is at most
$\exp(-q^{-1/200}/2)$. Hence there is a choice of $P$ for which the number of such
ordered pairs with equal profiles is at most $q^{100}N^2$.

Make $t$ independent draws of $(a,x)$ by the sampling rule for $\mu$.
Write $U_a(x)$ for the profile class of $x$ in the original $W_a$.
For draw $i$ put $U_i=U_{a_i}(x_i)$.
We require the row to be good and its class to have size at least
$q^{10}N$. The probability of failing either test in a draw is at
most $q^{1/20}+q$, since $|W_a|\ge q^2 N$.
In the following calculation we keep all draws, including any that fail.
Conditional on the row and class, $x$ is uniform in $U_a(x)$.
Resampling $x'$ independently from that same class thus has
marginal law $\mu$. Indeed, for $z\in B$,
\[
 \Pr(x'=z)=\sum_{a:z\in W_a}
       \frac{1}{|R|}\frac{|U_a(z)|}{|W_a|}\frac{1}{|U_a(z)|}=\mu(\{z\}).
\]
Moreover
\[
 \mathbb E\Delta(x,x')\le q^{1/20}+q+q^{1/200}+q^{80}\le 2q^{1/200}.
\]
The last summand bounds the probability of a large distance in a good class. There are
at most $q^{100}N^2$ bad ordered pairs, and in such a class the number of ordered pairs
is at least $q^{20}N^2$.

Consequently for two independent draws $i,j$, the expected fraction
of pairs in $U_i\times U_j$ whose adjacency in $J$ disagrees with
that of $x_i,x_j$ is at most $4q^{1/200}$. Here a vertex is counted
as nonadjacent to itself. To see the bound, replace $x_i$ by
$x_i'$ and then $x_j$ by $x_j'$. At each step the other point
is independent of the two points being compared and has law $\mu$.
Also the expected fraction of $U_j$ lying in $W_{a_i}$ is at most
$q^{1/4}$ by incidence. We require that all row and size tests pass,
all these disagreement fractions be at most $t^{-220}$ and the sum of the overlap
fractions over ordered pairs of distinct positions be below $1/2$.
By Markov's inequality and the union bound the probability of failure
is at most
\[
 t(q^{1/20}+q)+4\binom t2 t^{220}q^{1/200}+2t(t-1)q^{1/4}=o(1).
\]

With probability $1-o(1)$ no $s=\lceil t^{1/2}\rceil$ positions
give a stable set of $J$. To see this, fix a proposed set of $s$
positions and start with $L$ equal to the support of $\mu$. While
$\mu(L)\ge t^{-4}$, choose a vertex $v\in L$ maximizing
$\mu(N_J(v)\cap L)$, breaking ties in a fixed order. The density
assumption gives $\mu(N_J(v)\cap L)>t^{-1/10}\mu(L)$ by averaging.
If $v$ does not occur at a proposed position, delete $v$ from $L$.
Otherwise record one such position and delete the closed
neighborhood of $v$ from $L$. Each record reduces the residual mass by a factor at most
$1-t^{-1/10}$. There are at most $b=\lceil 5t^{1/10}\log t\rceil$ records.
The probability of a repetition is at most $\binom t2 q^{1/4}=o(1)$,
since $\mu(\{x\})\le q^{1/4}$ by incidence.

We bound the joint event that the draws are distinct and some
$s$ positions form a stable set. Fix $j$ ordered record positions
and $s-j$ other positions, all distinct. Given the values at
the record positions, reconstruct the scan by comparing each
vertex to the next record value. After the last record delete
vertices singly. Stop as soon as the residual mass is below $t^{-4}$.
If these positions are correct,
all $s-j$ other values must lie in this residual, since no
recorded vertex has a neighbor among them. Conditional only on
the values at the fixed record positions, the other draws are
independent with law $\mu$. Thus a union bound over positions
gives probability at most
\[
       \sum_{j=0}^b t^j t^{s-j} t^{-4(s-j)}
            \le (b+1)t^{-3s+4b}=o(1).
\]
This is the weighted version of the Kleitman--Winston counting argument
\cite{kw} used in \cite[Lemma~7.3]{net}.

Fix draws with all the required properties. From each $U_i$ delete
the vertices in any $W_{a_j}$ with $j\ne i$. Each class retains
at least half its vertices, and the $a_i$ are now distinct handles
for the resulting disjoint classes. The pair errors relative to the
sampled bits are at most $4t^{-220}$. Trim independently to common order $m=\lceil
q^{12}N\rceil$, using expected error and the union bound to get errors at most
$t^{-200}$. The sampled bits are therefore the majority bits in $J$.
A clique in the stated index graph would give a stable set of
the same size among the sampled vertices of $J$.
\end{proof}

\subsection{Obtaining exact complete pairs}
Our aim is to make the almost complete pairs in $G$ exactly complete. We use large
connected components in $J$ after small deletions. This avoids a minimum degree
assumption inside a block.
\begin{lemma}\label{dm:clean}
Suppose $t$ is sufficiently large and $t$ blocks of order $m$ have
pair errors at most $t^{-200}$. Let $Z$ be the index graph joining
pairs of $G$-density at least $1-t^{-200}$ and suppose
$\omega(Z)<t^{1/2}$. Either there are $t$ pairwise
anticomplete sets in $J$ of order at least $t^{-6}m$, or there are at least $t^{1/3}$
blocks, each a subset of a distinct original block and of order at least $m/(5t)$, every
pair complete in $G$ or having $G$-density at most $t^{-90}$. In the second outcome any
handles for the original blocks persist on the retained indices.
\end{lemma}
\begin{proof}
Delete from each block every vertex making more than $t^{-100}m$ errors into some other
block. This costs at most $t^{-99}m$ vertices. In each remaining block start with one
part. Select a largest part. If deleting at most $t^{-20}m$ vertices from it allows
splitting what remains into two $J$-anticomplete parts each of order at least $t^{-5}m$,
perform this split and repeat. Reaching $t$ parts suffices. Otherwise the final largest
part $U_i$ has size at least $m/(2t)$ and, after any deletion of at most $t^{-20}m$
vertices, has a $J$-component missing fewer than $t^{-5}m$ of the surviving vertices.
Indeed, otherwise the components could be grouped into two such parts, using the largest
one on its own if it is large, or accumulating small components greedily.

Let $K$ consist of edges $ij$ of $Z$ for which no deletion of at most $3t^{-5}m$
vertices per side from $U_i,U_j$ makes them $J$-anticomplete. We claim that every edge
$ij$ of $K$ admits a $J$-edge $aa'$ in $U_i$ and a $J$-edge $bb'$ in $U_j$ with
precisely one $J$-edge across, say $ab$.

Suppose the claim fails for $ij$. Then two $J$-edges on the respective
sides cannot have exactly three $G$-edges across. Thus the three-edge exclusion used in Lemma~\ref{dm:rect} holds, and
its proof partitions the $G$-edges into rectangles. Explicitly the rectangle of $ab\in
E(G)$ has sides the $J$-component of $a$ in $N_G(b)\cap U_i$ and that of $b$ in
$N_G(a)\cap U_j$. To verify completeness, an adjacent step in $J$ on one side preserves
all $G$-edges along a $J$-path on the other by the three-edge exclusion, starting at the
original $G$-edge. Equivalently, induct on the sum of the two path distances. For each
$a\in U_i$ all but at most $(t^{-100}+t^{-5})m$ choices of $b\in U_j$ are $G$-neighbors
in the largest $J$-component of $N_G(a)\cap U_j$. The reverse estimate also holds.
Thus a pair good in both directions exists by averaging. Its rectangle contradicts
$ij\in K$, proving the claim.

Now there is no sequence of four distinct indices $x,u,v,y$ with consecutive pairs in
$Z$, $uv\in K$, $xv,uy$ absent, and either $xy$ absent or $xu,vy$ both in $K$. In the
first case apply the claim on $uv$. Choose $c\in U_y,d\in U_x$ respecting all bits to
$a,a',b,b'$ and each other, possible by the error bounds. If $xy$ is present and
$xu,vy\in K$, reorder the path as $v,u,x,y$ so both middle and closing edges are in $K$
and both diagonals are still absent. Apply the claim on the new middle edge. Take $cd$ a
$J$-edge between the new end blocks, with $c$ in the last and $d$ in the first, after
discarding all vertices with an error to any of $a,a',b,b'$, possible by the definition
of $K$. Here $a,a'$ belong to the first middle block and $b,b'$ to the second. The
absent diagonals put $c$ in $J$-adjacency with $a,a'$ and $d$ with $b,b'$, while the
outer path edges put $c$ in $G$-adjacency with $b,b'$ and $d$ with $a,a'$. In each case
$a,a',c$ and $b,b',d$ are triangles with only $ab,cd$ across, impossible.

For each $uv\in K$ it follows that $N_K(u)\subseteq N_Z[v]$ or $N_K(v)\subseteq N_Z[u]$,
since witnesses to failure give the forbidden path. Orient from $u$ to $v$ when using
the first inclusion. Outneighbors form a clique in $Z$, so the average degree of $K$ is
below $2t^{1/2}$. Retain $t^{1/3}$ or more independent indices by Tur\'an's bound.
Perform the deletions for each retained $Z$-edge outside $K$. This costs at most
$3t^{-4}m$ per side, giving the asserted sizes and density bounds.
\end{proof}

\subsection{Completing the argument in the complement}\label{dm:sec:finishj}
\begin{proof}[Completion of the proof of Theorem~\ref{dm:main}]
Apply Lemma~\ref{dm:clean} to the blocks of Lemma~\ref{dm:sampling}. Its first outcome
suffices, since $m\ge q^{12}N$ and $t^{-6}q^{12}\ge q^{13}$ for small $q$. The other
outcome gives at least $t^{1/3}$ sets of size at least $m/(5t)$ with handles in
$J$. Reversing the order of any two handles gives a distinguishing
pair in $G$ for their blocks. Every pair of blocks is
complete in $G$ or has $G$-density at most $t^{-90}$.

On each sparse $G$-pair apply Theorem~\ref{dm:cut} at $p=t^{-90}$ and $x=q^{100}$. If
the deletion outcome holds on all such pairs, the total cost on each block is at most
$3t(t^{-90})^{1/8}<1/2$. The remaining errors are at most $q^{100}$ because every
retained product of sizes is at least one quarter of the original product. Complete
pairs remain complete. This proves the first conclusion.

Otherwise there is a successful pair with parameter $s$ satisfying
\[
                q^{101}\le q^{100}/4\le s\le t^{-90}\le q^{90/200000}.
\]
Its output error or maximum degree ratio is at most $s^{10^6}\le q^{450}$. In the
blockade case the length is at least $s^{-1/10^{13}}\ge q^{-10^{-20}}$. In both cases
the order or width is at least
\[
         \frac{q^{12}N}{5t}\,s^{312\cdot10^6}
             \ \ge\ q^{31\,512\,000\,014}N \ \ge\ q^{10^{12}}N.
\]
Here $101\cdot312\cdot10^6=31\,512\,000\,000$ and $t\le 2q^{-1/200000}$. The earlier
blockade alternatives also meet these thresholds. This proves the theorem.
\end{proof}

\section{Distinguishing pairs and longer blockades}\label{dm:sec:both}
The results for $G$ and $J$ give the same alternatives once we
allow a common power in the size bound.

\begin{corollary}\label{dm:both}
Let $F$ be either $G$ or $J$. Suppose that in $F$ the disjoint
nonempty sets $A,B$ have a distinguishing pair $(u,v)$ and
density at most $p$ between them, with $p>0$ sufficiently small.
Let $0<x<1/4$. Either deletions costing at most a $3p^{1/8}$
fraction on each side leave at most $x|A||B|/4$ edges between the sides in $F$, or for some $x/4\le
q\le p$ one side contains one of the following, with $C=10^{12}$, $\gamma=10^{-20}$.
\begin{enumerate}
\item A blockade of length at least $q^{-\gamma}$, relative width at least $q^C$, and
error at most $q^{100}$.
\item A $q^{100}$-restricted set of relative order at least $q^C$. 
\end{enumerate}
\end{corollary}
\begin{proof}
For $F=G$ this follows from Theorem~\ref{dm:cut}. For $F=J$ with
$uv$ present use Lemma~\ref{dm:negative}. Otherwise apply
Lemma~\ref{dm:thin} in $J$. If it gives the row set, each column
occurs in at most $q^{1/2}M\le q^{3/8}|R|$ neighborhoods $W_a$.
For adjacent rows $a,b$ the sets $W_a\setminus W_b$ and
$W_b\setminus W_a$ are anticomplete by the two triangles with
$u,v$ described in Section~\ref{dm:sec:j}.
Apply Theorem~\ref{dm:main} with the remaining columns, the
entire original row side as $A$, and $N$ the original column count.
\end{proof}

A blockade obtained inside a row neighborhood need not have handles.
To apply Corollary~\ref{dm:both} again, we construct distinguishing
pairs by choosing two vertices inside each block.

\begin{lemma}\label{dm:renew}
For $\gamma=10^{-20}$ and $q>0$ sufficiently small, suppose a blockade has length
$l=\lceil q^{-\gamma}\rceil$ and error at most $q^{100}$. Either some block has a
$q^8$-restricted subset of relative order at least $1/5$, or shrinking each block to at
least a $q^{21}$ fraction ensures that every two blocks admit a
distinguishing pair and have error at most $q^{50}$.
\end{lemma}
\begin{proof}
In each block remove all vertices making more than a $q^{50}$ fraction of errors into
any other original block. Each block loses at most $lq^{50}$ of its vertices. In the
remainder of order $m$ at least half the vertices have degree at
least $q^{10}m$ in both $G$ and $J$. Otherwise at least $m/4$
vertices have degree below $q^{10}m$ in the same graph, giving
the restricted outcome since $4q^{10}\le q^8$.
Draw two vertices $a,b$ independently and uniformly in the remainder. The
expected size of $N_J(a)\cap N_G(b)$ there is at least $q^{20}m/2$, by counting each
possible common vertex. Take such a large intersection in each
block $i$, retaining the two distinct chosen vertices $a_i,b_i$
outside it. For each ordered pair $i,j$ of distinct indices with
original density at most $q^{100}$ in $J$, discard from the
intersection in block $i$ all $J$-neighbors of $a_j$. If instead
the original density is at most $q^{100}$ in $G$, discard all
$G$-neighbors of $b_j$. This costs at most an $lq^{50}$ fraction
of each original block. The surviving fractions are at least $q^{21}$
and the error is at most $q^{100-42}$. In the first case $(a_i,a_j)$
distinguishes the remaining blocks in $J$, and in the second case
$(b_i,b_j)$ does so in $G$.
\end{proof}

\begin{lemma}\label{dm:roots}
Let $F_0$ be a $\lambda$-sparse graph of order $n$, where $\lambda>0$ is sufficiently
small. Put $\beta=\lambda^{1/10000}$. Either $F_0$ contains a $\beta\lambda$-sparse
induced subgraph of order at least $\beta n$, or there are $\lceil\beta^{-1}\rceil$
disjoint sets each of size at least $\lambda^2 n$, every two of
which admit a distinguishing pair and have density at most
$\lambda^{1/2}$ between them.
\end{lemma}
\begin{proof}
Suppose the first outcome fails. Iteratively remove vertices of current degree less than
$\beta^3\lambda n$ as long as possible. If at least $2\beta n$ are removed, the removed
set induces a graph of average degree at most $2\beta^3\lambda n$ by charging edges to
their earlier endpoint. Half of that set induces maximum degree at most $4\beta^3\lambda
n$, giving the first outcome. Thus the remaining induced graph $F$ has order at least
$(1-2\beta)n$ and minimum degree at least $\beta^3\lambda n$.

Pick $t=\lceil\beta^{-1}\rceil$ vertices $v_i$ independently and uniformly in $F$ and
write $W_i=N_F(v_i)$. For distinct positions $i,j$, conditional on $v_i$,
the chance of $v_iv_j$ being an edge is at most
$\lambda n/|F|\le2\lambda$ by the maximum degree bound on $F_0$.
The chance of repetition is $1/|F|\le2\lambda$, since the positive
minimum degree gives $\lambda n\ge1$. For each vertex of $F$ its probability of
belonging to $W_i$ is at most $2\lambda$, giving
\[
 \mathbb E|W_i\cap W_j|\le4\lambda^2 n,
 \qquad
 \mathbb E e^*(W_i,W_j)\le4\lambda^3 n^2,
\]
where $e^*$ counts ordered adjacent pairs in the indicated product. By Markov's
inequality and a union bound, we may take distinct pairwise nonadjacent $v_i$ with
\[
 |W_i\cap W_j|\le\lambda^{3/2}n,\qquad
 e^*(W_i,W_j)\le\lambda^{11/4}n^2
\]
for all distinct positions, since $t^2(4\lambda+4\lambda^{1/2}+4\lambda^{1/4})<1$.

Remove the intersections from every $W_i$ to obtain disjoint sets $U_i$ of size at least
$\beta^3\lambda n/2$. The density on every pair of these sets is at most
$4\beta^{-6}\lambda^{3/4}\le\lambda^{1/2}$. The sampled vertices
lie outside all the $U_i$ by their pairwise nonadjacency, and
$(v_i,v_j)$ distinguishes $U_i,U_j$ for $i\ne j$. This proves the second outcome.
\end{proof}

\subsection{Iteration within a restricted set}

At each outer step we keep a set of relative order at least a
fixed power of its restriction parameter. Inside one step we may
need to find new distinguishing pairs many times. The parameters then decrease
so fast that all the corresponding losses together are bounded by
one fixed power of the last parameter.

\begin{theorem}\label{dm:localtransfer}
For an absolute $b\ge40$ and all sufficiently small $x$, every domino-free graph of
order $n\ge x^{-b}$ has a blockade of error at most $x$, length $2\le l\le x^{-1}$ and
width at least $n/l^b$.
\end{theorem}
\begin{proof}
Take a sufficiently small constant $\lambda_0$ and a $\lambda_0$-restricted set of size
at least $\mu_0 n$ by Lemma~\ref{lem:fixed}. With the constants of
Corollary~\ref{dm:both}, put $D_1=C+100$, and choose $S\ge 10D_1$ with
$\lambda_0^S\le\mu_0$. Maintain a $\lambda$-restricted set of size at least $\lambda^S
n$. Whenever $\lambda\le x^3$, divide this set into $\lfloor x^{-1}\rfloor$ equal
blocks, discarding a remainder. The final parameter will be at least $x^9$, so each
block has size at least $x^{9S+1}n/2$ and each pair has error at most $2x^2$. We take
$b$ greater than $100(S+D_1)/\gamma$, so sizes and the required width follow.

Otherwise write $m$ for the current order, let $F$ be the
$\lambda$-sparse graph induced by $G$ or $J$ on the current set,
and put $\beta=\lambda^{1/10000}$. If there is a subset of order at least $\beta m$ with maximum
degree at most $\beta\lambda$ times its order in $F$, update $\lambda$ to $\beta\lambda$
on this subset. This preserves the size invariant. Otherwise apply Lemma~\ref{dm:roots}
in $F$. It gives $l=\lceil\beta^{-1}\rceil$ disjoint sets of size at least $\lambda^2m$.
Every two admit a distinguishing pair and have density at most $\lambda^{1/2}$ in $F$. Apply
Corollary~\ref{dm:both} to each pair at target $x$. If all pairs admit deletions, their
union costs at most $3l\lambda^{1/16}<1/2$ in each block, so the error becomes at most
$x$. Here $l\le x^{-1}$ and the width is at least $\lambda^{S+2}n/2\ge n/l^b$.

A successful pair instead has parameter $x/4\le q\le\lambda^{1/2}$ and relative size
factor $q^C$. In the restricted case update to $\lambda'=q^8$. In the blockade case keep
$l=\lceil q^{-\gamma}\rceil$ blocks and apply Lemma~\ref{dm:renew}. A restricted outcome
again allows the same update. Otherwise apply Corollary~\ref{dm:both} on every pair at
$p=q^{50}$. If all pairs admit deletions, their union costs at most $3lq^{50/8}<1/2$ on
each block, so the error becomes at most $x$. If another successful pair occurs, replace
$q$ by its parameter $q'\le q^{50}$ and repeat, using the restricted exit whenever
available. This always stops since $q\ge x/4$.

For the size check, in this last sequence ending at $q$ write the successive parameters
as $q_1,\ldots,q_j=q$. Since $q_{i+1}\le q_i^{50}$, their product is at least
$q^{\sum_{i\ge0}50^{-i}}=q^{50/49}\ge q^2$. Each step costs a factor at most
$q_i^{-C-21}$ in order or width before the final constant loss. Including all shrinkages
and the last factor $1/5$ or $1/2$, the output has size or width at least
$\lambda^{S+2}q^{2D_1}n\ge q^{2S+4+2D_1}n$. This is at least $(q^8)^S n$ for an update,
or $n/l^b$ for the final blockade. Also $l\le x^{-1}$. Each outer update is at most
$\lambda^{1+1/10000}$ and at least $x^9$, since the old $\lambda>x^3$ and every
successful $q\ge x/4$. After $j$ outer updates the parameter is at most
$\lambda_0^{(1+1/10000)^j}$, proving termination. While the outer invariant holds the
order is at least $x^{9S}n$, and the same inequalities ensure that every output used
above is nonempty.
\end{proof}

\subsection{Increasing the length at a prescribed accuracy}\label{dm:sec:layout}
\begin{theorem}\label{dm:global}
There exists $d\ge40$ such that for all sufficiently small $\eps>0$, every $D$-free
graph of order $n\ge\eps^{-d}$ has a blockade of length $\lceil\eps^{-1}\rceil$, width
at least $\eps^dn$ and error at most $\eps^{40}$.
\end{theorem}
\begin{proof}
Take $b$ from Theorem~\ref{dm:localtransfer}. Set $x=\eps^{5b}$ and $d=10b^2$. For
$n\ge\eps^{-d}$, every induced subgraph $F$ of order at least $\eps^b n$ meets the size
hypothesis of Theorem~\ref{dm:localtransfer}. Use a two-sided version of the layout
argument of Lemma~\ref{lem:global-layout}. Consider disjoint blocks $A_i$ with a bit attached to
each pair. Vertex pairs are decided unless both lie in a common block. An error is a
pair of vertices in separate blocks with adjacency different from the assigned bit. A
vertex outside all blocks is thus in decided pairs only and creates no errors. Maximize
the number of blocks subject to
\[
 |A_i|\ge\eps^{2b}n,\qquad
 \sum_i |A_i|^{1/b}\ge n^{1/b},\qquad
 \#\{\text{errors}\}\le x\,\#\{\text{decided pairs}\}.
\]
The single block $V(G)$ is feasible. If there are already $\eps^{-1}$ or more blocks,
every pair has error at most $xn^2/(\eps^{2b}n)^2=\eps^b$ and we are done.

Otherwise a largest block $A$ has size at least $\eps^bn$ by the sum condition. Apply
Theorem~\ref{dm:localtransfer} to it. If the new blockade has length $k\ge\eps^{-1}$
then its width is at least $\eps^b x^b n\ge\eps^dn$, as needed. Otherwise replace $A$ by
these $k$ blocks, retaining all its old incident bits, and assign bits within the new
blockade by density. Each new block has size at least $\eps^b|A|$ and the sum of their
$1/b$ powers is at least $|A|^{1/b}$. Old decided pairs remain decided with no new
errors. At most an $x$ fraction of newly decided pairs are errors. This contradicts
maximality.
\end{proof}

\section{Forcing the last nonedges of a domino}\label{dm:sec:mixed}

We have obtained blockades with small error. To get exact pairs
we use the following seven-vertex graph $Q$. Start with a pentagon
and a leaf at one of its vertices. Duplicate a cycle vertex at
distance two from the attachment into two nonadjacent vertices
with the same neighbors. By Theorems~\ref{thm:pentagon}
and~\ref{thm:substitution}, applied with a stable set of size
two, $Q$ has an EH exponent $\rho>0$. Fix an integer $a\ge8$ with
$(a-1)\rho\ge6$.

In a graph on the block indices, an induced five-vertex path will
force a particular pair of blocks to be anticomplete in $G$.
A copy of $Q$ on the blocks where a fixed outside vertex has a
small positive degree then gives a domino. Which path we use
depends on whether $G$ or $J$ is sparse. The resulting exclusion of $Q$
lets us use $\rho$ to bound the number of such blocks. The
two labelings of $Q$ are given in Figure~\ref{dm:fig:paths}.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,
 dot/.style={circle,draw,fill=black,inner sep=1.45pt},
 every label/.style={font=\small,inner sep=2pt}]
 \foreach \shift/\leaf/\base/\top/\old/\low/\bot/\twin/\sign
 in {0/5/4/b/a/2/3/1/J,6/c/2/3/0/a/b/4/G}{
 \begin{scope}[xshift=\shift cm]
 \node[dot,label=left:$\leaf$] (li) at (0,0) {};
 \node[dot,label=above:$\base$] (ba) at (.95,0) {};
 \node[dot,label=above:$\top$] (to) at (2,.75) {};
 \node[dot,label=right:$\old$] (ol) at (3.55,.75) {};
 \node[dot,label=right:$\low$] (lo) at (3.55,-.75) {};
 \node[dot,label=below:$\bot$] (bo) at (2,-.75) {};
 \node[dot,label=left:$\twin$] (tw) at (2.29,-.03) {};
 \draw (ba)--(to)--(ol)--(lo)--(bo)--(ba)
       (to)--(tw)--(lo) (li)--(ba);
 \ifnum\shift=0
   \draw[line width=1.35pt] (lo)--(ol)--(to)--(ba)--(li);
 \else
   \draw[line width=1.35pt] (ol)--(lo)--(bo)--(ba)--(li);
 \fi
 \node at (1.9,-1.55) {\small $\sign$ sparse};
 \end{scope}
 }
\end{tikzpicture}
\caption{Two labelings of the same index graph $Q$. Each heavy
path forces a pair of blocks to be anticomplete in $G$. On the
left the pair has indices $2,4$, and on the right it has indices
$0,2$.}\label{dm:fig:paths}
\end{figure}

\begin{lemma}\label{dm:pair}
There is $D_0$ such that the following holds for every sufficiently
small $y>0$. Let $G$ be a domino-free graph of order $n\ge y^{-D_0}$
and let $S\in\{G,J\}$ be $y$-sparse. There is either a $y^4$-restricted subset of order at
least $y^{D_0} n$, or disjoint $X,Y$ with
\[
               |X|\ge y^{D_0} n,\qquad |Y|\ge(1-4y)n
\]
which are anticomplete in $S$.
\end{lemma}
\begin{proof}
Let $d$ be as in Theorem~\ref{dm:global}. Set $\eps=y^a$, $t=\lceil\eps^{-1}\rceil$,
$D_0=a(d+10)$ and $m=\lceil\eps^d n\rceil$. Apply Theorem~\ref{dm:global} and trim each
block to order $m$ retaining pairwise error at most $4t^2\eps^{40}\le t^{-35}$. To see
this, independently take uniform $m$-subsets. Relative to the original
majority bits, each error fraction has expectation at most $\eps^{40}$.
By Markov's inequality and the union bound the probability that
any fraction exceeds $4t^2\eps^{40}$ is at most
$\binom t2\eps^{40}/(4t^2\eps^{40})<1/8$.

Form the index graph $Z$ by joining pairs with majority bit $1$ in $G$. Discard in each block
vertices with more than $t^{-16}m$ errors into any one other block. The cost is at most
$t^{-18}m$ per block. Within each remaining block, repeatedly remove a vertex of degree
less than $t^{-10}m$ in the current complement $J$ as long as possible. If at least
$t^{-3}m$ such deletions occur in some block, those deleted vertices have average degree
less than $2t^{-10}m$ in $J$. At least half induce maximum degree at most $4t^{-10}m$,
yielding the restricted outcome since $t^{-3}m/2\ge y^{D_0}n$ and $8t^{-7}\le y^4$.
Otherwise write $U_i$ for the resulting blocks. Each has size at least $m/2$ and minimum
degree at least $t^{-10}m$ in $J[U_i]$. All bounds on errors retain their original
normalization by $m$.

\topic{A forced nonedge}
On any induced path $A,B,C,L,E$ of $Z$ in this order, $U_A$ is anticomplete to $U_L$ in
$G$. Suppose $p\in U_A$ is adjacent in $G$ to $q\in U_L$. Choose another vertex $q'\in
U_L$ nonadjacent to both. At least $(t^{-10}-t^{-16})m$ choices exist, by the internal
degree bound in $J$ and the error bound at $p$. Choose $b,c,f$ in $U_B,U_C,U_E$,
respectively, obeying all the index bits to previous choices, including $p,q,q'$. At
most $5t^{-16}m$ candidates are excluded at any step. Then the outer cycle
\[
                       p,b,c,q',f,q,p
\]
has the chord $cq$ and no other. In fact $pc,pq',pf,bq',bf,bq,cf,q'q$ are absent by
construction. This is a domino, a contradiction.

For any vertex $v$ outside the
retained blocks let $I(v)$ consist of the indices $i$ with strictly between $0$ and
$|U_i|/2$ neighbors of $v$ in $S$. Thus for each $i\in I(v)$
there is at least one choice of an $S$-neighbor of $v$ in $U_i$,
while the number of choices of an $S$-nonneighbor is greater
than $m/4$. We first make the two potentially scarce choices.
The exact nonedge proved above ensures that they are compatible.

\topic{When $J$ is sparse}
Suppose $Z[I(v)]$ contains the pentagon $2,3,4,b,a,2$ with a leaf $5$ at $4$ and a
nonadjacent twin $1$ of $a$, with no further edges. This is $Q$, since $a$ is at
distance two from $4$ on the pentagon. The paths
\[
                1,2,3,4,5\qquad\text{and}\qquad 2,a,b,4,5
\]
are both induced in $Z$. Choose nonneighbors $x_2,x_4$ of $v$ in $G$ in their indicated
blocks. They are nonadjacent by the forced nonedge on the second path. Now choose
neighbors $z_1,z_3,z_5$ of $v$ in $G$ in their indicated blocks, respecting the first
index path with the two earlier choices. At each step there are at least
$m/4-4t^{-16}m>0$ candidates. The outer cycle $v,z_1,x_2,z_3,x_4,z_5,v$ has just chord
$vz_3$. The remaining possible chords
$vx_2,vx_4,z_1z_3,z_1x_4,z_1z_5,x_2x_4,x_2z_5,z_3z_5$ are absent.

\topic{When $G$ is sparse}
Suppose $Z[I(v)]$ contains $Q$, now labeled as the pentagon $0,3,2,b,a,0$ with a leaf
$c$ at $2$ and a nonadjacent twin $4$ of $0$. Again $0$ is at distance two from $2$ on
the pentagon. Choose neighbors $x_0,x_2$ of $v$ in $G$ in their indicated blocks. They
are nonadjacent by the forced nonedge on the index path $0,a,b,2,c$. Choose nonneighbors
$z_3,z_4,z_a$ of $v$ in their indicated blocks with every prescribed index bit,
including to $x_0,x_2$. The same estimate $m/4-4t^{-16}m>0$ ensures existence. The outer cycle
$x_0,v,x_2,z_3,z_4,z_a,x_0$ has just chord $x_0z_3$. The missing chords are
$x_0x_2,x_0z_4,vz_3,vz_4,vz_a,x_2z_4,x_2z_a,z_3z_a$.

\topic{Counting}
Thus $Z[I(v)]$ is $Q$-free for either choice of $S$. If $|I(v)|\ge yt$,
there are $k\ge(yt)^\rho\ge y^{-6}$ clique or stable indices. Their retained blocks have
union of order at least $km/2$. Its maximum degree is at most
$m+kt^{-16}m$ in $J$ for a clique of indices and in $G$ for a stable set,
so the ratio of maximum degree to order is at most
$2/k+2t^{-16}\le y^4$. Its order is at least $m/2\ge y^{D_0}n$,
as desired. Otherwise $\sum_v|I(v)|<ynt$, where we sum over the
outside vertices, so some retained block $X$ is counted by at most
$yn$ of them. At most $2yn$ outside vertices have
at least $|X|/2$ neighbors in $X$ in $S$, by sparseness of $S$. All retained blocks
together have at most $tm\le 4\eps^{d-1}n\le yn$ vertices. This leaves at least $(1-4y)n$ vertices
outside with no neighbors in $X$ in $S$, as required.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:domino}]
Apply Lemma~\ref{lem:bulk} with target the domino, 
$b=4$ and size exponent $D_0$. Lemma~\ref{dm:pair}
gives either its first or its third outcome for every sufficiently
small $y$ whether $G$ or $J$ is $y$-sparse. Thus for some absolute $c>0$,
every domino-free graph $G$ satisfies $h(G)\ge |G|^c$.
\end{proof}
\endgroup
\begingroup
\section{Two obstructions in the same graph}\label{neg:obstructions}

We now prove the negative part of Theorem~\ref{thm:main}. Recall that
$A$ consists of a pentagon and a triangle sharing an edge, with no
other edges. Put three distinguishable tokens on independent vertices.
A \emph{slide} moves one token along an edge, keeping the three
positions distinct and independent. A \emph{rotation} is a sequence
of slides that returns the tokens to the original three vertices
with a cyclic permutation.

\begin{theorem}\label{thm:negative}
For every $\varepsilon>0$ there is an integer $K_\varepsilon$ such that,
for every sufficiently large integer $n$, some $n$-vertex graph $G$
admits no rotation, contains neither an induced $A$ nor any induced
cycle of length at least six, and satisfies
\[
                 \alpha(G)\le K_\varepsilon,\qquad
                 \omega(G)<n^\varepsilon.
\]
\end{theorem}

Dai, Ma, Wang and Zhao announced the six-cycle result in
\cite[p.~11]{dmwz} and supplied a proof in \cite{six}. Their
construction excludes all induced cycles of length at least six.
We give a proof of the construction because its internal structure
also excludes $A$. The two exclusions use different properties of
the same edge labels. We first give the finite arguments that
distinguish the two obstructions. We then construct a graph $F$ on
words, find a large set $V$ of words on which all the label rules
hold, and take $G$ to be the complement of a suitable induced
subgraph of $F[V]$.

The label rules have a second use. In a clique of $F[V]$ they give
a recursive bipartition of bounded depth, bounding $\alpha(G)$.
The main quantitative issue is to make $\omega(G)$ small. We will
show that every large set of words contains a vertex of sufficiently
large degree in $F$. This permits a count of the stable sets of
$F[V]$ and hence the choice of the induced subgraph.

\subsection{Three rules and the cycle obstruction}

Give the edges of a graph $F$ labels $\lambda_{xy}=\lambda_{yx}$
in a partially ordered set $\mathcal L$. We use the following three rules of
Dai, Ma, Wang and Zhao \cite{six}.
\begin{enumerate}[label=\textup{(\Alph*)},leftmargin=2.8em]
\item Each triangle has an \emph{apex}, a vertex $x$ for which
$\lambda_{xy}=\lambda_{xz}<\lambda_{yz}$, where $y,z$ are the other two
vertices.
\item If $xy,xz$ are edges and $\lambda_{xy}<\lambda_{xz}$, then
$yz$ is an edge.
\item In every induced four-cycle there are two opposite vertices at
each of which the incident cycle edges have equal labels.
\end{enumerate}

\begin{lemma}[Dai, Ma, Wang and Zhao]\label{neg:cycle}
If $F$ has labels satisfying \textup{(A)--(C)}, then $\overline F$
admits no rotation and has no induced cycle of length at least six.
\end{lemma}

\begin{proof}
Here is the six-cycle obstruction directly. An induced $C_6$ in
$\overline F$ gives a triangular prism in $F$, with triangles $abc$
and $uvw$ and exactly the matching edges $aw,bu,cv$ between them.
Renaming the matched pairs, take $a$ to be the apex of $abc$. The
vertices $b,c,v,u$ form an induced square since $bv,cu$ are absent.
By (C), $\lambda_{bc}=\lambda_{bu}$ or $\lambda_{bc}=\lambda_{cv}$.
As $\lambda_{ab}=\lambda_{ac}<\lambda_{bc}$, rule (B) gives $au$
or $av$, both impossible.

For the general argument put three tokens on independent vertices
of $\overline F$. By (A) exactly one token occupies the apex of their
triangle in $F$. This token remains the apex token after each slide.
Indeed, let the positions be $x,y,z$ with apex $x$. If $x$ moves to $w$
and $y$ becomes the apex, then
$\lambda_{yw}=\lambda_{yz}>\lambda_{yx}$. Rule (B) gives $xw$ in $F$,
contrary to the slide. The same argument excludes $z$ as the new
apex. If a different token moves, by symmetry let $z$ move to $w$.
If $y$ becomes the apex then $\lambda_{xw}>\lambda_{xy}=\lambda_{xz}$,
and if $w$ becomes the apex then
$\lambda_{xw}<\lambda_{xy}=\lambda_{xz}$. Either comparison gives
$zw$ in $F$. This proves invariance and so rules out rotations.

The apex cannot be the center of an induced path $y,u,x,v,z$ in
$\overline F$ with the other two tokens at the ends. Otherwise
$y,z,u,v$ induce a square in $F$, with missing diagonals $yu,zv$.
Rule (C) implies $\lambda_{yv}=\lambda_{yz}>\lambda_{yx}$ or
$\lambda_{zu}=\lambda_{zy}>\lambda_{zx}$, contrary to the absence of
$xv,xu$ in $F$ by (B). On an induced cycle of length at least six
in $\overline F$, start the tokens with each intervening arc of length
at least two. Hold the apex token fixed and move each of the others
towards it along the corresponding arc until that arc has length
two. Each slide is legal since the third arc only grows. The five
consecutive vertices through the apex now induce the forbidden path.
\end{proof}

\subsection{The obstruction on two squares}

For any $a\in\mathcal L$ let $F_{\ge a}$ be the spanning subgraph
formed by the edges of label at least $a$. Write $C_a(x)$ for the
vertex set of the component of $x$ in $F_{\ge a}$. These definitions
apply even when no edge has label $a$. We will derive a fourth
rule directly from the word coordinates.

\begin{description}[leftmargin=2.8em]
\item[\textup{(D)}] For an edge $yz$ of label $s$, suppose that
$p,q,r\in\mathcal L$ satisfy
\[
    p<s,\qquad p\nleq q,\quad q\nleq s,\qquad
              p\nleq r,\quad r\nleq s .
\]
Then $C_p(y)\cap C_q(y)\cap C_r(z)=\varnothing$.
Here $q,r$ may coincide.
\end{description}
All four rules pass to induced subgraphs. In (D) the components can
only shrink. Its application will use three short paths joining one
vertex to the ends of a single edge.

\begin{lemma}\label{neg:two-squares}
Both $A$ and $\overline A$ admit labels satisfying \textup{(A)--(C)}.
No labeling of $\overline A$ satisfies \textup{(A)--(D)}.
\end{lemma}

\begin{proof}
For this proof label the pentagon $0,3,1,4,2,0$ and join $5$ to
$0,2$. Thus $F=\overline A$ has edge set
$\{01,04,12,15,23,34,35,45\}$. Take labels $a<b$ and a third
label $d$ incomparable with both, as follows.
\[
\begin{array}{c|ccc}
             &a&b&d\\ \hline
 F           &15,35,45&34&01,04,12,23\\
 A           &05,25&02&03,13,14,24
\end{array}
\]
Each graph has just one triangle, with apex $5$, and every incident
pair of strictly comparable labels belongs to that triangle. There
is no induced square in $A$. The only induced squares in $F$ are
$0,1,5,4,0$ and $1,2,3,5,1$, with missing diagonals $05,14$ and
$13,25$, respectively. Indeed, a square through $0$ or $2$ must use
both its neighbors, and the remaining four vertices do not induce
a square. Corners $0,5$ and $2,5$ witness (C).

Now take any labeling of $F$ satisfying (A)--(C), and temporarily
write $ij$ for the label of edge $ij$. Applying (C) to the two
squares gives
\[
\begin{array}{lll}
 (01=04,\ 15=45)&\text{or}&(01=15,\ 04=45),\\
 (12=23,\ 15=35)&\text{or}&(12=15,\ 23=35).
\end{array}
\]
If $3$ is the apex of $345$, then $34=35<45$. The first line
forces either $35<15$, giving the absent edge $13$ by (B), or
$34<04$, giving $03$. The automorphism interchanging $0,2$ and $3,4$
excludes apex $4$. Hence $35=45<34$. Now the second options in
the two lines force $03,24$, respectively. We obtain
\[
              p=15=35=45<s=34,\qquad q=12=23,\qquad r=01=04 .
\]
Figure~\ref{neg:fig} shows these forced equalities. The comparisons
$p<q$ and $q<s$ would give $25$ and $24$, respectively. Equality
$p=q$ or $q=s$ would imply one of these strict comparisons since
$p<s$. Thus $p\nleq q$ and $q\nleq s$. The same holds for $r$ by
symmetry. But the paths $1,5,3$, $1,2,3$ and $1,0,4$ give
\[
                      1\in C_p(3)\cap C_q(3)\cap C_r(4),
\]
contrary to (D) at $34$.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.32cm,y=.95cm,point/.style={fill=black,circle,inner sep=1.6pt}]
\node[point,label=above:$0$] (n0) at (0,2) {};
\node[point,label=left:$1$] (n1) at (0,1) {};
\node[point,label=below:$2$] (n2) at (0,0) {};
\node[point,label=below:$3$] (n3) at (2,0) {};
\node[point,label=above:$4$] (n4) at (2,2) {};
\node[point,label=above left:$5$] (n5) at (1.3,1) {};
\draw (n1) -- node[left] {$r$} (n0) -- node[above] {$r$} (n4)
  -- node[right] {$s$} (n3) -- node[below] {$q$} (n2)
  -- node[left] {$q$} (n1);
\draw (n1) -- node[below] {$p$} (n5) -- node[left] {$p$} (n3)
 (n5) -- node[left] {$p$} (n4);
\end{tikzpicture}
\caption{The complement of a pentagon and triangle sharing an edge.
The two squares and triangle force the displayed equalities, with $p<s$. The three
paths from vertex $1$ to the ends of edge $34$ violate (D).}
\label{neg:fig}
\end{figure}

\section{A graph on words}\label{neg:word}

We follow the construction of Dai, Ma, Wang and Zhao \cite{six},
keeping the numerical estimates before the final choice of the
order of the sample. First we describe the scale of the graph.
A word is a string of $D$ letters arranged in $d$ rows, each of
which has $m$ possible fillings. Thus there are $m^d$ words.
On a large subset the edge labels will satisfy (A)--(D). Each
edge uses one of $R$ levels, determined by the number of rows on
which its ends agree. The bound $2^R$ for the clique number will
come from the fact that the level strictly increases with the label.

\subsection{Parameters and blocks}\label{neg:sec:parameters}

Our aim is to take a sample of $m^a$ words with no stable set
of size $3m^{3h+1}$, where $a=gh$ and $g$ can be arbitrarily large.
Thus $g$ controls the power of the order that bounds the clique
number after complementation. The number of levels is $5g$.
We use $h$ rows per level increment, taking $h$ large enough that
the number of ways to choose $h$ rows dominates a prescribed
polynomial in the number of positions. This comparison will be
used at the end of Lemma~\ref{neg:lem:word-degree}.

Fix an integer $g\ge200$ and put
\[
       R=5g,\qquad h=100^{R+1},\qquad a=gh,\qquad s_0=Rh=5a .
\]
An edge label will use at most $s_0$ rows. Take a sufficiently
large positive integer $k$ and set
\[
 d=k^3,\qquad D=d^{20^R},\qquad B=D/d,\qquad c=d^2,\qquad M=4000D^6.
\]
In particular take $k\ge\max\{2000(a+1)^2,4h\}$,
$d>\max\{100,s_0,4a+1\}$, $B\ge k^2$, $16c\le d^5$, and
\[
 (D+1)2^{s_0}+1\le\lfloor D^2/8\rfloor,\qquad
 \binom{k}{h}> M(D+1)D^2 .
\]
These requirements are compatible since the degree in $k$ on the right of the
last inequality is $27\cdot20^R<h$. The further requirements on $d$
in Section~\ref{neg:aux:decoder} hold since $D$ is polynomial in $d$
with $R$ fixed. Choose a positive integer $e$ with
\[
 De\ge2^{d+D}+1,\qquad E=1000De\ge 3\cdot2^d(D+1)^2 .
\]
Only now take a sufficiently large integer $r$. Put
\[
             q=r^E,\qquad N=q^{D^4},\qquad m=N^B .
\]
All asymptotic estimates below are as $r$ tends to infinity with
the earlier choices fixed.

The set of positions is $\Omega=[d]\times[B]$, of size $D$.
A word is a function $x\colon\Omega\to[N]$. The $d$ rows
$\{i\}\times[B]$ for $i\in[d]$ form a partition $\mathcal B_0$
of $\Omega$. Each row has $m=N^B$ possible fillings. We use the
rows themselves as indices, so a set of rows $P$ is a subset of
$\mathcal B_0$ and $\bigcup P$ is a subset of $\Omega$.

For $0\le i\le R$ let $b_i=d^{20^i}$. Refine $\mathcal B_0$
successively to partitions $\mathcal B_1,\ldots,\mathcal B_R$,
with $b_i$ blocks of size $D/b_i$ at level $i$. This is possible
since $b_{i+1}=b_i^{20}$ and $b_R=D$. Each block at level $i<R$
has as its \emph{children} the blocks of $\mathcal B_{i+1}$
contained in it. For $P\subseteq\mathcal B_0$ with $|P|\le s_0$ put
\[
 t(P)=\lfloor |P|/h\rfloor,\qquad
 \mathcal I(P)=\mathcal B_{t(P)}\cup\{\Omega\}.
\]
A set $P$ qualifies as the row set of an edge
if $|P|=th$ with $1\le t\le R$.

We will have to recover the same set of rows from the pattern of
agreements inside many different blocks. To this end, for each
block $v$ at a level less than $R$, fix a \emph{recovery map}
$\pi_v$ from sets of its children to qualifying sets of rows.
A pair $(P,L)$ is \emph{admissible} if $P$ qualifies,
$L\subseteq\mathcal B_{t(P)}$, and, setting $Z=\bigcup L$,
\begin{itemize}
\item $\{v\in\mathcal B_0:v\subseteq Z\}=P$,
\item for every block $v$ of level less than $t(P)$ with
$v\not\subseteq Z$, applying $\pi_v$ to the children of $v$
contained in $Z$ returns $P$.
\end{itemize}
Since $L$ is recovered from $P,Z$ by taking all level-$t(P)$
blocks inside $Z$, we use $(P,L)$ and $(P,Z)$ interchangeably.
Take $\mathcal L$ to consist of all admissible pairs, with strict order
\[
              (P,Z)<(Q,Z') \quad\Longleftrightarrow\quad
                      P\subsetneq Q,\quad Z\subseteq Z'.
\]

\subsection{Auxiliary data for the edges}\label{neg:sec:data}

Write $\Gamma=[r]^E\subset\mathbb R^E$, so $|\Gamma|=q=r^E$.
For each row set $P$ of size at most $s_0$, whether or not it
qualifies, and each $u\in\mathcal I(P)$ take a function $f_{P,u}$
from words to $\Gamma$. We require \emph{locality}, meaning that
$x|_u=y|_u$ implies $f_{P,u}(x)=f_{P,u}(y)$.
Each level-$t(P)$ block $u$ is given a number $i_P(u)\in[D]$,
distinct for different blocks of that level.

Two additional choices enter the definition of an edge. A colored
graph on the grid $\Gamma$ will control triangles and short walks.
A condition on pairs of vectors will restrict the possible directions
on opposite edges of squares. Both choices must leave enough edges to
force a large degree on every large set of words. We give their
specifications here and prove existence, together with the required
properties of the recovery maps $\pi_v$ and the maps $f_{P,u}$, in
Section~\ref{neg:sec:aux}.

For a proposed edge, a \emph{signature} $\sigma$ will give the
local values shared by its ends on the blocks of agreement.
Two vectors $\xi,\eta$ will give the values at the separate ends
on the other blocks of the specified level. To use common index
sets for all labels put
\[
 I_0=2^{\mathcal B_0}\times 2^\Omega,\qquad I_1=2^\Omega,\qquad
 \mathcal U=\{v/i:v\in\Gamma,\ i\in[D]\}.
\]
Signatures belong to $\Gamma^{I_0}$ and vectors to $\Gamma^{I_1}$.
Thus $|I_0|=2^{d+D}$, and both index sets are fixed before $r$ grows.
The following relation tests whether a change in one coordinate
of the signatures also occurs, in the same order, in the vectors.
\[
 \operatorname{Meet}(\sigma,\sigma',\xi,\eta)
 \quad\Longleftrightarrow\quad
 \exists i\in I_0,\ j\in I_1\quad
       \sigma_i=\xi_j\ne\eta_j=\sigma'_i .
\]

We require a graph $J$ on $\Gamma$ and a relation
$\operatorname{Allow}(P,w,\sigma,\xi,\eta)$ for qualifying $P$
and directions $w\in\mathbb R^E$ with the following properties.
Call a tuple allowed when the relation holds.
\begin{enumerate}[label=\textup{(\roman*)}]
\item\label{neg:req:grid}
The simple graph $J$ has no triangles or four-cycles. Each edge
has one color from a fixed finite palette including every possible
$L$. For any two subsets of $\Gamma$ of size at least $q^{19/20}$,
possibly intersecting, an edge of each color joins the two subsets.
\item\label{neg:req:reverse}
Whenever $(P,w,\sigma,\xi,\eta)$ is allowed, so is
$(P,-w,\sigma,\eta,\xi)$.
\item\label{neg:req:meet}
Suppose all four tuples in the array below are allowed.
\[
\begin{array}{cc}
 (P,w,\sigma,\xi,\eta) & (P,w,\sigma',\xi',\eta')\\
 (Q,z,\tau,\lambda,\nu) & (Q,z,\tau',\lambda',\nu').
\end{array}
\]
Then $\operatorname{Meet}(\sigma,\sigma',\lambda,\nu)$ and
$\operatorname{Meet}(\tau,\tau',\xi,\eta)$ cannot both hold.
\item\label{neg:req:pivots}
Fix $P,\sigma$. For any $Y\subseteq\mathcal U$ of size at least $q^{1/20}$,
give each $p\in Y$ an arbitrary vector $\xi_p$.
There must be distinct $p,p'\in Y$ with
$\operatorname{Allow}(P,p'-p,\sigma,\xi_p,\xi_{p'})$.
\end{enumerate}

\subsection{Definition of adjacency}

Fix a padding value in $\Gamma$. For an admissible $(P,L)$,
the signature $\sigma_L(x)$ contains $f_{Q,u}(x)$ at $(Q,u)$
whenever that function is defined and $u\subseteq Z$.
Elsewhere it contains the padding value. The vector $\xi_{P,L}(x)$
contains $f_{P,u}(x)$ for $u\in\mathcal B_{t(P)}\setminus L$,
and padding elsewhere. Write $j_P(x)=f_{P,\Omega}(x)$.

Join $x$ to $y$ in $F$ if some admissible $(P,L)$ satisfies
all of the following.
\begin{enumerate}
\item $x$ and $y$ agree on $Z=\bigcup L$.
\item For all $Q\subsetneq P$ and $u\in\mathcal I(Q)$,
$f_{Q,u}(x)=f_{Q,u}(y)$.
\item $j_P(x)$ and $j_P(y)$ are joined in $J$ by an edge
of color $L$.
\item There is a nonzero $w\in\mathbb R^E$ such that
\[
             f_{P,u}(y)-f_{P,u}(x)=i_P(u)w
                   \qquad(u\in\mathcal B_{t(P)}\setminus L)
\]
and $\operatorname{Allow}(P,w,\sigma_L(x),\xi_{P,L}(x),\xi_{P,L}(y))$ holds.
\end{enumerate}
The signatures for $x,y$ coincide by locality, so the reversal
property~\ref{neg:req:reverse} of Section~\ref{neg:sec:data}
makes this definition symmetric.
The condition on $J$ precludes loops.

For an edge $xy$ write $P_{xy},L_{xy},Z_{xy}$ for its data.
They are unique. Indeed, on each block outside $L$ at level $t(P)$,
the unequal values force the two words to differ. It follows that
on any block of level at most $t(P)$ they agree exactly when
the entire block is in $Z$. First this recovers $P$ by testing
rows, then it recovers $L$ by testing level-$t(P)$ blocks.
Give $xy$ the label $\ell_{xy}=(P_{xy},Z_{xy})$ and call
$t(P_{xy})$ its level.

A useful observation is that one can replace $x$ in this edge
by any word agreeing with $x$ on $Z$ and having the same
$f_{Q,u}$ values for all $Q\subseteq P$ and $u\in\mathcal I(Q)$.
The signature stays unchanged even at coordinates with
$Q\nsubseteq P$, since each is either padding or determined
by the letters on $Z$. Thus all the required data persist.
In particular, rule (B) already holds on the full graph. We have
\begin{equation}\label{neg:eq:nestedword}
    xy,xz\in E(F),\quad \ell_{xy}<\ell_{xz}
                \quad\Longrightarrow\quad yz\in E(F).
\end{equation}
Indeed, $x,z$ agree on $Z_{xy}\subseteq Z_{xz}$, and the proper-subset
requirement for $xz$ gives all the values needed to replace $x$ by $z$
in $xy$.

\subsection{A class with fixed distances}

\begin{proposition}\label{neg:prop:wordexclusion}
For $r>E$ there is a set $V$ of at least $m^{d-1}$ words such
that $\omega(F[V])\le 2^R$ and the labels just defined satisfy
\textup{(A)--(D)} on $F[V]$. Consequently, for any $X\subseteq V$,
the graph $G=\overline{F[X]}$ admits no rotation, contains neither
an induced $A$ nor any induced cycle of length at least six, and has
$\alpha(G)\le2^R$.
\end{proposition}

We first prove the triangle, clique and square assertions of
\cite{six}, then derive the fourth rule. The geometric input to
both arguments is that one cannot agree with different ends of an
edge on two blocks where those ends differ.

Write $\|z\|^2=\sum_{i=1}^E z_i^2$ for the squared Euclidean norm
on $\mathbb R^E$. Group words by the squared distances
$\|f_{P,u}(x)-f_{P,v}(x)\|^2$ for all qualifying $P$
and all $u,v\in\mathcal I(P)$. Each of at most
$2^d(D+1)^2$ distances is an integer between $0$ and $Er^2$.
Thus the number of classes is at most
\[
      (Er^2+1)^{2^d(D+1)^2}\le r^E=q\le m.
\]
Take a largest class $V$. In the rest of this section all words belong to $V$.

\paragraph{Agreement with two ends.}
Let $xy$ be an edge with label $(P,L)$ and take two blocks
of levels at most $t(P)$ on each of which $x$ and $y$ differ.
No word in $V$ can agree with $x$ on the first and with $y$ on the
second. Indeed, refine each block to a constituent of level
$t(P)$ outside $L$, obtaining $u,v$. If $u=v$ the assertion is
immediate. Otherwise put $b=f_{P,u}(x)-f_{P,v}(x)$. The three
differences of values at these blocks for $x,y$ and the proposed
third word are
\[
      b,\qquad b+(i_P(u)-i_P(v))w,\qquad b-i_P(v)w .
\]
Since $i_P(u),i_P(v)$ are positive and different, these are
$b+\theta w$ for three distinct values of $\theta$. Yet
$\|b+\theta w\|^2$ is a quadratic with positive leading coefficient
$\|w\|^2$, so it cannot take the same value at all three points.
This contradicts the choice of $V$.

We use the following consequence. If $xy,xz$ are edges and $y,z$
agree on some block on which $x$ differs from them, of level
at most both edge levels, then $\ell_{xy}=\ell_{xz}$.
Indeed, on any other block of level at most both edge levels,
$x$ cannot agree with just one of $y,z$. For instance if it
agreed only with $y$, then $y$ would mix agreements with
the ends of $xz$ on the two blocks. Applying this first to
rows and then to the now common level proves the consequence.

\subsection{Triangles and cliques}

For an edge $yz$ and any word $x$, the rows where $x$ agrees
with $y$ and the rows where it agrees with $z$ are comparable
by inclusion. Otherwise $x$ mixes agreements on two rows.
Thus on a triangle all three row sets are comparable and the
smallest one occurs twice, by transitivity of equality on
each row. Write $P=P_{xy}=P_{xz}\subseteq P_{yz}$.
Equality throughout would give a triangle in $J$ under $j_P$.
Consequently $P\subsetneq P_{yz}$ and $j_P(y)=j_P(z)$.
The two edges in $J$ from $j_P(x)$ then coincide, so their
colors agree. Hence $L_{xy}=L_{xz}$ and $y,z$ agree on all
the blocks in this family. Their level is below that of $yz$,
so $Z_{xy}\subseteq Z_{yz}$. In particular
\begin{equation}\label{neg:eq:apexword}
                       \ell_{xy}=\ell_{xz}<\ell_{yz}.
\end{equation}
This proves (A).

To bound a clique of size at least two, take an edge $xy$ of
minimum level in it. By the triangle property the edges from
$x$ have row sets containing $P=P_{xy}$, and thus all edges of
the clique do. Partition the clique into the vertices $z\ne x$
with $P_{xz}=P$ and the rest. Every edge with row set $P$ crosses
the partition. For an edge $uv$ avoiding $x$ and having row set $P$, the triangle
$xuv$ has exactly two edges of row set $P$ by (A) and minimality.
Thus precisely one of $u,v$ is in the first part. Each step raises the minimum
level inside each nonsingleton part by at least one.
At depth $j$ there are at most $2^j$ parts and their internal
edges have level at least $1+j$. At depth $R$ all parts are
singletons. This gives $\omega(F[V])\le2^R$.

\subsection{Opposite edges of a square}

Consider an induced four-cycle $x,y,z,w,x$ in $F[V]$. We use
three consequences of the definition.

\paragraph{Colors.}
If the row set $P$ of one edge is contained in all the other
row sets, then its label occurs again on this square.
Under $j_P$ the cycle gives a closed walk allowing stationary
steps. Edges with row set $P$ map to edges colored by $L$ for
their respective labels, and strict supersets give stationary
steps. After ignoring these stationary steps every edge of the
walk is traversed at least twice, since the walk has length at
most four in a graph of girth at least five. Moreover if all
four row sets coincide then some two consecutive edges have
the same label, by an immediate reversal in this walk.

\paragraph{Parallel directions.}
Suppose $P_{xy}=P_{wz}=P$ and $P_{xw}=P_{yz}=Q$.
It is impossible to have both
\begin{itemize}
\item a level-$t(P)$ block $u$ outside $L_{xy}$ contained in
$Z_{xw}\cap Z_{yz}$,
\item a level-$t(Q)$ block $v$ outside $L_{xw}$ contained in
$Z_{xy}\cap Z_{wz}$.
\end{itemize}
Indeed, on $u$ we have $x=w$ and $y=z$. By locality,
\[
 f_{P,u}(y)-f_{P,u}(x)=f_{P,u}(z)-f_{P,u}(w)\ne0.
\]
Thus $u\notin L_{wz}$, and division by $i_P(u)$ gives a common
direction $w_1$ for $xy,wz$ in the indicated orientations.
Likewise $v\notin L_{yz}$ and $xw,yz$ have a common direction
$w_2$. For a directed edge $ab$ abbreviate its signature by
$S_{ab}=\sigma_{L_{ab}}(a)$ and put $X_{ab}(c)=\xi_{P_{ab},L_{ab}}(c)$.
We have the four allowed tuples
\[
\begin{array}{ll}
 (P,w_1,S_{xy},X_{xy}(x),X_{xy}(y)) &
 (P,w_1,S_{wz},X_{wz}(w),X_{wz}(z))\\
 (Q,w_2,S_{xw},X_{xw}(x),X_{xw}(w)) &
 (Q,w_2,S_{yz},X_{yz}(y),X_{yz}(z)).
\end{array}
\]
At $(P,u)$ the signatures $S_{xw},S_{yz}$ have entries
$f_{P,u}(x),f_{P,u}(y)$, the distinct entries of $X_{xy}(x),X_{xy}(y)$
at $u$ in that order. At $(Q,v)$ the signatures $S_{xy},S_{wz}$ have
entries $f_{Q,v}(x),f_{Q,v}(w)$, the distinct entries of
$X_{xw}(x),X_{xw}(w)$ at $v$ in that order. These simultaneous
changes give both instances of $\operatorname{Meet}$ forbidden by
condition~\ref{neg:req:meet} of Section~\ref{neg:sec:data}.

It follows in particular that $P,Q$ are comparable.
Otherwise choose $u$ inside a row of $Q\setminus P$ where $xy$
differs and $v$ inside a row of $P\setminus Q$ where $xw$ differs.

\paragraph{A common label on opposite edges.}
Suppose $\ell_{xy}=\ell_{wz}=(P,Z)$ and $P$ is strictly contained
in both $P_{xw}$ and $P_{yz}$. Then $Z\subseteq Z_{xw}$.
Indeed, if some block $b\in L_{xy}=L_{wz}$ is not contained in
$Z_{xw}$, the two ends of $xw$ differ there. On $b$ we have
$x=y$ and $w=z$, so $yz$ differs there as well and agrees
on exactly the same children of $b$ as $xw$ does.
Both edge levels exceed that of $b$, so $\pi_b$ gives
$P_{xw}=P_{yz}=Q$. Choose a level-$t(Q)$ block $v$ inside
$b$ where $xw$ differs and a level-$t(P)$ block $u$ in a row of
$Q\setminus P$ where $xy$ differs. They are the two impossible
blocks in the previous paragraph. This proves the inclusion,
which in turn forces the diagonal $yw$ by \eqref{neg:eq:nestedword}.
Thus this configuration cannot occur in the induced square.

\subsection{The square rule}\label{neg:sec:square}

We claim that every induced square has two opposite corners
at each of which the incident labels coincide.

First suppose the labels coincide at $x$, say with row set
$P$ and union $Z$. If the labels at $z$ differ, every row in
$P$ must also be in $P_{zy}$ and $P_{zw}$, since $y,w$ agree
on the row and disagreement by $z$ forces label equality there.
The same argument works on each level-$t(P)$ block in $Z$
since the levels of $zy,zw$ are at least $t(P)$.
Thus $Z\subseteq Z_{zy}\cap Z_{zw}$. Strict containment of
$P$ in either corresponding row set would give the diagonal
$xz$ by \eqref{neg:eq:nestedword}. Now all four row sets agree.
By the color observation every label is repeated. The edges at $x$
already have the same label, so the two labels at $z$ must coincide
as well. This contradiction settles the case of an equal pair at
one corner.

Suppose therefore that at every corner the incident labels
differ. On any row where three consecutive words agree the
fourth must agree too, by the consequence of fixed distances
at the fourth corner. If $P=P_{xy}\subseteq P_{yz}$ then
$P$ is contained in all four row sets. Its label must repeat
on $wz$ since it cannot repeat on a neighboring edge.
If one neighboring edge has row set $P$, its label also
repeats on its opposite, so all four have row set $P$.
This would force consecutive equal labels by the color
observation. Otherwise the row sets on both neighboring edges
strictly contain $P$, a configuration excluded in the preceding
subsection. Thus adjacent row sets are incomparable.

Take a row $\rho\in P_{yz}\setminus P_{zw}$ and a row
$\rho'\in P_{wx}\setminus P_{xy}$. Neither row belongs to
$P_{xy}$ or $P_{zw}$, since three consecutive agreements would
force agreement of all four words.
Inside $\rho$ the pairs $xy,zw$ agree on exactly the same
level-one blocks. In fact, if $x=y$ on such a block but
$z\ne w$ there, $x$ agrees with $z$ on that block and with $w$
on $\rho'$, mixing agreements for the edge $zw$. Conversely,
if $z=w$ on such a block but $x\ne y$ there, then $w$ mixes
agreements for $xy$. As both edges differ on $\rho$ and have
positive level, $\pi_\rho$ gives $P_{xy}=P_{zw}$. Rotating
gives $P_{yz}=P_{wx}$. The parallel directions argument now
gives comparability, a contradiction. This proves the square rule.

\subsection{The fourth rule in the fixed-distance class}

\begin{proof}[Completion of Proposition~\ref{neg:prop:wordexclusion}]
For any $a=(P_a,Z_a)\in\mathcal L$ write $t_a=|P_a|/h$.
Along any path in $F[V]_{\ge a}$ all words agree on $Z_a$,
since every edge on the path has label at least $a$. For an edge
of label $a$ oriented from $u$ to $v$, let $w_{uv}$ be its direction.
For any level-$t_a$ block $U$, the increment from $u$ to $v$ in the
map $f_{P_a,U}$ is zero on blocks contained in $Z_a$, and is
$i_{P_a}(U)w_{uv}$ on the other blocks. Edges of strictly larger
label have increment zero on \emph{all} these blocks, by the second
condition in the definition of adjacency.

Consider $yz$ with label $\beta$ and suppose (D) fails. Write
$p,q_1,q_2$ for the three elements of $\mathcal L$ there, so
$p<\beta$, $p\nleq q_j$ and $q_j\nleq \beta$ for $j=1,2$, and take
\[
            x\in C_p(y)\cap C_{q_1}(y)\cap C_{q_2}(z).
\]
In particular, $x,y,z$ agree on $Z_p$, since $yz$ belongs to the
graph defining $C_p$. Put $P=P_\beta$, $t=t_\beta$ and call the
level-$t$ blocks disjoint from $Z_\beta$ the outside blocks. There
is at least one since $|P|<d$. By the fixed-distance argument, $x$
cannot agree with $y$ on one outside block and with $z$ on another.
Agreement with both on the same outside block is also impossible.
By interchanging $y,z$ and $q_1,q_2$ we may therefore suppose
that $x,y$ agree on no outside block.

They agree on $Z_{q_1}$. Thus every block of level at most $t$
contained in $Z_{q_1}$ lies in $Z_\beta$, since otherwise it
contains an outside block. Taking rows gives $P_{q_1}\subseteq P$,
whence $t_{q_1}\le t$. Taking blocks at level $t_{q_1}$ gives
$Z_{q_1}\subseteq Z_\beta$. The relation $q_1\nleq\beta$ now
forces $P_{q_1}=P$.

Since $P_p\subsetneq P=P_{q_1}$, the relation $p\nleq q_1$ gives
$Z_p\nsubseteq Z_{q_1}$. By refinement, a level-$t$ block $U$
lies in $Z_p$ and outside $Z_{q_1}$. Follow a path from $x$ to $y$
in the graph defining $C_{q_1}(y)$. The total increment of
$f_{P,U}$ is zero by agreement on $U$. Thus
\[
                   0=i_P(U)\sum_{uv:\,\ell_{uv}=q_1} w_{uv},
\]
the sum running over steps of the path in order. It is the empty
sum if no edge has label $q_1$. Since $i_P(U)>0$, the directions
sum to zero. For every other level-$t$ block disjoint
from $Z_{q_1}$, the total increment is a multiple of this same sum.
On blocks in $Z_{q_1}$ every increment vanishes separately. Hence
$f_{P,W}(x)=f_{P,W}(y)$ on every level-$t$ block $W$.

For every outside block $W$ we have $f_{P,W}(y)\ne f_{P,W}(z)$ by
the direction condition on $yz$. Thus $x,z$ agree on no outside
block, by locality. Applying the preceding argument to $x,z,q_2$
gives $f_{P,W}(x)=f_{P,W}(z)$ for all blocks at level $t$, a
contradiction. This proves (D). Lemmas~\ref{neg:cycle}
and~\ref{neg:two-squares} now give the claimed exclusions, and
the clique bound in $F[V]$ gives the independence bound in $G$.
\end{proof}

\section{The four auxiliary choices}\label{neg:sec:aux}

We prove the existence assertions needed for the construction, following
\cite{six}. We choose the maps $\pi_v$ before the alphabet. For the other
choices, $E=1000De$ is fixed and $r$ tends to infinity. Recall that
$\Gamma=[r]^E$, $q=r^E$ and $N=q^{D^4}$. The first and last choices
will be used together to find a vertex of large degree. The maps $\pi_v$
allow us to specify the set of agreeing rows by using blocks at the
next level. The maps $f_{P,u}$ will prevent the same coordinate $u$
from being predictable for too many different row sets $P$.

\subsection{Recovering the row set}\label{neg:aux:decoder}

Consider two consecutive levels. For each parent block $u$ we need
a map $\pi_u$ from sets of its children to the family of qualifying
row sets. Write $b$ for the size of this family, so $1\le b\le 2^d$.
We require the following property for every target $P$ in the family.

Let $S_0\subseteq\Omega$ and designate some parents as active.
For every active $u$ suppose that $2c$ children $v_{u,i}$ of $u$
are supplied together with sets $Z_{u,i}\subseteq\Omega$,
where $c=d^2$. Each $v_{u,i}$ is contained in $S_0$ and in all
the sets $Z_{w,j}$ with $(w,j)\ne(u,i)$, but is not contained in
$Z_{u,i}$. We can intersect $S_0$ with a subcollection of the
$Z_{u,i}$ to get a set $S$ satisfying
\[
             \pi_u(\{v:v\text{ is a child of }u,\ v\subseteq S\})=P
                 \quad\text{for every active }u .
\]

Choose the values of all the maps independently and uniformly.
Fix the data and let $p>0$ be the number of active parents, the
case $p=0$ being immediate. A choice of intersections is described
by $2c$ bits at each active parent. The argument of $\pi_u$
determines all $2c$ bits at $u$, since $v_{u,i}\subseteq S$
exactly when $Z_{u,i}$ is unused. The argument can depend on the
choices at other parents as well.

To obtain independent trials, reserve the first $c$ bits at each
parent. In a single trial prescribe these bits identically at all
active parents. Use each of the $t=2^c$ prescriptions once.
Within one trial let $X$ count the successful choices of
the remaining $c$ bits at each parent. Then
\[
 \mathbb E X=t^p b^{-p},\qquad
 \frac{\mathbb E X^2}{(\mathbb E X)^2}
    \le \left(1+\frac{b-1}{t}\right)^p.
\]
Indeed, for a pair of choices the joint success probability is at
most $b^{-2p+j}$ if they agree at $j$ parents, since each common
map entry requires agreement there. For two independent uniform
choices the count $j$ is binomial, the sum of $p$ independent
indicators each equal to one with probability $1/t$. Thus the
mean of $b^j$ is $(1-1/t+b/t)^p$, giving the second bound.
As $p\le D=d^{20^R}$ and $R$ is fixed before $d$ is taken large,
the ratio is at most $\exp(D2^d/2^{d^2})<2$. By Cauchy--Schwarz
each trial succeeds with probability at least $1/2$. Different
trials use disjoint entries even when all choices within each
trial are considered, so the failure probability is at most $2^{-t}$.

Counting each child and each $Z_{u,i}$ as an arbitrary subset
of $\Omega$ gives at most $2^{d+2D+4cD^2}$ sets of data and targets.
The exponent is smaller than $t$ for sufficiently large $d$.
This proves existence by the union bound. Make this choice at
each consecutive pair of levels separately.

\subsection{The colored graph on the grid}\label{neg:aux:color}

We construct $J$ for condition~\ref{neg:req:grid} of
Section~\ref{neg:sec:data}. Let $b$ be the number of colors and
$t=q^{1/20}$, an integer since $20$ divides $E$. A request consists
of two possibly overlapping subsets of $\Gamma$ of size at least
$t^{19}$ and a color. It is satisfied by an edge of that color
joining the two sets. Starting from the empty graph, add edges only between
vertices of degree below $t^5$ at distance greater than three from
one another, taking the distance between components to be infinite.
Thus the girth and degree conditions persist. During the first
$12bt^{22}$ steps at most $24bt^{17}$ vertices have reached the
degree cap, and any ball of radius three has at most $(t^5+1)^3$
vertices. For large $t$ each unsatisfied request therefore has
at least $(t^{19}/2)^2$ eligible ordered pairs, by choosing the
first endpoint and then the second. There are at most $bt^{40}$
possible ordered pairs with a color. Hence, unless all requests
are satisfied, an edge can be chosen to satisfy at least a
$1/(4bt^2)$ fraction of the outstanding requests. After $j$ steps
the number left is at most
\[
             b\,2^{2t^{20}}\exp(-j/(4bt^2)).
\]
At $j=12bt^{22}$ this is less than one.

\subsection{Allowed pairs}\label{neg:aux:allowed}

We next construct $\operatorname{Allow}$ with
properties~\ref{neg:req:reverse}--\ref{neg:req:pivots} of
Section~\ref{neg:sec:data}. Recall that signatures have index
set $I_0$, with $|I_0|+1\le De$, and vectors have index set
$I_1$. For fixed $P$ and direction $w$ we require the signatures
of all allowed tuples to agree after applying two maps with small
ranges. A single map may identify distinct vector entries. We
choose the two maps together to preclude the two simultaneous
instances of $\operatorname{Meet}$ in~\ref{neg:req:meet}.

Put $k_0=3E|I_1|$, $\mathcal A=[k_0^2+1]$ and
$\mathcal B=\{b\subseteq\mathcal A:|b|\le k_0\}$.
Use two families of maps
$h_a:\Gamma\to[r]$ for $a\in\mathcal A$ and
$g_b:\Gamma\to[r]$ for $b\in\mathcal B$. Choose them so that
any two distinct elements of $\Gamma$ have equal images under at
most $3E$ maps of each family. Independent uniform entries work
with positive probability, since the probability of any failure
is at most $q^2(2^{|\mathcal A|}+2^{|\mathcal B|})r^{-3E}=o(1)$.

For vectors $X,Y\in\Gamma^{I_1}$ call an index bad if its map identifies two unequal
values $X_j,Y_j$ in some common coordinate $j$. There are at most
$k_0$ bad indices in either family. A key is a tuple
$(a,b,z_1,z_2)\in\mathcal A\times\mathcal B\times[r]^{I_0}
\times[r]^{I_0}$. It accepts $(\sigma,X,Y)$ if
\begin{itemize}
\item $h_a(\sigma)=z_1$ and $g_b(\sigma)=z_2$ coordinatewise,
\item $b$ contains every bad index in $\mathcal A$ for $X,Y$,
and $a$ belongs to no bad member of $\mathcal B$ for $X,Y$.
\end{itemize}
A key always exists. Take $b$ to be the set of bad first indices
and choose $a$ outside the union of the bad second indices, which
has size at most $k_0^2$.

We need only directions $w$ that are differences of points of
$\mathcal U$ from Section~\ref{neg:sec:data}. For these directions,
assign one key to each $(P,\{w,-w\})$ and allow exactly the tuples
it accepts. Reject all other directions. The same key works after reversal
since interchanging $X,Y$ leaves the bad indices unchanged.

To verify~\ref{neg:req:meet}, use the notation of its array.
Let $a$ be the first index of the key for the top row, and $b'$
the second index of the key for the bottom row. The signatures
$\sigma,\sigma'$ have equal images under $h_a$. Thus if
$\operatorname{Meet}(\sigma,\sigma',\lambda,\nu)$ holds, $h_a$
identifies two unequal entries $\lambda_j,\nu_j$, making $a$
bad for $\lambda,\nu$ and hence $a\in b'$. Similarly $\tau,\tau'$
have equal images under $g_{b'}$, so
$\operatorname{Meet}(\tau,\tau',\xi,\eta)$ makes $b'$ bad for
$\xi,\eta$, forcing $a\notin b'$.

For~\ref{neg:req:pivots}, choose the keys independently and
uniformly. Put $n_0=q^{1/100}$, an integer since $100$ divides $E$.
Every set of $q^{1/20}=n_0^5$ points of $\mathcal U$ contains two disjoint sets
$L_1,L_2$ of size $n_0$ for which the $n_0^2$ differences across
them are distinct even up to sign. Take $L_1$ arbitrarily.
After $j<n_0$ choices in $L_2$, exclude used points, midpoints
of two points of $L_1$, and all
$x\pm(y-u)$ with $x,u\in L_1$ and $y$ already in $L_2$.
These exclude at most $n_0+j+n_0^2+2n_0^2j<n_0^5$ points
and preclude every collision involving the next point.

There are $\kappa=|\mathcal A||\mathcal B|r^{2|I_0|}=O(q^{1/500})$
keys. For fixed $P,\sigma,L_1,L_2$ and assigned vectors,
the chance that all these differences fail is at most
$\exp(-n_0^2/\kappa)$, by independence and the existence of an
accepting key for each pair. The number of specifications is
$\exp(O(n_0\log q))$, since $|\mathcal U|\le Dq$ and both
index sets have fixed sizes. As $n_0/\kappa$ grows faster than
$\log q$, a union bound gives~\ref{neg:req:pivots}.

\subsection{Maps that avoid short lists}\label{neg:aux:lists}

For $P\subseteq\mathcal B_0$ with $|P|\le s_0$, the index set
$\mathcal I(P)$ of Section~\ref{neg:sec:parameters} has at most
$D+1$ members. Put
\[
      K=q/r^e,\qquad \ell=q^{\lfloor D^2/8\rfloor},
      \qquad W=(D+1)2^{s_0}.
\]
Recall that $M=4000D^6$ and $W+1\le\lfloor D^2/8\rfloor$ by the
choice of $d$. We construct local maps $f_{P,u}$ with the following
simultaneous property.

Fix $v\subseteq\Omega$ and $j\le s_0$. For each $P$ of size $j$
with $v\in\mathcal I(P)$, a list of at most $K$ guesses for
$f_{P,v}(x)$ may depend on the values
\[
  f_{T,u}(x)\quad
        (T\subseteq P,\ u\in\mathcal I(T),\ (T,u)\ne(P,v)).
\]
A list succeeds on $x$ if it contains the actual value $f_{P,v}(x)$.
Among words for which the lists succeed for at least $M$ distinct
$P$ of size $j$, there are fewer than $\ell$ distinct restrictions
to $v$. This applies also to lists on a subset of words, by
assigning empty lists to unused input tuples.

Choose the map values independently and uniformly for every triple
$(P,u,x|_u)$. For fixed $v,j$ and list functions, consider
$\ell$ words with distinct restrictions to $v$ and specify
$M$ distinct desired successes per word. Expose all map values
except those for $(P,v)$ with $|P|=j$. This fixes every input
to the lists, since a subset of $P$ of size $j$ is $P$ itself.
The $\ell M$ required guesses concern different independent
entries. Their joint success probability is at most
\[
                  r^{-e\ell M}=q^{-4D^5\ell}.
\]
There are at most $N^{D\ell}=q^{D^5\ell}$ choices of the words,
and the choices of the successful sets of indices cost
$\exp(O(\ell))$ since the possible row sets are fixed as $r$
grows. Each list rule takes at most $W$ grid entries as input,
so has at most $2^{q^{W+1}}$ choices, even counting arbitrary
subsets of the grid as outputs. All the list rules together
thus cost $\exp(O(q^{W+1}))=\exp(O(\ell))$. The choices of $v,j$
are bounded independently of $r$. The union bound is
$q^{-3D^5\ell}\exp(O(\ell))=o(1)$, proving existence.

\section{Large degrees and sampling}\label{neg:sec:word-degree}

\subsection{The degree estimate}

We now use the choices of Section~\ref{neg:sec:aux} simultaneously.
The following estimate from \cite{six} holds for the whole word graph,
including words outside the class with fixed distances. Recall from
Section~\ref{neg:sec:parameters} that level $i$ has $b_i=d^{20^i}$
blocks of size $D/b_i$. The short lists in Section~\ref{neg:aux:lists}
have length at most $K=q/r^e$.

\begin{lemma}\label{neg:lem:word-degree}
For all sufficiently large $r$, every $W\subseteq [N]^\Omega$ with
$|W|\ge m^{d-2a}$ satisfies
\[
 \Delta(F[W])\ge |W|m^{-3h}.
\]
\end{lemma}

\begin{proof}
Suppose the maximum degree is smaller. We will first find many words on
which every label requiring agreement on few additional letters gives a
short list for one of its entries. The short-list property limits how
often the same entry position can occur. We then use entropy to construct
enough such labels to contradict that limit. The central issue is
to force many different labels to predict the same position
\emph{with the same additional information}. This is the reason for
using common families of sets closed under small entropy increases.

\paragraph{Fixing letters.}
For $T\subseteq\Omega$ set
\[
 w_i(T)=|T|+\frac{D}{b_i}\big|\{v\in\mathcal B_i:v\subseteq T\}\big|.
\]
Thus $w_i(T)\le 2|T|$. The second summand rewards the completion
of a whole level-$i$ block. With $\rho=1/(100a)$, choose $A_0\subseteq\Omega$
and a prescription of letters on $A_0$ maximizing
$|W_0| N^{\rho w_0(A_0)}$, where $W_0$ consists of the words in $W$
satisfying this prescription. The empty prescription and $|W_0|\le
N^{D-|A_0|}$ give
\[
 (1-2\rho)|A_0|\le 2aB,\qquad |A_0|\le 3aB,\qquad
 |W_0|\ge |W|N^{-2\rho|A_0|}\ge |W|/m .
\]
Any prescription on $U\subseteq\Omega\setminus A_0$ holds on at most
an $N^{-\rho |U|}$ fraction of $W_0$, by comparison with the enlarged
prescription. When $U=v\setminus A_0$ for a row $v\nsubseteq A_0$,
completing the row increases the weight by at least $B$.
The fraction is then at most $N^{-\rho B}$. Since the prescriptions
partition $W_0$ into at most $N^{|v\setminus A_0|}$ classes, this gives
$|v\setminus A_0|\ge\rho B$.

\paragraph{Deleting neighbors.}
For a fixed row set $P$ we call the entries indexed by $Q\subsetneq P$
the lower entries and those indexed by $P$ the current entries.
Call an admissible $(P,L)$ small if $Z=\bigcup L$ satisfies
$|Z\setminus A_0|\le (2h+1)B$. For each small label group $W_0$ by
the letters on $Z\setminus A_0$ and all the values $f_{Q,u}$ with
$Q\subseteq P$ and $u\in \mathcal I(Q)$. The number of groups is at most
\[
 m^{2h+1}q^{(D+1)2^{s_0}}\le m^{2h+1}N ,
\]
by the parameter inequalities. Choose one representative per nonempty
group, separately for each small label. Delete from $W_0$ all neighbors
in $F$ of the chosen representatives. The number of labels is bounded
by a constant depending only on $D$. The fraction deleted is therefore
at most
\[
 O_D(1)m^{2h+1}N m^{-3h}\frac{|W|}{|W_0|}
 \le O_D(1)m^{3-h}=o(1).
\]
The remaining set $W_1$ contains no edge with a small label. Indeed,
if $xy$ had that label, replacing $x$ by its representative would preserve
the letters on $Z$, hence the signature $\sigma$, as well as all lower
entries and all current entries. The same nonzero direction and the same
edge of $J$ would witness adjacency to $y$, forcing its deletion.

\paragraph{Counting tuples.}
Fix a small label $(P,L)$ and group $W_1$ by the letters on $Z$ and the
entries $f_{Q,u}$ for $Q\subsetneq P$, $u\in \mathcal I(Q)$. Within one group
write the tuple indexed by $\mathcal I(P)\setminus L$ as
\[
 (z,\gamma)=\big((f_{P,u})_{u\in\mathcal B_{t(P)}\setminus L}, f_{P,\Omega}\big).
\]
Let $b=|\mathcal B_{t(P)}\setminus L|$. We have $1\le b\le D$, since
$b=0$ would imply $Z=\Omega$, contradicting $|P|\le s_0<d$.
We claim there are fewer than $K^{b+1}$ distinct tuples.

Choose one outside block $p$ and put $i_u=i_P(u)$. Separate the
vectors $z$ into classes by the $b-1$ vectors
$i_p z_u-i_u z_p$ for $u\ne p$. There are at most
$(2Dr+1)^{E(b-1)}$ classes. Within a class, $z$ is determined by the
pivot $z_p/i_p$. Two different vectors $z,z'$ have
$z'_u-z_u=i_u w$ for every $u$, with $w=z'_p/i_p-z_p/i_p\ne 0$.

For each such $z$ let $Y_z$ be its set of possible $\gamma$.
In a class at most $q^{1/20}$ vectors can have $|Y_z|\ge q^{19/20}$.
Otherwise, apply condition~\ref{neg:req:pivots} of
Section~\ref{neg:sec:data} at the fixed $P,\sigma$ to their distinct
pivots in $\mathcal U$, assigning to each pivot its vector $z$ padded
as in the edge definition. This gives an allowed pair with the required
direction. By~\ref{neg:req:grid} in the same section there is an edge
of color $L$ in $J$ between the corresponding sets $Y_z,Y_{z'}$.
The words realizing its endpoints would give an edge of $F[W_1]$
with this small label, a contradiction. Since a class has at most $q$ pivots,
the total number of tuples is bounded by
\[
 (2Dr+1)^{E(b-1)}
 \big(q^{1/20}q+q\,q^{19/20}\big)
 \le 2(3D)^{ED}q^{b+1-1/20}<K^{b+1}.
\]
The strict inequality holds for large $r$ because
$K=q^{1-1/(1000D)}$ and $(b+1)/(1000D)<1/20$.

\paragraph{A common coordinate for each label.}
A coordinate line fixes all entries of a tuple but one. In a
nonempty set of fewer than $K^{b+1}$ tuples some coordinate line
contains between one and $K$ tuples. Indeed, if every nonempty
line contained more, then every prefix admitting a completion would
have more than $K$ choices for the next entry, by varying this entry in
one completion. This would give at least $(K+1)^{b+1}$ tuples.
For such a line, put the values in its varying coordinate in a list
indexed by the coordinate and all the other entries. Assign this
coordinate to the tuples on the line and remove them. The same line
cannot occur again, and after at most the initial number of tuples
the process ends. Use empty lists for lines never chosen.

Applying this in every group, we obtain for each word and small label
a coordinate where its entry lies in the corresponding list. There
are at most $(D+1)^{O_D(1)}$ patterns of these choices across all small
labels. Retain a most frequent pattern, obtaining $Y\subseteq W_1$
with $|Y|\ge |W_0|/N$ for large $r$. Each small label now has a fixed
target $u(P,L)\in \mathcal I(P)\setminus L$. Its list depends only on the
letters on $Z$, the lower entries, and the other current entries.
In particular, suppose at least $M$ distinct $P$ of one size have
small labels with a common target $u$ and all their sets $Z$ contained
in one set $T$. Fixing the letters on $T$ fixes the extra information
about $Z$ for each of these lists. We may choose one such label per $P$
and use empty lists on unrepresented inputs. The short-list property
then gives fewer than $\ell=q^{\lfloor D^2/8\rfloor}<N^{1/D^2}$
possibilities for the letters on $u$
among the words of $Y$ with the prescribed letters on $T$.

\paragraph{Entropy and closed sets.}
Choose a uniform word of $Y$. For $T\subseteq\Omega$ let $\mathsf H(T)$
be the base-$N$ entropy of its letters on $T$. Thus if their
distinct values have positive probabilities $p_1,\ldots,p_l$, then
\[
    \mathsf H(T)=-\sum_{j=1}^l p_j\log_N p_j\le \log_N l,
\]
by concavity of the logarithm. Write
$\mathsf H(U\mid T)=\mathsf H(U\cup T)-\mathsf H(T)$.
Factoring each joint probability into a marginal and a conditional
probability shows that this is the average entropy on $U$ given
the letters on $T$. It lies between $0$ and $|U\setminus T|$.
It cannot increase upon further conditioning, since a conditional
distribution is a mixture of the distributions obtained by revealing
more letters, and $-p\log_N p$ is concave (with value zero at $p=0$).
Expanding by successive differences therefore bounds the entropy of
a union, conditional on $T$, by the sum of the conditional entropies.
Since all words of $Y$ agree on $A_0$, we have $\mathsf H(A_0)=0$.
The size and distribution of $Y$ give
\[
 \mathsf H(\Omega)=\log_N|Y|\ge D-(2a+2)B,
 \qquad \mathsf H(U)\ge \rho|U|-1\quad (U\cap A_0=\varnothing).
\]
For the last bound, every atom has probability at most
$N^{1-\rho |U|}$ by the choice of $W_0$ and the size of $Y$.

Say $T$ is closed at level $i$ if both
\[
 \mathsf H(U\mid T)\ge |U\setminus T|/b_i^2\quad(U\subseteq\Omega),
 \qquad
 |v\setminus T|\ge |v|/b_i^2
 \quad(v\in\mathcal B_i,\ v\nsubseteq T).
\]
Every $S$ has a closed superset $T$ with
$\mathsf H(T\mid S)\le 2D/b_i^2$. Indeed, among supersets of $S$
maximize $w_i(T)/b_i^2-\mathsf H(T)$. Comparing with $T\cup U$ gives
the first condition. For $U=v$ an incomplete block, completing $v$
adds at least $|v|$ to the weight, so
$|v\setminus T|\ge\mathsf H(v\mid T)\ge |v|/b_i^2$.
Comparison with $S$ gives the bound on the cost. Fix one such closure
for each $S$ and level.

For a closed set $T$ and $u\nsubseteq T$ we have
$\mathsf H(u\mid T)\ge b_i^{-2}\ge D^{-2}$. The list conclusion above
would give $\mathsf H(u\mid T)<D^{-2}$. Thus for each fixed pair
$(T,u)$ of this kind, fewer than $M$ distinct $P$ of a given size
admit a small label with $Z\subseteq T$ and target $u$.
We will construct more than $MD^2(D+1)$ distinct $P$ of one size
but use at most $D^2(D+1)$ pairs $(T,u)$. To keep the number of
pairs this small we build one family of closed sets for all $P$.

\paragraph{Choosing rows.}
Let $\mathcal R$ consist of the rows contained in $A_0$, so
$|\mathcal R|\le 3a$. Among the other rows form $k^2-1$ disjoint groups of
$k$ rows each, possible since $d=k^3$ and $k\ge 3a$. Order the unions of
these groups and put all leftover positions in one final part.
In this order and its reverse, sum the deficits
$|U|-\mathsf H(U\mid\text{earlier parts})$ over all parts $U$.
Each sum is $D-\mathsf H(\Omega)$ by telescoping, and all terms are
nonnegative. Consequently some group $\mathcal C$, with union $U$,
has the following property. Writing $U_1,U_2$ for the unions of the
parts before and after $U$ in the original order, we have
\[
 \delta=2|U|-\mathsf H(U\mid U_1)-\mathsf H(U\mid U_2)
 \le \frac{4(a+1)B}{k^2-1}\le \frac{8(a+1)B}{k^2}.
\]

For each $v\in\mathcal C$ put $S=U\setminus v$, and let $T_v$ be the
level-zero closure of $A_0\cup S$. We claim
\[
 |T_v\setminus(A_0\cup S)|\le B/k .
\]
Write $T=T_v$, $O=T\setminus(A_0\cup U)$ and
$x=\mathsf H(T\mid A_0\cup S)\le 2B/d$. For $l=1,2$,
\[
 \rho |O\cap U_l|-1+\mathsf H(U\mid U_l)
 \le \mathsf H((O\cap U_l)\cup U)
 \le \mathsf H(T)+|U\setminus T|\le |S|+x+|U\setminus T|.
\]
Adding gives
\[
 \rho |O|+2|(U\cap T)\setminus S|
 \le 2x+2+\delta
 \le \frac{4B}{k^3}+2+\frac{8(a+1)B}{k^2}
 \le \rho B/k .
\]
Here $B\ge k^2$ and $k\ge 2000(a+1)^2$. This proves the claim.
Since each row outside $\mathcal R$ has at least $\rho B>B/k$
positions outside $A_0$, the complete rows of $T_v$ are exactly
$\mathcal R\cup(\mathcal C\setminus\{v\})$.

Choose $h\le j<2h$ with $|\mathcal R|+j=th$ a multiple of $h$.
Then $1\le t\le R$ since $|\mathcal R|\le3a$ and $Rh=5a$.
For each $j$-element $\mathcal S\subseteq\mathcal C$ put
$P=\mathcal R\cup\mathcal S$. The intersection
\[
 S_0(P)=\bigcap_{v\in\mathcal C\setminus\mathcal S}T_v
\]
has complete rows exactly $P$ and
$|S_0(P)\setminus A_0|\le (j+1)B$. Indeed, the rows of $\mathcal S$
contribute at most $jB$, and every other position of
$S_0(P)\setminus A_0$ belongs to at least one of the error sets
$T_v\setminus(A_0\cup(U\setminus v))$, of total size at most $B$.
The family $\mathcal T_0=\{T_v:v\in\mathcal C\}$ has size at most
$b_0^2$. The number of distinct $P$ is
\[
 \binom{k}{j}\ge\binom{k}{h}>M(D+1)D^2 ,
\]
using $4h\le k$.

\paragraph{Selecting children of high conditional entropy.}
We will pass from a family $\mathcal T_i$ of at most $b_i^2$ sets
closed at level $i<t$ to a family closed at level $i+1$.
For each incomplete parent we need to be able to omit one child
while keeping many others. We therefore seek children whose letters
still have high entropy after all the other selected children are
revealed.
Put $n=b_i$ and $w=D/n^{20}$, the size of a child block.
For each $T\in\mathcal T_i$ call a child $z$ eligible if
$|z\setminus T|\ge w/(2n^2)$. In a parent $v\nsubseteq T$
at least $D/n^3=n^{17}w$ positions lie outside $T$.
The ineligible ones among its $n^{19}$ children contribute at most
$n^{17}w/2$ in total, so there are at least $n^{17}/2$ eligible
children in $v$.

Select each child independently with probability $p=n^{-12}$,
and denote the family selected by $\mathcal Y$. Its expected size
is $n^8$. For every pair $(T,v)$ as above the expected number of
selected eligible children in $v$ is at least $n^5/2$. The variance
of each of these counts is at most its mean. Hence by Chebyshev's
inequality, except with probability at most $n^{-8}+8n^3/n^5$,
we have $|\mathcal Y|\le 2n^8$ and all these pairs have at least
$n^5/4$ selected eligible children.

For a fixed $T$, call an eligible child $z$ bad if
\[
 \mathsf H\left(z\,\middle|\,T\cup\bigcup(\mathcal Y\setminus\{z\})\right)
 <\frac{w}{4n^4}.
\]
There are at most $4n^4|\mathcal Y|$ bad children outside $\mathcal Y$.
Indeed, if there are $g$, their union has entropy conditional on $T$
at least $gw/(2n^4)$ by closedness and disjointness. Revealing the
selected children first bounds the same entropy above by
$w|\mathcal Y|+gw/(4n^4)$. The test for $z$ uses only the selection
of other children. By independence, for every eligible $z$,
\[
 \Pr(z\in\mathcal Y\text{ and }z\text{ is bad})
 =\frac{p}{1-p}\Pr(z\notin\mathcal Y\text{ and }z\text{ is bad}).
\]
Summing over $z$, the expected number of selected bad children is at most
\[
 \frac{p}{1-p}4n^4\,\mathbb E|\mathcal Y|\le 8 .
\]
By Markov's inequality the probability that any $T$ has at least $n^5/8$
selected bad children is at most $64n^2/n^5$. The failure bounds sum to
less than one since $n\ge100$. Fix a successful $\mathcal Y$.
For each $T\in\mathcal T_i$ and parent $v\nsubseteq T$, let
$\mathcal Y(T,v)$ consist of the selected eligible children in $v$
that are not bad for $T$. Then
$|\mathcal Y(T,v)|\ge n^5/8\ge 2c$.

\paragraph{Refining all intersections at once.}
For each $T\in\mathcal T_i$ form the level-$(i+1)$ closures
\[
 T^+=\operatorname{cl}_{i+1}\left(T\cup\bigcup\mathcal Y\right),
 \qquad
 T^{(z)}=\operatorname{cl}_{i+1}
 \left(T\cup\bigcup(\mathcal Y\setminus\{z\})\right)
 \quad(z\in\mathcal Y).
\]
Take all these sets as $\mathcal T_{i+1}$. Its size is at most
$n^2(1+2n^8)\le n^{40}=b_{i+1}^2$. Each extension $T'$ satisfies
\[
 \mathsf H(T'\mid T)\le 2n^8 w+2D/n^{40}\le 3D/n^{12},
 \qquad |T'\setminus T|\le 3D/n^{10}
\]
by closedness of $T$. This cannot complete a previously incomplete
parent, which lacks at least $D/n^3$ positions. Moreover,
$z\nsubseteq T^{(z)}$ for every $z\in\mathcal Y(T,v)$. Indeed,
revealing all the other selected children leaves at least $w/(4n^4)$
conditional entropy in $z$. A closure containing $z$ would therefore
cost at least $w/(4n^4)>2D/n^{40}$ in entropy.

Suppose $S_i(P)$ is the intersection of a subfamily
$\mathcal T'\subseteq\mathcal T_i$, with complete rows $P$ and
with $\pi_v$ returning $P$ on the complete children of every
incomplete block $v$ at levels below $i$.
Start with the base $\bigcap_{T\in\mathcal T'}T^+$.
For every parent $v\nsubseteq S_i(P)$ choose $T\in\mathcal T'$
missing part of $v$ and choose $2c$ children $z\in\mathcal Y(T,v)$.
Associate to each chosen $z$ the corresponding $T^{(z)}$.
The base contains every chosen child. Each associated set contains
all the other chosen children and fails to contain its own.
These are exactly the hypotheses of the recovery property in
Section~\ref{neg:aux:decoder}.
Intersect the base with the subcollection of associated sets supplied
by that property to obtain $S_{i+1}(P)$, so that each of these parents
recovers $P$ from its complete children.

Every set used in the intersection contains $S_i(P)$. If a
level-$i$ block was incomplete in $S_i(P)$, it remains incomplete
in some $T^+$ used to form the base.
Hence the complete blocks at every coarser level are unchanged too,
and all earlier values of $\pi_v$ are preserved. The new positions are
contained in $\bigcup_{T\in\mathcal T'}(T^+\setminus T)$. Consequently
\[
 |S_{i+1}(P)\setminus S_i(P)|
 \le 3D/n^8\le D/b_i-D/b_{i+1}.
\]
Starting from $S_0(P)$ and summing this inequality through level $t$
gives, for each of our choices of $P$,
\[
 |S_t(P)\setminus A_0|
 \le (j+1)B+B-D/b_t\le (2h+1)B .
\]
Crucially, the family $\mathcal T_t$ of at most $b_t^2$ closed sets
is the same for every choice.

\paragraph{Counting the labels.}
For each $P$ let $L$ consist of the level-$t$ blocks contained in
$S_t(P)$. Passing from $S_t(P)$ to $Z=\bigcup L$ preserves all
complete blocks at levels $0$ through $t$. Thus $(P,L)$ is admissible
and small. Its target $u(P,L)$ is either a level-$t$ block outside $L$
or $\Omega$. In either case it is not contained in $S_t(P)$,
since $|P|<d$. Choose a member $T$ of the intersection defining
$S_t(P)$ that fails to contain this target. It contains $Z$.
There are at most $b_t^2(b_t+1)\le D^2(D+1)$ possible pairs
$(T,u(P,L))$. At least $M$ distinct $P$ of the same size must
therefore share one such pair, contradicting the bound for closed sets.
\end{proof}

\subsection{Sampling the words}\label{neg:sec:sampling}

We retain the order estimate in the sampling argument of Dai, Ma,
Wang and Zhao \cite{six}. The counting step is a version of the
method of Kleitman and Winston \cite{kw}, as in
\cite[Lemma~12]{bfp} and \cite[Lemma~3.4]{dmwz}.

\begin{proposition}\label{neg:sample}
Fix an integer $g\ge200$ and set $R=5g$, $h=100^{R+1}$ and $a=gh$.
There is a positive integer $\beta$ such that for every sufficiently
large integer $r$, writing $m=r^\beta$, and for every integer
$1\le n\le m^a$, some graph $G$ on $n$ vertices admits no rotation,
contains neither an induced $A$ nor any induced cycle of length at
least six, and satisfies
\[
                \alpha(G)\le2^{R},\qquad \omega(G)<3m^{3h+1}.
\]
\end{proposition}

\begin{proof}
In Section~\ref{neg:word} we have $m=r^\beta$ for $\beta=ED^4B$
independent of $r$. Take the choices of Section~\ref{neg:sec:aux} and
the class $V$ of Proposition~\ref{neg:prop:wordexclusion}. Write
\[
 v=|V|\in[m^{d-1},m^d],\qquad U=m^{d-2a},\qquad t=m^{3h+1}.
\]
We count the stable sets of size $3t$ in $F[V]$ by a
maximum-degree procedure. Fix a tie-breaking order. Given such a set
$I$, start with all of $V$. Repeatedly take the first vertex of
maximum degree in the remaining graph. If it is outside $I$, discard
it. If it belongs to $I$, record it and discard it with all its
remaining neighbors. No unrecorded member of $I$ is lost.
Continue until we have recorded $t$ members. Each operation removes
at least one vertex, so there are at most $v$ operations.

While the remaining set has size at least $U$, each recorded
vertex decreases its size by a factor at most $1-m^{-3h}$, by
Lemma~\ref{neg:lem:word-degree}. Once it is smaller it remains so.
After $j$ recordings the size is at most
\[
 \max\{U,v(1-m^{-3h})^j\}\le\max\{U,m^d\exp(-j m^{-3h})\}.
\]
At $j=t$ this is $U$ for large $m$, since $\exp(-m)\le m^{-2a}$.
The ordered record determines the remaining set. To replay a step
discard the maximum-degree vertices until the next recorded vertex
is encountered and then discard that vertex with its neighbors.
The last $2t$ members of $I$ belong to the remaining set. There
are at most $v^t U^{2t}$ possible sets $I$.

For $n\le m^a$ take a uniformly random $n$-subset $X$ of $V$.
The chance a given $I$ lies in $X$ is at most $(n/v)^{3t}$,
including when $n<3t$. Hence the expected number of such sets is at most
\[
       v^tU^{2t}(n/v)^{3t}
       \le \left(m^{2(d-2a)+3a-2(d-1)}\right)^t=m^{(2-a)t}<1 .
\]
Take $X$ with no such set, which is possible since $a>2$. The graph
$G=\overline{F[X]}$ has $\omega(G)<3t$, and all the remaining
assertions follow from Proposition~\ref{neg:prop:wordexclusion}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:negative}]
Take $g=\max\{200,\lceil 7/\varepsilon\rceil\}$ and use
Proposition~\ref{neg:sample} with $K_\varepsilon=2^{5g}$. Given
$n$, choose the least positive integer $r$ with $n\le r^{\beta a}$.
This tends to infinity with $n$. For $r\ge3$,
\[
 n>(r-1)^{\beta a}\ge m^{a/2},\qquad
 3m^{3h+1}< m^{3h+2}<m^{\varepsilon a/2}<n^\varepsilon .
\]
Here $\varepsilon a/2\ge7h/2>3h+2$. The result follows.
\end{proof}

For any proposed EH exponent $\varepsilon>0$, choose $n$ sufficiently
large with $n^\varepsilon>K_\varepsilon$. Then the graph of
Theorem~\ref{thm:negative} satisfies
$\max\{\alpha(G),\omega(G)\}<n^\varepsilon$.
This refutes EH for $C_6$ and $A$ individually. Complementing $G$
refutes it for the triangular prism and $\overline A$ individually.

\subsection{An application to a question of Jooken}\label{neg:asymmetric}

Recall that $r_H(s,t)$ is the largest order of an induced-$H$-free
graph with $\alpha<s$ and $\omega<t$. Fox and Sudakov
\cite[Theorem~1.9]{fs09} give
$\log r_H(s,t)\le C_H\log s\log t$ for $s,t\ge2$, with logarithms
to base two. If $H$ admits a rotation, Jooken
\cite[Theorem~1.5]{jooken} matches this bound up to constant factors
when $\zeta\ge3$ is a fixed integer, $s$ is large and
\[
        C_{H,\zeta}(\log s)^2\log\log s\le\log t\le(\log s)^\zeta .
\]
He asks in \cite[\S12, p.~29]{jooken} whether the bound is also
sharp for every sufficiently large fixed $s$ as $t$ tends to
infinity. The parameters of the six-cycle construction answer this
question. Only the additional exclusion of $A$ uses rule (D).

\begin{theorem}\label{thm:fixed}
For every integer $s\ge 2^{1001}$ and all integers $t\ge t_0(s)$
there is a graph $G$ of order at least $t^{(\log s)/16}$ with
$\alpha(G)<s$ and $\omega(G)<t$ that admits no rotation and contains
neither an induced $A$ nor any induced cycle of length at least six.
\end{theorem}

\begin{proof}
Set $L=\log s$ and $g=\lfloor (L-1)/5\rfloor$. Then $g\ge200$ and
$2^{5g}\le s/2$. Use $h,a,\beta$ from Proposition~\ref{neg:sample}
and take
\[
    r=\left\lfloor(t/3)^{1/(\beta(3h+1))}\right\rfloor,\qquad
    n=r^{\beta a}.
\]
For fixed $s$, the integer $r$ tends to infinity with $t$. Thus
for all sufficiently large $t$ the proposition gives a graph of
order $n$ with the required exclusions, $\alpha(G)<s$ and
$\omega(G)<3r^{\beta(3h+1)}\le t$. Moreover
\[
 \lim_{t\to\infty}\frac{\log n}{\log t}
       =\frac{g}{3+1/h}
       \ge\frac{L-6}{5(3+1/100)}>\frac{L}{16},
\]
where the last inequality uses $L\ge1001$.
\end{proof}

In particular, if $H$ admits a rotation or contains $A$ or a cycle
of length at least six as an induced subgraph, then
$r_H(s,t)\ge t^{(\log s)/16}$ in the stated range. Indeed, a rotation
in an induced subgraph persists in the host. The same calculation,
using $g/L\to1/5$ and $h\to\infty$, gives
\[
 \liminf_{s\to\infty}\ \liminf_{t\to\infty}
       \frac{\log r_H(s,t)}{\log s\log t}\ \ge\ \frac1{15}.
\]
The order of the limits matters. No useful estimate for $t_0(s)$
is obtained here. For $\overline H$, complementation interchanges
the two parameters.

We include a proof of the matching upper bound. It is the
dependent random choice argument of Fox and Sudakov
\cite[\S7]{fs09}. We use rougher powers to keep track of the
exceptional tuples.

\begin{proposition}[Fox and Sudakov]\label{neg:upper}
For each graph $H$ of order $r\ge2$ there is $C_r$ such that
\[
                  \log r_H(s,t)\le C_r\log s\log t
                  \qquad(s,t\ge2).
\]
\end{proposition}
\begin{proof}
By complementation take $s\ge t$. Set
\[
 \delta=(16rs)^{-1},\quad a=4r^2,\quad b=4a+4r,\quad
 c=b+r,\quad D=rc+5 .
\]
We first show that every $H$-free graph on $N\ge\delta^{-D}$
vertices with $\alpha<s$ has disjoint sets $X,Y$ of size at
least $z=\delta^D N$ such that each vertex in $X$ has at most
$2\delta|Y|$ nonneighbors in $Y$.

Suppose there are no such sets. If $|W|\ge 4z$, fewer than $2z$
vertices $u$ can have
\[
       |W\setminus (N(u)\cup\{u\})|<\delta|W|.
\]
Otherwise choose $\lceil z\rceil$ of them for $X$ and take
$Y=W\setminus X$, a contradiction.

Order $V(H)$ as $1,\dots,r$. We construct nested vertex sets
$V_1\supseteq\cdots\supseteq V_r$, starting with the full set, with
$|V_i|\ge\delta^{4r(i-1)}N$. For $i<r$ call an ordered tuple of
$r-i$ distinct vertices in $V_i$ bad if fewer than $m=\delta^cN$
other vertices in $V_i$ have the prescribed adjacencies of $i$
to $i+1,\ldots,r$ on this tuple. We choose $V_{i+1}$ so that
fewer than $m^{r-i}/(2r)$ bad tuples lie in $V_{i+1}$.

Here is one step. Put $U=V_i$, $l=r-i$ and let $p$ be the number
of neighbors of $i$ among the last $l$ indices. We have
$|U|\ge\delta^aN\ge2s$. Write $\bar d$ for the average degree on
$U$. In a uniform random ordering of $U$, the vertices preceding all
their neighbors in $U$ form a stable set of expected size
$\sum_{v\in U}(1+d_U(v))^{-1}\ge |U|/(1+\bar d)$ by Cauchy--Schwarz.
Hence $\bar d\ge |U|/s-1\ge 8\delta|U|$.
Let $Z$ be the common neighborhood in $U$ of $2r$ independent uniform draws from
$U$. Convexity gives $\mathbb E|Z|\ge(8\delta)^{2r}|U|$.
Let $Q$ count the ordered $p$-tuples in $Z$ with fewer than
$\delta^bN$ common neighbors in $U$. Each such tuple must be
adjacent to all the draws, so
\[
                 \mathbb E Q\le N^p(\delta^bN/|U|)^{2r}
                   \le N^p\delta^{2r(b-a)}.
\]
Here and below, for $p=0$ the empty tuple has all of $U$ as its
common neighborhood. Since $2r(b-a)\ge rc+4r+2$, we can choose
$Z$ with $|Z|\ge\delta^{4r}|U|$ and $Q\le N^p\delta^{rc+2}$.
Indeed, since $|Z|\le |U|$,
\[
 \Pr\bigl(|Z|\ge\delta^{4r}|U|\bigr)
 \ge \frac{\mathbb E|Z|}{|U|}-\delta^{4r}
 \ge (8\delta)^{2r}-\delta^{4r}>\delta^{4r}.
\]
By Markov's inequality the probability that $Q$ exceeds its
bound is at most $\delta^{4r}$.

Set $V_{i+1}=Z$. The exceptional $p$-tuples contribute at most
$\delta^{rc+2}N^l$ bad tuples. For any other choice in the $p$
positions start with the common neighborhood $W$ in $U$ and
process the remaining positions one at a time. For a choice $u$
replace $W$ by $W\setminus (N(u)\cup\{u\})$. Until a step retains
less than a $\delta$ fraction we have $|W|\ge m\ge4z$, so fewer
than $2z$ choices cause the first such step. If there is no such
step, the tuple is good. Thus the total number of bad tuples is at
most
\[
     \delta^{rc+2}N^l+2rzN^{l-1}
     \le (\delta^2+2r\delta^5)m^l
     \le 2\delta^2m^l < m^l/(2r).
\]
Here $l\le r$ gives the first inequality after division by
$m^l=\delta^{cl}N^l$, and $\delta\le 1/(32r)$ gives the last two.

Now embed $H$ backwards. At each index $i$ choose uniformly among
all available vertices of $V_i$ with the prescribed adjacencies,
stopping if fewer than $m$ choices exist. The first step has at
least $m$ choices. The probability of reaching any specified suffix
of length $l$ is at most $m^{-l}$. Consequently the probability
of stopping at $i<r$ is less than $1/(2r)$. With positive probability
we obtain an induced $H$, proving the claim about $X,Y$.

Finally, every $H$-free graph with $\alpha<s$ and order at least
$(2\delta^{-D})^j$ has a clique of size $2^j$, whenever
$2^j\le2s$. Induct on $j$, the case $j=0$ being immediate. Find
a clique of size $2^{j-1}$ in $X$. Its common neighborhood in $Y$
has size at least $(1-2^j\delta)|Y|\ge |Y|/2$ since
$2^j\delta\le 1/(8r)$. It therefore supplies another such clique. Taking $j=\lceil\log t\rceil$ gives the
proposition since $j\log(2\delta^{-D})=O_r(\log s\log t)$.
\end{proof}
\endgroup
\section{Completing the classification}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
By Section~\ref{sec:census} every nonprime graph on six vertices has
EH and the prime graphs occur in the thirteen pairs of
Table~\ref{tab:cases}. The first seven pairs have EH by
Corollary~\ref{cor:bothleaves} and Theorems~\ref{xp:three},
\ref{xp:graphF} and~\ref{xp:net}.
Theorems~\ref{thm:square}, \ref{thm:pentagon}, \ref{thm:house}
and~\ref{thm:domino} give four more positive pairs by complementation.
For the other two, Theorem~\ref{thm:negative} and its complementary
examples disprove EH. Thus $130+2(7+4)=152$ types have EH.
\end{proof}

\paragraph{Origin of the question and assistance.}
The question arose in the author's work on local induced removal.
The author directed the investigation. OpenAI Codex was used
extensively to develop and check the arguments, search the literature,
verify the enumeration independently and prepare the manuscript.
The enumeration in Section~\ref{sec:census} can be checked by hand.
The proof uses no computer search or proof assistant as a premise.
All 75 numbered results have been formalized and checked in Lean~4
with Mathlib, using the six-cycle formalization of Dai, Ma, Wang and
Zhao~\cite{six}. The Lean sources and instructions for checking the
proofs are available at \url{https://github.com/shiruilin2026/SixVertexEH}.\par
\clearpage
\begingroup
\small
\phantomsection

\endgroup

\addcontentsline{toc}{section}{References}
\begin{thebibliography}{99}
\raggedright
\bibitem{aps} N. Alon, J. Pach and J. Solymosi,
\href{https://doi.org/10.1007/s004930100016}{Ramsey-type theorems with forbidden
subgraphs}, \emph{Combinatorica} \textbf{21} (2001), 155--170.
\bibitem{blanco} P. Blanco and M. Buci\'c,
\href{https://doi.org/10.1007/s40687-023-00413-y}{Towards the Erd\H{o}s--Hajnal conjecture for $P_5$-free graphs},
\emph{Res. Math. Sci.} \textbf{11} (2024), Paper No.~2.
\bibitem{bbt} M. Bonamy, N. Bousquet and S. Thomass\'e,
\href{https://doi.org/10.1137/140981745}{The Erd\H{o}s--Hajnal conjecture for long holes and antiholes},
\emph{SIAM J. Discrete Math.} \textbf{30} (2016), 1159--1164.
\bibitem{blt} N. Bousquet, A. Lagoutte and S. Thomass\'e,
\href{https://doi.org/10.1016/j.jctb.2015.01.001}{The Erd\H{o}s--Hajnal conjecture for paths and antipaths},
\emph{J. Combin. Theory Ser. B} \textbf{113} (2015), 261--264.
\bibitem{bfp} M. Buci\'c, J. Fox and H. T. Pham,
\href{https://doi.org/10.1112/blms.70493}{Equivalence between Erd\H{o}s--Hajnal and
polynomial R\"odl and Nikiforov conjectures}, \emph{Bull. Lond. Math. Soc.} \textbf{58}
(2026), e70493. \href{https://arxiv.org/abs/2403.08303}{arXiv:2403.08303}.
\bibitem{bnss} M. Buci\'c, T. Nguyen, A. Scott and P. Seymour,
\href{https://doi.org/10.1093/imrn/rnae065}{Induced subgraph density. I. A loglog
step towards Erd\H{o}s--Hajnal}, \emph{Int. Math. Res. Not. IMRN} \textbf{2024}
(2024), 9991--10004.
\bibitem{survey} M. Chudnovsky,
\href{https://doi.org/10.1002/jgt.21730}{The Erd\H{o}s--Hajnal conjecture---a survey},
\emph{J. Graph Theory} \textbf{75} (2014), 178--190.
\bibitem{bull} M. Chudnovsky and S. Safra,
\href{https://doi.org/10.1016/j.jctb.2008.02.005}{The Erd\H{o}s--Hajnal conjecture for
bull-free graphs}, \emph{J. Combin. Theory Ser. B} \textbf{98} (2008), 1301--1310.
\bibitem{pairs} M. Chudnovsky, A. Scott, P. Seymour and S. Spirkl,
\href{https://doi.org/10.1016/j.aim.2020.107396}{Pure pairs. I. Trees and linear anticomplete pairs},
\emph{Adv. Math.} \textbf{375} (2020), 107396.
\bibitem{fivehole} M. Chudnovsky, A. Scott, P. Seymour and S. Spirkl,
\href{https://doi.org/10.1112/plms.12504}{Erd\H{o}s--Hajnal for graphs with no
5-hole}, \emph{Proc. Lond. Math. Soc.} \textbf{126} (2023), 997--1014.
\bibitem{cs} M. Chudnovsky and P. Seymour,
\href{https://doi.org/10.1007/s00493-014-3000-z}{Excluding paths and antipaths},
\emph{Combinatorica} \textbf{35} (2015), 389--412.
\bibitem{cz} M. Chudnovsky and Y. Zwols,
\href{https://doi.org/10.1002/jgt.20626}{Large cliques or stable sets in graphs
with no four-edge path and no five-edge path in the complement},
\emph{J. Graph Theory} \textbf{70} (2012), 449--472.
\bibitem{cogentic} Cogentic, \emph{The Erd\H{o}s--Hajnal property for all induced paths and
infinite families of sparse graphs},
\href{https://github.com/google-deepmind/superhuman/blob/main/FutureMath/Erdos-Hajnal/Erdos_Hajnal.pdf}{Google
DeepMind manuscript} (2026).
\bibitem{dmwz} T. Dai, J. Ma, Y. Wang and Z. Zhao,
\href{https://hexagonmath.org/2612.09547v1}{Counterexamples to the Erd\H{o}s--Hajnal conjecture},
Hexagon 2612.09547v1 (2026).
\bibitem{six} T. Dai, J. Ma, Y. Wang and Z. Zhao,
\href{https://github.com/dct-cell/graph-theory-results/tree/a3a690cb91b5e7598a9222cd6c4045dc8edc2e20/erdos-hajnal/lean}{Lean formalization of the six-cycle construction},
\texttt{graph-theory-results}, revision \texttt{a3a690cb91b5} (2026).
\bibitem{er} A. Ehrenfeucht and G. Rozenberg,
\href{https://doi.org/10.1016/0304-3975(90)90131-Z}{Primitivity is hereditary
for 2-structures}, \emph{Theoret. Comput. Sci.} \textbf{70} (1990), 343--358.
\bibitem{eh77} P. Erd\H{o}s and A. Hajnal,
\href{https://combinatorica.hu/~p_erdos/1977-19.pdf}{On spanned subgraphs of
graphs}, in \emph{Contributions to Graph Theory and Its Applications}
(Oberhof, 1977), Tech. Hochschule Ilmenau, Ilmenau, 1977, 80--96.
\bibitem{eh} P. Erd\H{o}s and A. Hajnal,
\href{https://doi.org/10.1016/0166-218X(89)90045-0}{Ramsey-type theorems},
\emph{Discrete Appl. Math.} \textbf{25} (1989), 37--52.
\bibitem{fs} J. Fox and B. Sudakov,
\href{https://doi.org/10.1016/j.aim.2008.07.009}{Induced Ramsey-type theorems},
\emph{Adv. Math.} \textbf{219} (2008), 1771--1800.
\bibitem{fs09} J. Fox and B. Sudakov,
\href{https://doi.org/10.1007/s00493-009-2475-5}{Density theorems for bipartite graphs and related Ramsey-type results},
\emph{Combinatorica} \textbf{29} (2009), 153--196.
\bibitem{gallai} T. Gallai,
\href{https://doi.org/10.1007/BF02020961}{Transitiv orientierbare Graphen},
\emph{Acta Math. Acad. Sci. Hungar.} \textbf{18} (1967), 25--66.
\bibitem{gy97} A. Gy\'arf\'as,
\href{https://doi.org/10.1007/978-3-642-60406-5_10}{Reflections on a problem of Erd\H{o}s and Hajnal},
in \emph{The Mathematics of Paul Erd\H{o}s II}, Algorithms and Combinatorics \textbf{14},
Springer, 1997, 93--98.
\bibitem{hjz} S. Huang, Y. Ju and Y. Zhou,
\href{https://arxiv.org/abs/2606.06258v3}{Erd\H{o}s--Hajnal conjecture beyond five-vertex
graphs}, arXiv:2606.06258v3 (2026).
\bibitem{hzz} S. Huang, Yidong Zhou and Yuwen Zhou,
\href{https://arxiv.org/abs/2611.01963}{The Erd\H{o}s--Hajnal property for paths},
arXiv:2611.01963 (2026).
\bibitem{jooken} J. Jooken,
\href{https://hexagonmath.org/2612.11529v1}{Improved counterexamples to the Erd\H{o}s--Hajnal conjecture and tightness of the Fox--Sudakov bound},
Hexagon 2612.11529v1 (2026).
\bibitem{kw} D. J. Kleitman and K. J. Winston,
\href{https://doi.org/10.1016/0012-365X(82)90204-7}{On the number of graphs
without 4-cycles}, \emph{Discrete Math.} \textbf{41} (1982), 167--172.
\bibitem{kurz} J. Kurz,
\href{https://hexagonmath.org/2612.11948v1}{The Erd\H{o}s--Hajnal property for a pentagon with a pendant edge},
Hexagon 2612.11948v1 (2026).
\bibitem{sixpath} \texttt{machine-qed},
\href{https://github.com/machine-qed/erdos-hajnal-six-vertex-path}{The Erd\H{o}s--Hajnal property for the six-vertex path},
public manuscript and Lean project (2026).
\bibitem{colour} T. H. Nguyen,
\href{https://arxiv.org/abs/2512.24907v4}{Polynomial $\chi$-boundedness for excluding $P_5$},
arXiv:2512.24907v4 (2026).
\bibitem{nguyenpaths} T. H. Nguyen,
\href{https://arxiv.org/abs/2610.24887v2}{Erd\H{o}s--Hajnal for excluding paths},
arXiv:2610.24887v2 (2026).
\bibitem{cycles} T. Nguyen, A. Scott and P. Seymour,
\href{https://doi.org/10.1016/j.jctb.2026.11.001}{Induced subgraph density. III. Cycles and subdivisions},
\emph{J. Combin. Theory Ser. B} \textbf{183} (2027), 29--52.
\href{https://arxiv.org/abs/2307.06379v4}{arXiv:2307.06379v4}.
\bibitem{ordered} T. Nguyen, A. Scott and P. Seymour,
\href{https://doi.org/10.1090/tran/9817}{New graphs with the Erd\H{o}s--Hajnal property},
\emph{Trans. Amer. Math. Soc.}, Early View (2026).
\href{https://arxiv.org/abs/2307.06455v4}{arXiv:2307.06455v4}
(\emph{Induced subgraph density. IV}).
\bibitem{nearpaths} T. Nguyen, A. Scott and P. Seymour,
\href{https://doi.org/10.19086/aic.2026.12}{Induced subgraph density. V. All paths
approach Erd\H{o}s--Hajnal}, \emph{Adv. Comb.} (2026), Paper No.~12.
\bibitem{nss} T. Nguyen, A. Scott and P. Seymour,
\href{https://doi.org/10.1112/plms.70133}{Induced subgraph density. VII. The five-vertex
path}, \emph{Proc. Lond. Math. Soc.} \textbf{132} (2026), e70133.
\bibitem{nik} V. Nikiforov,
\href{https://doi.org/10.1017/S0963548306007723}{Edge distribution of graphs
with few copies of a given graph}, \emph{Combin. Probab. Comput.} \textbf{15}
(2006), 895--902.
\bibitem{pt} J. Pach and I. Tomon,
\href{https://doi.org/10.1016/j.jctb.2021.05.004}{Erd\H{o}s--Hajnal-type results
for monotone paths}, \emph{J. Combin. Theory Ser. B} \textbf{151} (2021), 21--37.
\bibitem{atlas} R. C. Read and R. J. Wilson,
\href{https://academic.oup.com/book/54439}{\emph{An Atlas of Graphs}},
Oxford University Press, 1998.
\bibitem{rodl} V. R\"odl, \href{https://doi.org/10.1016/0012-365X(86)90076-2}{On
universality of graphs with uniformly distributed edges}, \emph{Discrete Math.} \textbf{59}
(1986), 125--134.
\bibitem{st} J. H. Schmerl and W. T. Trotter,
\href{https://doi.org/10.1016/0012-365X(93)90516-V}{Critically indecomposable partially
ordered sets, graphs, tournaments and other binary relational structures}, \emph{Discrete
Math.} \textbf{113} (1993), 191--205.
\bibitem{seinsche} D. Seinsche,
\href{https://doi.org/10.1016/0095-8956(74)90063-X}{On a property of the class
of $n$-colorable graphs}, \emph{J. Combin. Theory Ser. B} \textbf{16} (1974), 191--193.
\bibitem{net} R. Shi,
\href{https://hexagonmath.org/2612.08163v1}{The Erd\H{o}s--Hajnal property for nets with one lengthened arm},
Hexagon 2612.08163v1 (2026).
\bibitem{tomon} I. Tomon,
\href{https://doi.org/10.4171/JEMS/1362}{String graphs have the Erd\H{o}s--Hajnal
property}, \emph{J. Eur. Math. Soc.} \textbf{26} (2024), 275--287.
\bibitem{tran} V.-H. Tran and T. M. Nguyen, \href{https://arxiv.org/abs/2608.28551}{The
Erd\H{o}s--Hajnal property for the six-vertex graph with edge set
$\{ab,bc,cd,de,af,bf,df\}$}, arXiv:2608.28551 (2026).
\end{thebibliography}
\end{document}